\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype,booktabs}
\usepackage[hmargin=26mm,top=26mm,bottom=23mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{135B60}
\definecolor{muted}{HTML}{475663}
\usepackage[unicode,bookmarksnumbered,colorlinks,
  linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Finite-time blow-up for the unforced classical Kirchhoff equation on smooth bounded domains},
  pdfauthor={Jianuo Xu},
  pdfsubject={Nonlinear waves, Dirichlet spectra and energy transfer},
  pdfkeywords={Kirchhoff equation, blow-up, smooth domains, spectral gaps, weak limits, CC BY 4.0},
  pdfcreator={},pdfproducer={}]{hyperref}

\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \newcommand{\mapdelimiters}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}%
    \pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}%
    \pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}%
    \pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{radical#1}{221A}%
  }
  \mapdelimiters{big}\mapdelimiters{Big}
  \mapdelimiters{bigg}\mapdelimiters{Bigg}
\fi
\renewcommand{\headrulewidth}{0.3pt}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}
  {-3ex plus -.6ex minus -.2ex}{1.1ex plus .2ex}{\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}
  {-2.6ex plus -.5ex minus -.2ex}{.8ex plus .2ex}{\large\bfseries\color{ink}}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{0pt}
  {-1.7ex plus -.3ex minus -.2ex}{-.6em}{\normalfont\bfseries\color{ink}}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainclaim}{Theorem}

\title{Finite-time blow-up for the unforced\\[1pt]classical Kirchhoff equation\\[1pt]on smooth bounded domains}
\author{Jianuo Xu}
\date{}

\begin{document}
\fancypagestyle{firstpage}{%
  \fancyhf{}
  \renewcommand{\headrulewidth}{0pt}
  \fancyfoot[L]{\footnotesize\textcopyright~2026 Jianuo Xu\quad
    \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}}
  \fancyfoot[R]{\small\thepage}}
\thispagestyle{firstpage}
\pdfbookmark[1]{Smooth bounded domains}{introduction}
\makeatletter
\begin{center}
  {\fontsize{20}{24}\selectfont\bfseries\color{ink}\@title\par}
  \vspace{10pt}
  {\large\@author\par}\vspace{3pt}
  {\small\color{muted}Version 2\par}
\end{center}
\makeatother

\begin{abstract}
On every nonempty smooth bounded open set in any positive dimension,
we construct smooth Dirichlet data for which the unforced classical
Kirchhoff equation with $m(s)=1+s$ blows up in finite time.
Energy is conserved. Every spectral energy of strictly higher order
tends to infinity at a two-sided rate, while the weak terminal trace
is smooth and has strictly less energy. Two periodic motions,
certified by integer interval arithmetic, respond differently to a
change of frequency. We use this difference to transfer energy along
a sequence of exact unforced solutions of finite systems.
The construction works for any nonnegative self-adjoint operator
with an orthonormal family whose positive frequencies approximate
every sufficiently large real number with bounded absolute error.
An interior plane wave gives this property for Dirichlet spectra.
On the string we also prove loss of strong compactness for finite-mode
approximations and rule out weak continuation that is strongly
continuous in the energy space and bounded by the initial energy.
We also prove exponential separation of two-mode solutions on one
energy surface.
\end{abstract}

Let $d\ge1$ and let $\Omega\subset\mathbb R^d$ be a nonempty bounded
open set with $C^\infty$ boundary. We use real Lebesgue space
$L^2(\Omega,dx)$, its norm $\|\cdot\|_2$ and the positive Dirichlet
Laplacian $A=-\Delta_D$. Write
\[
 D_\infty(A)=\bigcap_{k=0}^\infty D(A^k),\quad
 X_\Omega=H^1_0(\Omega)\times L^2(\Omega),\quad
 S(u)=\int_\Omega |\nabla u|^2\,dx .
\]
The doubled energy is $H(u,v)=\|v\|_2^2+S(u)+S(u)^2/2$.

\setcounter{mainclaim}{3}
\begin{mainclaim}[Smooth bounded domains]\label{thm:domain}
There are real data $(u_0,u_1)\in D_\infty(A)^2$ and a solution
with maximal smooth lifespan $0<T<\infty$ of
\begin{equation}\label{eq:domain}
 u_{tt}+(1+S(u))Au=0,\qquad
 u|_{\partial\Omega}=0,\qquad (u,u_t)|_{t=0}=(u_0,u_1).
\end{equation}
The solution is smooth on every $[0,\tau]\times\overline\Omega$,
$0<\tau<T$, unique on its interval of existence and conserves $H$.
As $t\uparrow T$, its state converges weakly in $X_\Omega$ to a
pair in $D_\infty(A)^2$ of strictly lower energy. No sequence
of times tending to $T$ from below gives a strongly convergent
sequence of states. For this same solution and every real $\sigma>0$,
\begin{equation}\label{eq:domainrate}
 \|A^{1/2+\sigma}u(t)\|_2^2+\|A^\sigma u_t(t)\|_2^2
 \asymp\left(\frac{\log^2(1/(T-t))}{T-t}\right)^{4\sigma}
 \longrightarrow+\infty .
\end{equation}
\end{mainclaim}
\setcounter{mainclaim}{0}
Both components of the weak trace are smooth up to the boundary.
The constants in \eqref{eq:domainrate} may depend on the construction
and on $\sigma$. The proof in Section~\ref{sec:domains} uses neither
connectedness nor simplicity of any eigenvalue.

\medskip
{\small\noindent\textbf{Disclosure.}
OpenAI Codex was the only AI tool used. It generated most of the text,
developed arguments, wrote the formal proofs and ran automated checks.
No human verification of the new arguments is claimed. The checks
concern the Lean propositions. Their correspondence with the
mathematical statements requires separate review.\par}
\clearpage
\pdfbookmark[1]{The classical string}{string}
\section*{The string and energy-space consequences}

We first give the construction on an interval. Its modal part
will also prove Theorem~\ref{thm:domain}. The additional
conclusions of Theorems~\ref{thm:approximation}, \ref{thm:weak}
and~\ref{thm:separation} below concern the interval.

Let $A=-\partial_{xx}$ on the real space $L^2(0,\pi)$ with Lebesgue
measure and Dirichlet domain $D(A)=H^2(0,\pi)\cap H^1_0(0,\pi)$.
Put $D_\infty=\bigcap_{k\ge0}D(A^k)$, with $k$ an integer.
On the energy space $X=H^1_0(0,\pi)\times L^2(0,\pi)$ write
\[
 S(v)=\|v_x\|^2,\qquad
 \|(v,w)\|_X^2=S(v)+\|w\|^2,\qquad
 H(v,w)=\|(v,w)\|_X^2+\tfrac12 S(v)^2 .
\]
Here $\|\cdot\|$ denotes the $L^2$ norm and $H$ is the doubled energy.

\begin{theorem}[Classical string]\label{thm:classical}
There exist $(u_0,u_1)\in D_\infty\times D_\infty$, a time
$0<T<\infty$ and a real smooth solution $u$ on $[0,T)\times[0,\pi]$
with $u(0)=u_0$, $u_t(0)=u_1$, satisfying
\begin{equation}\label{eq:string}
 \begin{gathered}
 u_{tt}+(1+S(u(t)))Au=0,\qquad S(u(t))=\int_0^\pi u_x(t,x)^2\,dx,\\
 u(t,0)=u(t,\pi)=0.
 \end{gathered}
\end{equation}
The doubled energy $H(u(t),u_t(t))$ is constant.
The pair $(u,u_t)$ has no strong limit in $X$ at $T$.
For this same solution and every real $\sigma>0$,
\[
 \lim_{t\uparrow T}\bigl(\|A^{1/2+\sigma}u(t)\|^2+
                            \|A^\sigma u_t(t)\|^2\bigr)=+\infty .
\]
\end{theorem}

For fixed $\sigma>0$, the sum of squares above is comparable to
\[
 \left(\frac{\log^2(1/(T-t))}{T-t}\right)^{4\sigma}\qquad(t\uparrow T).
\]
The state has a weak limit $z_\star$ in $X$ with
$H(z_\star)<H(u_0,u_1)$. Theorems~\ref{thm:approximation}
and~\ref{thm:weak} concern this same solution. At time $T$ the
solutions from the successive Fourier truncations of the data
converge weakly to $z_\star$, yet their squared distances from
$z_\star$ in $X$ have lower limit at least $2000$. Every weak
solution continuous in $X$ up to $T$ with the limiting data
would have to exceed the initial energy at an earlier time.

On a single energy surface, Theorem~\ref{thm:separation} uses
two modes to rule out uniform continuity in $X$ of the solution
map at each positive time. No uniform H\"older estimate survives
even a finite loss of derivatives in the output.

\paragraph{Guide to the proof.}
Sections~\ref{sec:words}--\ref{sec:conclusion} construct the
solution of Theorem~\ref{thm:classical}. Sections~\ref{sec:approximation}
and~\ref{sec:separation} establish the further interval results.
For the domain theorem one may go directly from
Section~\ref{sec:conclusion} to Section~\ref{sec:domains}.
The spectral criterion is Theorem~\ref{thm:spectral}.
Appendix~\ref{app:blocks} gives a second slow passage proof by block
matching, and Appendix~\ref{app:real} gives real Taylor bounds for
a second integration. Appendix~\ref{app:laws} discusses bounded and
prescribed laws. Appendix~\ref{app:fixed} proves the fixed point
principle used in the matching.

\clearpage
\pdfbookmark[1]{Background and strategy}{background}
\section*{Background and strategy}

\paragraph{Heteroclinic transfer.}
Ghisi and Gobbino~\cite[Definition~2.1 and Theorem~2.3]{map}
start from an unforced two-mode orbit joining simple modes of
frequencies $1$ and $\lambda>1$, with exponential decay of the
inactive component at each end. They cut off the tails to reach
the simple modes in finite time. The resulting error supplies an
external force. Rescaling these transitions along eigenvalues
$\lambda^{2k}$ gives finite-time blow-up for the forced abstract
equation~\cite[Propositions~3.2 and~3.3]{map}.

For a specially constructed smooth, bounded, uniformly positive
law, Ghisi and Gobbino~\cite[Theorem~1.1]{bill} obtain such a
connection transversely between hyperbolic axial periodic orbits.
Their infinite-dimensional example applies the forced construction
on $\ell^2$ with $\lambda=\sqrt{1+\varepsilon}$. Each higher
spectral energy has infinite limsup and the velocity has no
strong terminal limit~\cite[Corollary~8.1]{bill}.
Remark~8.2 there discusses the single-mode data and a time
regularity refinement. It retains the forcing and explicitly
limits the conclusion to the chosen setting. Remark~8.3 proposes
using persistence for nearby ratios to reach the integer spectrum
of the one-dimensional periodic Laplacian. That extension is left
open in~\cite{bill}. Here the law is fixed at $1+s$ and all arcs
solve the unforced equation. Theorem~\ref{thm:spectral} allows
any orthonormal family meeting the additive frequency condition
\eqref{eq:cover}. An interior test verifies it for every bounded
Dirichlet domain. The full limit in \eqref{eq:domainrate} holds
on the resulting solution.

\paragraph{Energy-space limits.}
For the Dirichlet problem \eqref{eq:string}, Arosio and
Panizzi~\cite[Theorem~2.1 and Corollary~5.2]{ap96} prove local existence, uniqueness and
continuous dependence in $D(A^{3/4})\times D(A^{1/4})$, as well as
convergence of the Ritz--Galerkin approximations on compact subintervals
of the guaranteed local existence interval.
Ghisi and Gobbino~\cite[\S4]{gap} ask whether convergence of
initial data in the energy space guarantees a strongly convergent
subsequence of the corresponding weak solutions. For the law
$m(s)=1+s$, Theorem~\ref{thm:approximation} gives a negative answer
already at the single time $T$, even for the global smooth solutions
from the successive Fourier truncations of our initial data.
Theorem~\ref{thm:weak} rules out a weak solution in their
sense on $[0,T]$ with these limiting data and energy bounded above
by its initial value.

\paragraph{Construction.}
We adopt the idea in~\cite{map} of repeating a transfer on
successively shorter time scales. For the fixed law $m(s)=1+s$ we
construct connections between periodic motions with two active
frequencies. We match exact
unforced arcs on the integer Dirichlet spectrum, keeping every
passive mode in the coefficient. The finite calculation
in Section~\ref{sec:words} supplies two periodic motions and a
uniform inverse for the linearized dynamics along any sequence of
their returns. Section~\ref{sec:connections}
uses a slow pendulum equation to move one frequency at a time. For
$f=1$, $g=18/5$ and $a=1+\varepsilon^2$ the two changes of support are
\[
 (f,g)\ \longrightarrow\ (af,g)\ \longrightarrow\ (af,ag).
\]
A planar connection after each change prepares the next transfer.
Section~\ref{sec:generationproof} repeats the resulting cycle on integer
frequencies. A terminal energy adjustment and a constant rescaling recover
\eqref{eq:string}. Section~\ref{sec:conclusion} assembles the argument.

\paragraph{Boundary data.}
The choice of boundary data in Sections~\ref{sec:bands}
and~\ref{sec:matching} was motivated by the strip constructions
for the surface quasi-geostrophic equation (SQG) and its generalized
form (gSQG). Silvestre~\cite[Propositions 9.1 and 10.2,
Lemma 11.1]{SilvestreSQG} prescribes growing components at a later
time and determines the missing coefficient at the common endpoint
by matching two traces. In the gSQG construction for $0<\alpha<1$,
Xu~\cite[Lemma 4.2(b), Definition 4.3, Proposition 4.5]{XuGSQG}
uses a transported linear functional to select the initial value
of a forced mode and bound its evolution. The graph function
in~\cite[(4.2), Lemma 4.7]{XuGSQG} recovers a perturbation of a
level set from weighted variables. Here the unknowns at a join are
oscillator pairs in the original phase coordinates. We give the
selection and matching estimates directly for these pairs.

\clearpage
\section{Two periodic words and an interval certificate}\label{sec:words}

For a finite set of positive frequencies $h_i$ consider the system
\begin{equation}\label{eq:modal}
 x_i'=h_i v_i,\qquad v_i'=-h_i c x_i,\qquad c=\beta+\sum_i x_i^2 .
\end{equation}
Its doubled energy
\[
 E=\sum_i v_i^2+\beta\sum_i x_i^2+\tfrac12\Big(\sum_i x_i^2\Big)^2
\]
is constant, since its derivative is $2\sum_i v_i(-h_i c x_i)
+2c\sum_i x_i h_i v_i=0$. For $\beta>0$ the energy bounds all
coordinates. The polynomial flow thus exists for all real times
and depends smoothly on initial data and frequencies on every bounded
time interval.
Fix $\beta>0$, $E>0$ and two frequencies $0<f<g$.
Here a planar map is a return map on a two-dimensional section of the
two-mode energy surface. Hyperbolicity and transversality are always
on the corresponding fixed-energy sections. We can take sections modulo
independent changes of sign of the modal pairs. Both pairs are nonzero
on the orbits under consideration, so this is locally a covering.
When a pair is duplicated we apply its sign change to both copies together.
Lifting a connection can change signs of the end orbits. Subsequent
connections can be lifted with the matching signs, using the symmetry
of the equations. Passing to a full period takes a power of a reduced
return and preserves hyperbolicity.

For a periodic motion $P$ of the two modes and $h\in\{f,g\}$ write
$q=(x,v)=(x_h,v_h)$, with subscripts denoting frequencies in this section.
For one marked return define
\begin{align*}
 C_h(P)&=\int_P h(1-c)\frac{x^2-v^2}{(x^2+v^2)^2}\,dt,\\
 D_h(P)&=\int_P h(v^2+cx^2)\,dt>0,\qquad
 K_h(P)=\sqrt{D_h(P)/(-C_h(P))}\quad\text{when }C_h(P)<0.
\end{align*}
The quotient defining $K_h$ is independent of the number of periods.
These integrals can also be evaluated by a passive variational equation.
A passive pair satisfies the same linear equations as the active pair
with $c(t)$ prescribed by the latter's orbit. Write $J(x,v)=(-v,x)$.
Let $M$ advance the passive oscillator of frequency $h$ over the marked
return of $P$, including the return sign of $q$. Then
\[
 Mq(0)=q(0),\qquad Mw=w+C_h(P)q(0)
 \quad\text{if }\det(q(0),w)=1 .
\]
Indeed $Jq/|q|^2+a(t)q$ solves the passive equation when $a'$ is the
integrand of $C_h$. For instance, at $v(0)=0$ one has
$C_h=M_{12}/x(0)^2$. Also $D_h=2h\int_P v^2\,dt$ by integrating $(xv)'$.

\subsection{Concrete parameters and two words}\label{sec:parameters}
In the finite-dimensional construction take
\[
 \beta=1/2000,\qquad E=1001/2000,\qquad f=1,\qquad g=18/5 .
\]
Write the two pairs as $(x,p),(y,v)$ and use the section $p=0,x>0$.
Its coordinates are $(y,v)$, with
\[
 c=\sqrt{\beta^2+2(E-v^2)},\qquad x=\sqrt{c-\beta-y^2}.
\]
Go to the next zero of $p$ and negate both pairs, obtaining the planar
map $F$. The two words are $\mathsf A=(0)$ and
$\mathsf B=(1,2,\ldots,90)$. Each step uses $F$ except
step 90, which uses $-F$ in section coordinates and hence flips the
higher pair once more. Denote these maps by $F_i$ for node
$i$. The possible successors of $0,90$ are $0$ and $1$, and all
other successors are $i+1$. Thus there are $93$ directed edges.

\begin{proposition}[Planar coding]\label{prop:words}
Every two-sided sequence of the two words has a unique orbit in the
corresponding sequence of rectangles defined below. The linear difference
operator along this orbit has a bounded inverse on bounded sequences,
uniformly over the choice of words. Constant repetitions yield periodic
saddles. For each of them $C_f,C_g<0$ and $D_f,D_g>0$, with the following
open intervals for the two ratios.
\[
\begin{array}{ccc}
\toprule
 \text{Word} & K_f & K_g\\
\midrule
 \mathsf A &(1.1711,1.1712)&(0.2115,0.2116)\\
 \mathsf B &(1.1733,1.1734)&(0.2090,0.2091)\\
\bottomrule
\end{array}
\]
The two periodic saddles admit transverse planar connections in both
directions.
\end{proposition}

The order of the words reverses between the two columns. Repeating
a word to restore the physical signs leaves each quotient unchanged.
The 93 graph edges record individual returns of the planar system.
Section~\ref{sec:connections} constructs transfers between different
supports.

\paragraph{Rectangles and mixed equations.}
The text files \texttt{nodes} and \texttt{frames} are part of the certificate.
Row $i$ counting from zero supplies a center $b_i\in\mathbb R^2$,
a trial time $\tau_i$ and a matrix $B_i$ in row-major order. Divide
the first file by $2^{170}$ and the second by $10^{14}$. Put
\[
 R_* = 1496577676626844588240573268701473810\,2^{-170}.
\]
Use $b_i+B_i(\xi,\eta)^t$ with $|\xi|,|\eta|\le R_*$. Direct integer
comparisons on the frame rows give $\det B_i>0$ and
$\|B_i\|_{\infty\to\infty}\le 19/20$. Thus each frame is invertible
and the rectangle lies in the closed maximum-norm box of radius $R_*$
about $b_i$. The center
has Euclidean norm greater than $1/10>\sqrt{2}R_*$. Consequently the
high pair is nonzero on the entire box. The section chart gives $x>0$
there, as checked by the positive lower bounds under the square roots.
Each pair stays nonzero between nodes by uniqueness for its linear
equation.
Some rectangles overlap. Nevertheless $|y|<1/10$ holds precisely
at node 46, as checked on the boxes. It identifies each occurrence
of $\mathsf B$ starting 45 hits earlier, even modulo signs.

On edge $i\to j$ write
\[
 G(z)=B_j^{-1}\big[F_i(b_i+B_i z)-b_j\big],
 \qquad G(0)=(e_1,e_2)^t,\qquad
 DG\in\begin{pmatrix}a& b\\ c_*&d\end{pmatrix}.
\]
The four derivative intervals hold on the whole frame rectangle.
Use $|I|=\sup_{x\in I}|x|$. In the finite tests, bound $|e_j|$ by
$|E_j|$ for a rational interval $E_j$ enclosing the center error $e_j$.
Write $l=\inf_{x\in a}|x|$, $m=|a|$. The interval tests give $l>0$,
so $a$ has a common sign $\sigma_a$. They also give
\begin{align*}
 (|e_1|/R_*+1+|b|)/l &<0.924,&
 |e_2|/R_*+|c_*|+|d|&<0.924,\\
 1-(l-1-|b|)/m &<0.924,&
 |c_*|+|d|&<0.924 .
\end{align*}
On a specified path use $n$ for a time index and the corresponding
$G=G_{i_n i_{n+1}}$. Update each scalar exactly once according to
\[
 \xi_n^{\rm new}=\xi_n+\frac{\sigma_a}{m}
              \big(\xi_{n+1}-G_1(\xi_n,\eta_n)\big),\qquad
 \eta_{n+1}^{\rm new}=G_2(\xi_n,\eta_n).
\]
The first updated magnitude is at most
$(1-l/m)R_*+(R_*+|e_1|+|b|R_*)/m<R_*$.
The second row lies strictly inside its interval by the second test.
By the last two tests and finiteness of the edge list, the update on
the closed product of these boxes in $\ell^\infty$ has Lipschitz
constant strictly less than $\gamma=231/250=0.924$. This product is
complete. Its unique fixed point solves the exact recurrences, and
every such orbit in the rectangles is a fixed point.
If paths coincide from $n-d$ through $n+d$, starting their iterations
at zero gives identical $n$-th entries for $d$ iterations. Hence their
solutions differ there by at most $2R_*\gamma^d$ in frame coordinates.

Let $a_n$ denote the physical planar solution so obtained and
$A_n=DF_{i_n}(a_n)$. The map
\[
 (\mathcal L z)_{n+1}=z_{n+1}-A_n z_n
\]
has a uniformly bounded inverse. Indeed, given a right side $r_{n+1}$,
write $(s_1,s_2)^t=B_{i_{n+1}}^{-1}r_{n+1}$. In frame coordinates the
equation $\mathcal Lz=r$ is the linearized mixed update with
$-\sigma_a s_1/m$ added to the first row at $n$ and $s_2$ added to
the second row at $n+1$. The row scalings and changes of frame are
bounded since the list is finite. The Neumann series also applies in
the norms
\[
 \|z\|_{r,k}=\sup_n e^{-r|n-k|}|z_n|,\qquad
 0\le r\le4\nu ,
\]
where $\nu>0$ is small enough that $\gamma e^{4\nu}<1$. Each row
uses only nearest neighbors. The inverses agree on the common domain.

The strict tests persist with a slightly larger common contraction
constant at nearby frequencies. A periodic itinerary gives a periodic
point by uniqueness. An eigenvalue of modulus one would give a nonzero
bounded variation, taking real or imaginary parts if necessary.

The Hamiltonian is $E/2$ for the form $\sum_i h_i^{-1} dx_i\wedge dv_i$.
The correction from varying the return time is parallel to the flow
and pairs to zero with every energy tangent under this form. Thus
the return preserves the restricted form $g^{-1}dy\wedge dv$, as do
the sign changes. Its derivative has determinant one, so the periodic
points are saddles. Locality gives exponential convergence to the
corresponding periodic orbit on each periodic tail of a path. A tangent
common to the transported stable and unstable lines would give a bounded
full variation and must vanish. This proves transversality, including
both directions between the two constant repetitions, once we establish
the stated interval tests.

\subsection{Enclosing the flow and its first return}\label{sec:flow}

\paragraph{Equations integrated.}
The first four entries are $x,y,p,v$ in this order. For the box
integration initialize two fixed-time variations with $(\delta y,\delta v)$ equal to
the coordinate vectors. The section chart gives
\[
 \delta p=0,\qquad \delta x=-(y\delta y+v\delta v/c)/x .
\]
Writing $\delta c=2(x\delta x+y\delta y)$, integrate
\begin{align*}
 \delta\dot x&=\delta p,  &\delta\dot p&=-c\delta x-x\delta c,\\
 \delta\dot y&=g\delta v,&\delta\dot v&=-g(c\delta y+y\delta c).
\end{align*}
For each $h=f,g$ write
$U_h=h\left(\begin{smallmatrix}0&1\\-c&0\end{smallmatrix}\right)$.
Along the active solution $q=(x_h,v_h)$ also evolve
\[
 Y'=U_hY,\quad Y(0)=Jq(0)/|q(0)|^2,\qquad
 W'=U_h W+q',\quad W(0)=0 .
\]
On any arc the integrals defining $C_h,D_h$ are exactly
\[
 C_h=\frac{q\cdot Y}{|q|^2},\qquad D_h=-\det(q,W)
\]
at its end, before sign changes. The first identity follows by the
decomposition of the passive solution above. The second follows by
differentiating the determinant and using $\operatorname{tr} U_h=0$.
This avoids Taylor series division along the orbit.

\paragraph{Outward enclosures.}
The interval operations in \texttt{verify.cpp} use GMP integers,
with fixed denominator $2^{170}$. The program runs a center integration
and a separate box integration. In each it takes $160$ equal nominal
steps to $\tau_i$, with $3<\tau_i<4$. Taylor coefficients are computed
for time scaled by the step $h_0$. For a polynomial vector field $P$ the
recursion is $(k+1)U_{k+1}=h_0[P(U)]_k$ by interval convolution.
The center uses degree 69, the box degree 55.

At each start the checked bounds for $(x,y,p,v)$
are $(1.01,.40,.72,.33)$ in absolute value. On the complex time disk
of radius $.1$ one can use $(1.11,.70,.95,.80)$.
Indeed $|c|<1.724$ and the four integrated increments are bounded by
\[
 .095,\qquad .36\cdot .80,\qquad
 .1\cdot1.724\cdot1.11,\qquad .36\cdot1.724\cdot .70 .
\]
These fit strictly. Picard iteration on the disk stays inside and
converges by the factorial bound for iterated integrals of a Lipschitz
field. The active Jacobian has maximum absolute row sum below 16,
and the passive matrices below 7. With $M$ the maximum of one and
the initial auxiliary entry bounds, variation entries are bounded
by $e^{1.6}M$ along each radius. The forced columns are bounded by
$e^{.7}(M+.44)$ since $|q'|_\infty<4.4$. Thus every entry is bounded
by $5M$. For $|h_0|\le1/40$ the omitted tail after degree $n$ is bounded by
$10M(10|h_0|)^{n+1}$ by Cauchy's estimate and a geometric sum.
The code rounds this bound upward at each multiplication.

\paragraph{Locating the event.}
At the trial time $\tau_i$ let $w$ be three times the upper bound
on $|p|$ plus one fixed-point unit. The program checks $w<0.01$.
A degree-six Taylor step over $[-w,w]$ encloses the entire window.
It gives $\dot p=-cx>1/2$. The change in $p$ from the midpoint to
either end has magnitude greater than $w/2>|p(\tau_i)|$, and the two
changes have opposite signs. There is exactly one zero in the window.
The mean value theorem encloses its time correction in
$-p(\tau_i)/[\dot p]$. A degree-eight step with that interval and the
same tail rule gives terminal data with $x<0$.

\paragraph{Excluding earlier returns.}
Energy gives $x^2+y^2\le1$, hence $0<c\le2001/2000$. The clockwise
angular speed of $(x,p)$ is $(p^2+cx^2)/(x^2+p^2)\in(0,2001/2000]$.
In time at most $4.01$ the phase advances by less than $2\pi$.
Starting at $p=0$, $x>0$, the zero with $x<0$ is therefore the first
positive zero of $p$.

One can also verify the exclusion directly on short intervals.
On a closed interval of length at most $21/20$ containing a zero $r$
of $p$ and a zero of $x$, write $m=\min x\le0\le\max x=M$. Taylor's theorem gives,
for every $u$ in the interval,
\[
 x(u)=x(r)-\lambda x(s),\qquad
 \lambda=c(s)(u-r)^2/2\in[0,3/5]
\]
for some $s$ between $r$ and $u$. Hence the range of $x$ lies in
$[x(r)-3M/5,x(r)-3m/5]$, forcing $M=m=0$. If two distinct zeros of
$p$ were at distance at most $21/10$, Rolle's theorem applied to $p$
would yield a zero of $x$ between them. Apply the short-interval
argument on the half containing that zero, then on the other half using
the common midpoint. Both endpoint positions must vanish. Any extra
stop before the enclosed event would create such a pair of stops with
one nonzero endpoint, since $4.01/2<21/10$.

\paragraph{Return derivative.}
For the return-time correction in a rigorous computation
of a Poincar\'e map, see Zgliczy\'nski~\cite[\S5.1 of the author's version, (69)--(70)]{Zgliczynski}.
We give our own enclosures for the flow and its variations here and
in Appendix~\ref{app:real}.
At the event, differentiation of $p(t)=0$ gives
$\delta t=-\delta p/\dot p=\delta p/(cx)$ for a fixed-time variation.
Add $(gv,-gcy)\delta t$ to the $(y,v)$ variation and apply the
prescribed signs.

The integer interval endpoints returned to \texttt{check.py} enclose
the center images, the two columns of the derivative throughout the
boxes, and the four arc integrals. That program applies exact
rational frame computations, sums the integrals over each word and
compares $D_h/(-C_h)$ with the squares of the rational endpoints
in Proposition~\ref{prop:words}. Only integer and rational inequalities
enter these tests. This completes the proof of Proposition~\ref{prop:words}.
Appendix~\ref{app:real} gives a second integration using real Taylor
remainders.\qed
\section{Transverse connections for a single frequency change}\label{sec:connections}
In this section $A,B$ denote the two words of Proposition~\ref{prop:words}.
We use both the coding assertion and the strict inequalities, for
each $h=f,g$,
\begin{equation}
 C_h(A)<0,\qquad C_h(B)<0,\qquad K_h(A)\ne K_h(B).
 \label{eq:slowhyp}
\end{equation}
The order of the two $K_h$ values may depend on $h$.

\begin{proposition}[Frequency transfer]\label{prop:chain}
For every sufficiently small $\varepsilon>0$ put
$a=1+\varepsilon^2<g/f$. At the energy of Section~\ref{sec:words}
there is a finite chain of transverse connections
\[
 (f,g)\ \longrightarrow\ (af,g)\ \longrightarrow\ (af,ag).
\]
Each displayed arrow uses three frequencies, replacing just one.
The source and target of each arrow are periodic saddles in the
two-mode subsystem and are hyperbolic on the four-dimensional
section of the triple. Between the arrows and after the second arrow
we use a planar connection on the indicated pair.
The last periodic orbit is the first orbit with all frequencies multiplied by
$a$, up to signs. For fixed $\varepsilon$ the chain persists under small
independent perturbations of its frequencies, respecting the repeated
frequencies on shared supports. Under these perturbations the
connections and hyperbolicity persist. The exact dilation of the two
endpoints is a property of the nominal pattern.
\end{proposition}

For the perturbed chain of Section~\ref{sec:generationproof}, the end
of one generation and the start of the next use the same pair of
frequencies. This is the matching condition needed below.

\subsection{Coordinates for nearly equal frequencies}\label{sec:coordinates}

Fix the frequency $h$ to be replaced. To cover the second replacement
as well, allow the other frequency to vary from its reference value
by $\varepsilon^2 b$ with $b$ in a fixed compact interval. Write
$w_1,w_2$ for the phase vectors of frequencies $h,ah$.
On compact sets near the planar orbits introduce
\[
 w_1=q\cos\theta-p\sin\theta,\qquad
 w_2=q\sin\theta+p\cos\theta,\qquad
 p=\varepsilon\ell\frac{Jq}{|q|^2}.
\]
These are local coordinates for $\varepsilon>0$, $q\ne0$ and
$|p|<|q|$. Indeed the real symmetric Gram matrix of the two vectors
has distinct eigenvalues $|q|^2,|p|^2$, and
$\det(w_1,w_2)=\varepsilon\ell$. Choose the local sign of $q$
by continuation from the planar orbit. A simultaneous sign change
of $w_1,w_2$ changes the sign of $q$ with $\theta,\ell$ unchanged.
On the real lift one has the identification
$(q,\theta)\sim(-q,\theta+\pi)$. The bound away from zero
for $|q|$ is uniform over all itineraries. At a hit use the finite
closed rectangles. On the next arc use
$|q(t)|\ge |q(0)|\exp(-4.01\sup\|U_h\|)$ from the planar equation.

Let $c_0$ be the planar coefficient computed using $q$ and the other
mode. The lifted coefficient is $c_0+p_x^2$ where $p_x$ denotes the
first component of $p$. The energy differs from the planar energy by
$O(\varepsilon^2)$ for bounded $\ell$. Denote the other modal pair by
$y$. The equations for $(q,y)$ are the planar equations up to
$O(\varepsilon^2)$, and
\begin{align*}
 \theta'&=\varepsilon\ell h(1-c_0)
        \frac{x^2-v^2}{(x^2+v^2)^2}+O(\varepsilon^2),\\
 \ell'&=-\varepsilon h(v_1v_2+c x_1x_2)
       =-\varepsilon h(v^2+c_0 x^2)\sin\theta\cos\theta
         +O(\varepsilon^2).
\end{align*}
Here $q=(x,v)$, $w_j=(x_j,v_j)$ and
$U=h\left(\begin{smallmatrix}0&1\\-c&0\end{smallmatrix}\right)$.
Indeed the exact rotating equations are
\[
 q'=Uq+\theta'p+\varepsilon^2\sin\theta\,Uw_2,\qquad
 p'=Up-\theta'q+\varepsilon^2\cos\theta\,Uw_2 .
\]
Differentiating $q\cdot p=0$ gives
\[
 (|q|^2-|p|^2)\theta'
 =q^t(U+U^t)p+\varepsilon^2
   (\sin\theta\,p+\cos\theta\,q)^t Uw_2 .
\]
The denominator stays positive. Differentiating the determinant
gives the exact expression for $\ell'$ before expanding its right
side. Thus substitution of $p=\varepsilon\ell Jq/|q|^2$ gives a
smooth field even at zero detuning. Taylor's formula on compact
sets gives the displayed remainders with any fixed number of
spatial derivatives.

Lift the section of Section~\ref{sec:words}. When duplicating the lower frequency
set the velocity component of $q$ to zero and its position positive.
When duplicating the higher frequency impose the original condition
on the unchanged low mode. In either case solve energy for the
positive lower position. In the two distinguished planes these are
exactly the planar coordinates and sign conventions already used.
Along an arc follow the sign of $q$ continuously and at the return
apply the prescribed sign to both copies, absorbing it in $q$ and keeping
the lifted angle continuous. This gives smooth branches near all
reference hits.

\paragraph{Return times.}
The initial lower position is a smooth function of the section
variables by the energy constraint, whose derivative in that position
at $\varepsilon=0$ is $2cx_{\rm low}>0$. Its change is
$O(\varepsilon^2)$ since the energy has no linear term in
$\varepsilon$. To see the same order for the moving section, write
the field as
$\mathcal F_0+\varepsilon\mathcal F_1+\varepsilon^2\mathcal R$,
where $\mathcal F_1$ has only slow components. Replace the factor
$\varepsilon^2$ in front of the smooth remainder by an independent
real parameter $\lambda$, also in the initial lower position.
Keep the $\varepsilon$ dependence of the remainders. At $\lambda=0$
the fast equations and initial data are exactly planar for every
small $\varepsilon$.

The section velocity has simple zeros at both ends of the planar
arc. The implicit function theorem gives unique nearby roots,
the first still at time zero. Compactness excludes new roots in the
closed interval left between the two root neighborhoods. Smooth
dependence of the flow holds on a neighborhood of the compact arc.
Extending the field by a smooth cutoff off this neighborhood gives
the same local flow by uniqueness. For the return time and each
signed fast output $H$ we obtain
\[
 H(\varepsilon^2,\varepsilon)-H(0,0)=
 \varepsilon^2\int_0^1
 \partial_\lambda H(t\varepsilon^2,\varepsilon)\,dt .
\]
This identity persists under any fixed finite number of derivatives
in the section variables. The local quotients agree at zero by
continuity, and the estimates are uniform on compact sets.

For clarity, if $m=0$ is the terminal section, $R$ the prescribed
reflection and $\phi_t$ the flow of the physical field $X$, put
$u=\phi_\tau(z)$. For a tangent $v$ at fixed energy one has
\[
 D\tau[v]=-\frac{Dm(u)D_z\phi_\tau(z)v}{Dm(u)X(u)},\qquad
 D(Ru)[v]=R\big(D_z\phi_\tau(z)v+X(u)D\tau[v]\big).
\]
For a duplicated lower pair one may use, locally at the hit,
\[
 m=x_1v_1+x_2v_2
   =q_x q_v\big(1-(\varepsilon\ell/|q|^2)^2\big).
\]
The coefficient of $q_v$ is nonzero there. The first return is
selected by $q_v=0$, since a zero of $q_x$ would also annul $m$.
For a duplicated higher pair use the unchanged lower velocity.
The term in the flow direction pairs to zero against every energy
tangent under the Hamiltonian form.

Integrating the first-order terms over one full word in the constant
repetition of $P$ now gives the increment
$\varepsilon V_P(\eta)+O(\varepsilon^2)$ in
$\eta=(\theta,\ell)$, where
\begin{equation}
 V_P(\eta)=\big(C_h(P)\ell,-D_h(P)\sin\theta\cos\theta\big).
 \label{eq:slowsystem}
\end{equation}
Both points $(0,0)$ and $(\pi/2,0)$ have exactly zero slow increment
on every arc, even off the planar reference mark. They represent
the two invariant coordinate planes.

\subsection{A transverse orbit in the limiting equations}\label{sec:pendulum}

Label the two saddles $L,H$ so that $K_L<K_H$ for the frequency
under consideration, suppressing $h$ in the notation.
By \eqref{eq:slowhyp} and Proposition~\ref{prop:words}, the letter
with smaller $K_h$ is $A$ for $f$ and $B$ for $g$.
Set $u=\theta-\pi/2$, $s=-\ell$, $\alpha_P=-C_h(P)>0$,
$D_P=D_h(P)$. During a stay at $P$ the slow equation \eqref{eq:slowsystem}
is
\[
 \dot u=\alpha_P s,\qquad
 \dot s=-D_P\sin u\cos u,\qquad
 s^2+K_P^2\sin^2u=\text{constant}.
\]
Dots refer to slow time. A complete word costs $\varepsilon$,
whether it has one elementary hit or ninety. The coefficients $C,D$
are sums over that word. A fixed list of durations gives a composition
of the flows. All durations below are fixed before taking derivatives
with respect to initial data.

The left infinite tail stays at $L$. Its saddle $(-\pi/2,0)$ has the
unstable arc $s=K_L\cos u$, reaching $(0,K_L)$.
On the right infinite tail alternate first $H$, then $L$, each for
its linear quarter period $t_P=\pi/(2\sqrt{\alpha_P D_P})$.
The origin is a fixed point of the period map. Its linearization is
\[
 \begin{pmatrix}0&1/K_L\\-K_L&0\end{pmatrix}
 \begin{pmatrix}0&1/K_H\\-K_H&0\end{pmatrix}
 =\operatorname{diag}(-K_H/K_L,-K_L/K_H).
\]
The period map is a smooth local diffeomorphism, with stable space
the $s$-axis. By the local stable manifold theorem
\cite[Theorem~3.1]{AbbondandoloMajer}, its stable curve is a smooth
graph $u=G(s)$ with $G(0)=G'(0)=0$.

A finite sequence of switches connects the two curves transversely.
Starting at $(0,s_0)$, where $0<|s_0|\le K_L$, put $r=s_0/K_H$.
For $P=H,L$ use the parametrization
\[
  u=\arcsin(r\sin\varphi),\qquad s=K_P r\cos\varphi,\qquad
  \frac{dt}{d\varphi}=
  \frac{1}{\alpha_P K_P\sqrt{1-r^2\sin^2\varphi}} .
\]
The time change is strictly increasing since $|r|<1$.
Substitution gives the equations of motion, including at the turn.
Use $H$ from $0$ to $\pi/2$ in phase, then $L$ from $\pi/2$ to
$\pi$. The first arc ends at the first zero of $s$, the second
at the next zero of $u$, where $s_1=-(K_L/K_H)s_0$.
At each turn and crossing the fields are nonzero and collinear. Each fixed-time
flow carries its field to the field at the endpoint, so the transported
unstable tangent remains parallel to the current field. Repetition
produces arbitrarily small nonzero crossing velocities.

\paragraph{Adjusting the last arc.}
On the last $L$ arc choose the terminal phase in $(\pi/2,3\pi/2)$.
For small $|r|$ the stable graph is defined throughout this bracket,
and $u-G(s)$ has endpoint values $\arcsin r$ and $-\arcsin r$.
Hence there is an interior zero, where $s\ne0$. At every such zero
\[
 \sin\varphi=K_L\cos\varphi\,\frac{\sin G(s)}{s}\longrightarrow0
 \qquad (r\longrightarrow0).
\]
Thus $\varphi\to\pi$. Since the time density above converges uniformly to
$1/(\alpha_P K_P)$, both durations tend to $t_P$ for the corresponding
letter, and the correction to the last crossing tends to zero.
The determinant of the $L$ field and the stable tangent $(G'(s),1)$,
divided by $s$, is
\[
 \alpha_L+D_L G'(s)\frac{\sin G(s)}{s}\cos G(s)\longrightarrow\alpha_L>0 .
\]
For each replacement, after $m$ complete $H,L$ pairs the next
pair starts at $(0,K_L(-K_L/K_H)^m)$. Thus every sufficiently
large $m$ admits a final adjusted pair with the required
transverse intersection. The two replacements may use a common
$m$ by taking the larger threshold, although the two lists of
durations can also be fixed independently. In either case fix
both lists, including the adjusted durations, before choosing the
single detuning $\varepsilon$. All flow derivatives for these
lists are taken at fixed durations.

\subsection{Reduction along a prescribed itinerary}\label{sec:graphs}

Replace each stay of duration $t>0$ at $P$ by
$\lfloor t/\varepsilon\rfloor$ copies of its word. Apply the floor
separately to every stay, using the adjusted duration on the final
$L$ arc of the finite schedule. The left tail repeats $L$
indefinitely. On the right repeat the pair of discretized quarter
periods. For small $\varepsilon$ all these counts are positive.
Index the elementary hits of the concatenation by $i\in\mathbb Z$.
Section~\ref{sec:words}
supplies an exact planar orbit $a_i$ for this sequence at the original
frequencies, together with $A_i$ and the uniformly invertible
$\mathcal L$. The distance of a planar hit to its position on the
constant repetition of its own letter is $O(\gamma^d)$ when $d$ is
the number of complete copies to the nearer end of the stay, by the
locality estimate. Here $\gamma=0.924$. A stay is a consecutive run
of one letter. Only for a bi-infinite constant repetition is the error set to
zero. On a half-infinite stay count the distance to its finite end.
Write $z_i$ for the two planar section coordinates relative to $a_i$.
The exact lifted map has the form
\begin{equation}
 z_{i+1}=A_i z_i+Q_i(z_i,\eta_i),\qquad
 \eta_{i+1}=\eta_i+\varepsilon B_i(z_i,\eta_i).
 \label{eq:slowrec}
\end{equation}
Here all derivative estimates are spatial, with the edge and
the planar reference held fixed. We have
$Q_i=O(|z_i|^2+\varepsilon^2)$,
$\partial_zQ_i=O(|z_i|+\varepsilon^2)$, and every derivative of
$Q_i$ involving $\eta$ is $O(\varepsilon^2)$ through order three.
All remaining derivatives through order three are bounded, including
those of $B_i$. These follow from Section~\ref{sec:coordinates} by
Taylor expansion about the exact planar orbit. The function $B_i$
extends smoothly to zero detuning on each fixed edge by dividing the
slow displacement by $\varepsilon$. It is distinct from the frame
matrices of Section~\ref{sec:words}.

\paragraph{A common domain.}
Work on the real lift of the angle. Choose a smooth compactly
supported function $\chi(\eta)$ equal to one on a rectangle containing
the entire limiting slow motion and its local tail arcs with a margin.
Use absolute planar coordinates $w=a_i+z$ on the section. For a
directed edge $e$ let $H_e(w)$ be its planar return and
$T_e(\varepsilon,w,\eta)$ the fast part of the lifted return.
Use as the extended fast map
\[
 H_e(w)+\chi(\eta)\big(T_e(\varepsilon,w,\eta)-H_e(w)\big).
\]
Multiply the slow increment by $\chi(\eta)\psi_e(w)$, where
$\psi_e$ is smooth, equals one near the closed source rectangle and
is supported inside a slightly larger admissible rectangle. Such an
enlargement exists by the strict chart and crossing margins. The
terms with cutoff are extended by zero beyond their support. We use
the fast component only in this enlarged chart. By the factorization
in Section~\ref{sec:coordinates}, $T_e-H_e$ and its first detuning
derivative vanish at $\varepsilon=0$, also after spatial
differentiation. Thus the stated estimates are uniform over the
finite edge list for all $\eta$ and sufficiently small $|z|$.
The maps in absolute coordinates agree on coincident edges,
regardless of which reference orbit is used to recenter them.

On the region where the cutoffs equal one, for a full copy of the word
$P$ starting at $i$, with $k_P=1$ or $90$ elementary hits, one has
\[
 \sum_{j=0}^{k_P-1} B_{i+j}(0,\eta)
   =V_P(\eta)+O_{C^2}(\varepsilon+\gamma^d).
\]
Indeed, at $\varepsilon=0$ these terms are the first-order increments
along the corresponding exact planar arcs at fixed $\eta$. Replacing
the planar inputs by the periodic ones costs $O(\gamma^d)$ by
smoothness and the bounded word lengths. The integral formula then
sums to \eqref{eq:slowsystem}. With the cutoff the same estimate
holds on the entire lifted plane with $\chi V_P$ in place of $V_P$,
since the planar reference is in the source rectangle. All estimates
are uniform for the codes in use. We hold the code fixed in taking
derivatives. Appendix~\ref{app:blocks} gives a second proof working
in the ordinary supremum norm.

We give details of the invariant graphs because the number of fast
returns is unbounded and the itinerary changes with $\varepsilon$.
For each node $n$ and each value $\eta_n=\xi$, solve
\[
 z=\mathcal L^{-1}\big(Q_{i-1}(z_{i-1},\eta_{i-1})\big)_{i\in\mathbb Z},
 \qquad
 \eta_j=\xi+\varepsilon\sum_{i=n}^{j-1} B_i(z_i,\eta_i),
\]
where the sum for $j<n$ is oriented backwards. Work in the product
norm with weight $r=\nu$ defined above and impose also
$\sup_i|z_i|\le C_0\varepsilon^2$. This is a complete space with
the indicated metric. The first component preserves the bound for
$C_0$ large and then $\varepsilon$ small, by the unweighted inverse
bound. The inverse agrees with the weighted one by uniqueness.
The Lipschitz cost of the first component is $O(\varepsilon^2)$.
The summation has weighted norm at most $2/(1-e^{-r})$, so the
second component costs $O(\varepsilon/(1-e^{-r}))$. This is a
contraction, uniformly also for $\nu\le r\le 4\nu$.

Set $H_n(\xi)=z_n$ for this solution. By re-centering at the next
index and using uniqueness, the graphs $z_n=H_n(\eta_n)$ are
invariant for the sequence of maps. They satisfy
$\|H_n\|_{C^2}\le C\varepsilon^2$. Here are details for the
differentiation with a change of weight. Differences of solutions
are $O(|\Delta\xi|)$ in weight $\nu$, with first component
$O(\varepsilon^2|\Delta\xi|)$. Solve the differentiated fixed point
equation by the same contraction with the constant increment in the
second component. Taylor's inequality bounds the error after
subtracting this linear solution by $O(|\Delta\xi|^2)$ in weight
$2\nu$, since two factors in weight $\nu$ have product in weight
$2\nu$. For the second derivative use the same linear inverse with
the second differentials on two first variations as forcing.
These products lie in weight $2\nu$. Differences of first variations
are $O(|\Delta\xi|)$ in weight $2\nu$ by subtracting their equations.
Subtracting the linear change predicted by the second variation leaves
$O(|\Delta\xi|^2)$ in weight $3\nu$ by the third derivative bound.
The second variations vary continuously there by the same product
estimate. In each of these estimates the first component of the
differentiated solution gains $\varepsilon^2$ because a term with
only $z$ derivatives of $Q_i$ contains a first-component variation,
and all derivatives involving $\eta$ already have this factor.
Evaluation at $n$ removes the weights.
More explicitly, if $\mathcal T$ is the displayed update and $U$
its fixed point, let $P=D_U\mathcal T$ denote the pointwise
linearization including the two bounded linear solution operators.
For every weight $\nu\le r\le4\nu$, the inverse of $I-P$
has norm at most two after decreasing $\varepsilon$. The equations for
the first and second variations are
\[
 (I-P)U'[h]=(0,\mathbf h),\qquad
 (I-P)U''[h,k]=D_U^2\mathcal T[U'[h],U'[k]],
\]
where $\mathbf h$ denotes a constant sequence. Here the right side
of the second equation is interpreted with output weight $2\nu$.
The product estimates just used are
$\|xy\|_{r+s,n}\le\|x\|_{r,n}\|y\|_{s,n}$ for pointwise products,
and a shift by one has cost $\le e^{r+s}$ in the output norm.
This argument only claims the indicated derivatives with loss
of weight before evaluation. It does not require the nonlinear
substitution to be twice differentiable in a single weighted norm.

The same uniqueness shows that any bounded full variation along a
solution on the graphs belongs to their tangents. For a prescribed
$\delta\eta_n$ its equations are exactly the linearized fixed point
equations in weight $\nu$. In particular it is determined by
$\delta\eta_n$. The reduced maps on the graphs are
\[
 \eta\longmapsto
 \eta+\varepsilon B_i(0,\eta)+O_{C^2}(\varepsilon^3).
\]
They are diffeomorphisms on the lifted plane for small $\varepsilon$,
since the perturbation of the identity has Lipschitz constant less
than one. Each fixes both distinguished points exactly. For periodic
reference data the graphs are periodic by uniqueness.

\subsection{Persistence, transversality and repetition}\label{sec:persistence}

On a stay of fixed slow duration, compose the reduced maps over
each word $P$. Replacing the intermediate slow inputs by the
initial one in the first-order increments costs $O_{C^2}(\varepsilon^2)$
by the fixed bound on word length and the smooth bounds on $B_i$.
Thus each word gives one Euler step of size $\varepsilon$ for
\eqref{eq:slowsystem} with error
$O_{C^2}(\varepsilon^2+\varepsilon\gamma^d)$ on the chosen region.
The sum of the $\gamma^d$ terms is bounded independently of the stay
length, even on a subinterval of a longer stay. The product converges
in $C^1$ to the corresponding slow flow with uniformly bounded second
derivatives. Indeed the step derivative is $I+O(\varepsilon)$, its
second derivative is $O(\varepsilon)$, and the flow step has the same
first-order expansion. Summing value errors and then derivative errors,
using the geometric series and the bound $(1+C\varepsilon)^{t/\varepsilon}
\le e^{Ct}$, gives $O(\varepsilon)$ on bounded slow intervals,
including the rounding of the number of words.

Group the left tail in blocks of $\lfloor1/\varepsilon\rfloor$
copies of $L$ ending at the first switch. On the right group by complete
periods. Uniformly over all the blocks on a given tail the reduced
maps converge in $C^1$ near the corresponding fixed point to the
time-one $L$ map on the left, or the specified two-quarter-period
map on the right. The maps on a tail need not be identical because
the fast graphs depend on the entire itinerary. We use the following
elementary half-line argument to cover this case.

Let $T$ be the derivative of the limiting block at its hyperbolic
fixed point, translated to zero. Write the maps as
$Tw+R_i(w)$ with $R_i(0)=0$ and uniformly small first derivative
of $R_i$ on a sufficiently small ball. Given a small stable
projection $d$ at the start of a right tail, solve
\[
 w_j=T_s^j d+
 \sum_{0\le i<j} T_s^{j-1-i}\Pi_s R_i(w_i)
 -\sum_{i\ge j} T_u^{j-1-i}\Pi_u R_i(w_i),\qquad j\ge0.
\]
Take $\lambda>0$ smaller than both absolute logarithms of the
eigenvalue moduli of $T$. In an eigenbasis the two kernel bounds
are geometric with ratios $e^\lambda|\lambda_s(T)|$ and
$e^{-\lambda}/|\lambda_u(T)|$. First shrink the local radius,
then decrease $\varepsilon$ so the sum of the two bounds times
$\sup_i\|DR_i\|$ is below one half, also with zero weight.
Take $|d|$ small for invariance of the ball. Both kernels are summable in the
norm $\sup_{j\ge0}e^{\lambda j}|w_j|$, so the right side contracts.
Differentiating in $d$ gives the same contraction for the linear
part of the derivative equation. The curves of initial points
therefore converge in $C^1$ to the corresponding limiting stable
curve, since the block maps converge uniformly in $C^1$ and their
second derivatives are bounded. The tangent variations decay on
the tail and every bounded forward variation there lies in the same
tangent by uniqueness of the linear sums with weight zero. Reverse
the maps on the left for the unstable curve.

Continue the left local arc by finitely many left blocks to a
neighborhood of $(0,K_L)$, then by the fixed finite schedule.
The resulting arc converges in $C^1$ to the transported unstable
arc. If necessary use a fixed finite number of inverse right
blocks to extend the right local arc. The transverse intersection
proved in the limiting problem persists. Intermediate iterates
remain in the region where the cutoff was the identity, by the
same bounded-time convergence within each block and the small size
of the local arcs on the tails. The reduced connecting orbit and the
fast graphs give an exact lifted orbit.

At each end repeat the corresponding reference itinerary on the
entire line. Its constant slow solution, $(0,0)$ on the left and
$(\pi/2,0)$ on the right in the original $(\theta,\ell)$ coordinates,
gives a periodic solution on the desired coordinate plane. The
planar part is the hyperbolic periodic orbit for the same code
in the corresponding planar subsystem. Indeed the strict rectangle
bounds have a uniform interior margin over the finite edge list.
The graph correction is $O(\varepsilon^2)$ and hence lies inside
that margin for sufficiently small $\varepsilon$. Uniqueness in
the rectangles identifies the orbit.
The full section return is hyperbolic as well. A unit-modulus
multiplier would produce a bounded full variation. This variation
lies in the tangent graph, where the block return at the fixed point
is hyperbolic by $C^1$ convergence. Thus the variation must vanish.
For the left tail hyperbolicity of the grouped return also implies
hyperbolicity of the individual periodic return.

Let $i_1$ count the elementary hits of the finite middle, with the
first switch at hit zero. Set
\[
 P_-=k_L,\qquad
 P_+=k_H\lfloor t_H/\varepsilon\rfloor
     +k_L\lfloor t_L/\varepsilon\rfloor .
\]
The left endpoint is indexed by $i$ and the right endpoint by
$i-i_1$, with the first $H$ word starting at index zero of its
period. The lifted connecting orbit tends to these precise end
orbits. For fixed $\varepsilon$, a sequence of translations by full tail
periods has subsequential limits on each finite window. Its slow
coordinates converge to the distinguished point and its fast
coordinates lie within the uniform $C_0\varepsilon^2$ bound.
Uniqueness for the repeated reference gives the claimed limit.
Hyperbolicity then gives exponential convergence. A bounded full
variation on the connection lies in the tangent graph. Its slow
part must belong to both of the transported tail tangents, hence is
zero by their transverse crossing. The fast part consequently
vanishes as well.

At a distinguished plane the differential from $(\theta,\ell)$ into
the absent pair has columns $\pm q,\pm\varepsilon Jq/|q|^2$
with the same sign and determinant $\varepsilon$. Its inverse has
rows $q^t/|q|^2$ and $(Jq)^t/\varepsilon$ up to that sign, and so
has operator norm in the coordinate maximum norm
\[
 (|q_1|+|q_2|)\max\{|q|^{-2},|\varepsilon|^{-1}\}.
\]
For fixed $\varepsilon>0$ the full differential and its inverse are
uniformly bounded on the orbit by compactness and the chart
separation in Section~\ref{sec:coordinates}. The lower bound for
the differential on unit tangents can depend on $\varepsilon$.
Each prescribed sign lift commutes with the flow. A signed periodic
return becomes a physical periodic return after at most squaring,
so this bounded-variation test also applies to its physical lift.
The original system is Hamiltonian with form
$\sum_i h_i^{-1}\,dx_i\wedge dv_i$ and Hamiltonian $E/2$.
The sign changes are symplectic as well. Each hyperbolic end therefore has two stable and two unstable
directions on the four-dimensional section. Their transported
planes have trivial intersection, proving transversality there.

\paragraph{Joining the two replacements.}
For each $h$ write $L_h$ for its smaller-$K_h$ letter. The first
replacement starts at $L_f(f,g)$ and ends at a two-mode periodic
shadow $Q_f(af,g)$ of the alternating itinerary. The second starts
at the continued saddle $L_g(af,g)$ and ends at $Q_g(af,ag)$.
In this second application the other frequency has changed by
$O(\varepsilon^2)$, as allowed in the estimates. The reference
letters and all slow constants are still computed at $(f,g)$.

There is a transverse planar connection on $(af,g)$ from $Q_f$ to
$L_g$. Indeed use the alternating planar reference on the whole
left tail. At the start of an $H_f$ run continue that letter
forever to the right. In fact $H_f=L_g=\mathsf B$, and on the
other planar link $H_g=L_f=\mathsf A$. The planar estimates apply with
$O(\varepsilon^2)$ map changes. The periodic solution on the left
is exactly $Q_f$ by uniqueness, since at the distinguished slow
point the lifted section maps are the planar maps on this support.
The right endpoint is the hyperbolic continuation of $L_g$.
The same construction on $(af,ag)$ joins $Q_g$ to $L_f(af,ag)$.
This last orbit is the time rescaling of $L_f(f,g)$.

\paragraph{Physical periods and signs.}
The signs applied at a hit are $(-1,-1)$ except at node 90, where they
are $(-1,1)$, in lower and higher order. Thus a whole $\mathsf A$
word contributes $(-1,-1)$ and a $\mathsf B$ word contributes
$(1,-1)$. Use twice the indicated number of hits, $2P_-$ or
$2P_+$, for a full physical return. Its duration is the sum of the
actual flight times. The starting hit indices sampled on a switch are $2kP_-$
for $k\le0$ on the left and $i_1+2kP_+$ for $k\ge0$ on the right. In particular the
left grouping used in the slow comparison need not be the
period used at a join.

Write $\sigma_h$ for the componentwise product of the sign vectors over the finite middle $0\le i<i_1$ of the switch
replacing $h$. Give both copies the sign of the replaced mode.
The planar splice at a word boundary uses the same signs at its
two origins. Thus the four successive source orientations are
\[
 (1,1),\qquad \sigma_f,\qquad \sigma_f,\qquad
 d=\sigma_f\sigma_g .
\]
At the last arrival the first word $\mathsf A$ has the exact
antiperiod $Z(t+\tau_{\mathsf A})=-Z(t)$, where $Z$ denotes its
initial two-mode trajectory and $\tau_{\mathsf A}$ its single
flight time. Put $\Delta=0$ if $d_f=1$ and
$\Delta=\tau_{\mathsf A}$ otherwise. The final trajectory in
the last orientation is $d Z(at)$, with signs acting on modal
pairs. At time $(t+\Delta)/a$ it equals
$(1,d_f d_g)Z(t)$. This preserves the positive lower velocity
at the common mark of Section~\ref{sec:generations}. The remaining
higher reflection is a symmetry. The return time in the last
clock is the initial return time divided by $a$. This phase
calculation concerns the nominal frequencies.

All four connections are transverse on the sections of their
respective active systems. For fixed small $\varepsilon$, each
involves finitely many marked returns in its end periods.
In fixed-energy charts the marked return maps and their local
inverses depend smoothly on the active frequencies. Apply
Robbin's parameterized local stable manifold theorem
\cite[Theorem~4.1]{Robbin} to the return and its inverse for the
stable and unstable disks, respectively. For each required finite
order the uniform differentiability hypotheses hold on smaller
relatively compact chart and parameter neighborhoods. Continue
the disks for a fixed finite flight to a common section. There
transversality and the implicit function theorem give a nearby
connection for all nearby frequencies at the same energy.
A shared periodic orbit has the same continuation
on both adjacent edges by local uniqueness in its supporting pair.
After a common frequency scaling one can therefore concatenate
copies of this pattern, choosing the sign lifts to agree at each
common endpoint. The construction imposes no ordering between
intervening frequencies that belong to different steps. This proves
Proposition~\ref{prop:chain}.\qed
\section{From a finite itinerary to an unforced string}
\label{sec:generationproof}

\begin{proposition}[Cascade]\label{prop:cascade}
Fix $\beta,E>0$, $0<f<g$ and $1<a<g/f$.
Use the modal variables $(x_i,v_i)$ and the energy with primitive
$M_\beta(s)=\beta s+s^2/2$. Suppose a finite itinerary of periodic
orbits on this energy surface has supports
\[
 (f,g)\longrightarrow(af,g)\longrightarrow(af,ag),
\]
allowing finitely many intervening transitions on unchanged supports.
The last orbit agrees with the first after multiplying both frequencies
by $a$, up to modal signs and phase. On each edge, in the subsystem of
the union of its two supports, require both end orbits hyperbolic
and the connecting orbit transverse on a fixed-energy section.
Thus a switch of frequencies uses a four-dimensional section, and a
planar transition uses a two-dimensional one. Assume both active modes
of every periodic orbit are nontrivial.

Then there exist real smooth data and a smooth solution of
\eqref{eq:string} with the energy conservation and terminal behavior
of Theorem~\ref{thm:classical}.
\end{proposition}

The proof retains the passive modes throughout, since a planar
transition changes which modes must be propagated on each edge.
The order of parameter choices matters. We first fix the itinerary,
the compact frequency ranges, the signs, the common marks and the
cuts. The estimates in Section~\ref{sec:far} determine a band width
$K$ from these choices. Only then do we choose periodic frequency
factors and a waiting rule on the infinite itinerary. We take the
initial waiting parameter $J$ sufficiently large, choose an integer
frequency scale $R$, and keep all these choices fixed as the number
$N$ of generations tends to infinity.

\subsection{Generations, marks and section maps}\label{sec:generations}

Use labels $i=(l,d)$ with generation $l\ge0$ and $d\in\{F,G\}$.
Write $F_l,G_l$ also for the labels themselves.
Generation $j$ consists of one copy of the itinerary. Its switches
are
\[
 (F_j,G_j)\longrightarrow(F_{j+1},G_j)
 \longrightarrow(F_{j+1},G_{j+1}).
\]
Let $L$ be the number of edges per generation, including the planar
ones. Number all marks $m=0,1,\ldots$ in chronological order with
$j(m)=\lfloor m/L\rfloor$. Edge $m$ starts at mark $m$.
Each label is introduced once, stays in the support until removed
once, and then never returns. For the finite problem use $N$ complete
generations, ending at mark $NL$, with just the labels $0\le l\le N$.

The ideal frequencies will be
\[
 \Omega_{l,F}=a^l f b_{l,F},\qquad
 \Omega_{l,G}=a^l g b_{l,G},
\]
where the $b$'s are close to one. In generation $j$ the ideal time unit
is $a^{-j}$. The common multiplier of all active frequencies changes
only time. For each periodic orbit mark a crossing $x_F=0$, $v_F>0$
of its active $F$ oscillator. Such crossings follow from positivity
of the coefficient and uniqueness for the oscillator equation.
Use a return near a full physical period, allowing intermediate
crossings. Lift the edges of one generation successively so their
common end orbits agree. If the last orbit differs from the rescaled
first by a negative $F$ sign, reflect the newly introduced $F$ pair
on its introduction edge and all subsequent edges of this generation.
It vanishes at the source of that switch. In the four-edge application
one can also absorb this sign by a phase shift on $L_f=\mathsf A$,
whose single hit negates both pairs. Thus only a $G$ sign can remain.
Use the same positive crossing at each shared end, allowing this
reflection at the last end. Start with the unreflected lift at mark
zero. In each new generation reflect the incoming $G$ pair wherever
it occurs if required to match the preceding end. Impose no closing
sign at $NL$. There are only two lifts per edge, and reflections
preserve the coefficient $c$.

At mark $m$ write $h_m$ for the supporting frequencies in units
of generation $j(m)$ and choose one full period $T_m$ in these
units, taking a common multiple if needed. On either incident
edge of generation $j$ use
\[
 \lambda h_m,\qquad T_m/\lambda,\qquad
 \lambda=a^{j(m)-j}.
\]
In particular $\lambda=a$ on the incoming side of a new generation.
Both sides use physical time $a^{-j(m)}T_m$. After time rescaling
the supported return germs agree by local uniqueness of the
transverse crossing near this period. Reflection in the free $G$
pair conjugates the derivative by $\pm I_2$, leaving the matrix
unchanged. Each off-support frequency also scales by $\lambda$, so
the passive period transfer in the original $(x,v)$ coordinates
is identical on the two sides. On a switch it is the external
diagonal block for that label. The full sections on adjacent
edges can have different dimensions.

Choose the sign branches, marked phases and cuts by continuation
from the nominal pattern using only the active frequencies, before
making any spectator exclusions. The section chart omits the active $F$ pair,
recovering its velocity from energy. The active $G$ pair is the
internal coordinate. On a switch there is also an external coordinate,
the new label on the initial side and the removed label on the final
side. All these coordinates are the original $(x,v)$ pairs, unchanged
when the time unit changes.

Hyperbolicity gives a smooth continuation of each marked periodic
point in its own two frequencies. The external zero remains zero
in a larger subsystem. A transverse intersection on an intermediate
section persists smoothly by the implicit function theorem applied
to the local invariant manifolds continued for finite time.
The parameter dependence used here is that of
\cite[Theorem~4.1]{Robbin}, applied also to the inverse return.
We thus fix a compact neighborhood of the nominal frequency factors,
with nonempty interior, on which every edge and the shared marked
orbits persist. We can make the factors independent in a small product
of intervals. The continuation at a support depends only on its two
frequencies, and that of an edge only on its active union.

Cut each connection on the marked sections sufficiently far into
the two tails. Use a single section map for the finite flight between
cuts and period returns on the tails. The corresponding durations in
generation units lie in a fixed compact subinterval of $(0,\infty)$.
At distance $d$ returns from its cut a tail point is within
$C e^{-\mu d}$ of the mark, where $\mu>0$ can also be chosen below
all absolute logarithms of the moduli of the hyperbolic multipliers
on the appropriate sections. These bounds are uniform after shrinking
the product of intervals. At the mark the derivative on a switch
section is block diagonal in internal and external coordinates.
The off-support oscillator has zero first-order effect on the
coefficient, and the time correction in its own derivative vanishes.
Its $2\times2$ block is the passive period transfer. It has determinant
one, as does the internal return derivative at a periodic point by
Hamiltonian section invariance. In particular each block has one stable
and one unstable line.
By compactness, decreasing $\mu$ if needed, the unstable and
stable multipliers of each such block have moduli at least $e^\mu$
and at most $e^{-\mu}$ respectively, and the absolute determinant of
unit vectors on the two lines is at least $\mu$. Indeed the lines
vary continuously as unoriented lines. Choose an ordered unstable
and stable unit basis once per matrix, using the identical basis
for equal matrices. Its norm and inverse norm are uniformly bounded.
These margins concern the active sections, including the external
blocks of switches. No spectral margin on other passive labels
has been used.

Choose constants
\[
 0<\alpha<\mu/4,\qquad 0<\kappa<(\log a)/5,\qquad
 H_l=(J+l)^2,\qquad \delta_l=e^{-\kappa(J+l)},\qquad
 R_l=e^{-\alpha H_l/4}
\]
with $J$ a large integer. Each mark has its own number of returns
$n_m$ satisfying
\[
 H_{j(m)}\le n_m\le H_{j(m)}+C_K ,
\]
to be selected below for a fixed band width $K$.
The middle node $C_m$ is $n_m$ returns after the preceding cut
and $n_m$ returns before the following one, omitting the missing
half at either global end. An edge is the segment $C_m$ to $C_{m+1}$.
Its reference is the truncated connecting orbit.
The two references at a middle can have different internal values,
both within $C e^{-\mu n_m}$ of the same marked value.
External coordinates on opposite incident switches, if both occur,
are distinct labels. At a shared middle the external endpoint of
one incident switch is the very same slot as its passive value on
the other incident edge. There is just one entry for this label.

\subsection{Passive bands and the boundary lines}\label{sec:bands}

In any one time unit a passive pair satisfies
\[
 x'=\rho v,\qquad v'=-\rho c x,\qquad -x''=\rho^2 c x .
\]
Its transfer has determinant one. A label $i=(l,d)$ with $l>0$
is passive before the middle starting its introduction switch.
Its past band is the part of this passive prefix on generations
$|j-l|\le K$, read forward. A label with $l<N$ is passive after the
middle ending its removal switch. Its future band is the part of
this suffix on generations $|j-l|\le K$, read backward.
Take an integer $K\ge1$. Each band runs from its outer end to its
inner end at the switch.
Every nonempty band ends in a hyperbolic half-stay by the switch
hypothesis. Its limiting line is the unstable line there in the
direction of travel, thus the forward stable line for a future band.

For the four edges in Section~\ref{sec:conclusion}, write $[u,v)$ for the edges
$m=u,\ldots,v-1$, listed in chronological order. Put
$m_-(l)=4\max(0,l-K)$ and $m_+(l)=4\min(N,l+K+1)$.
The two switches in generation $j$ are edges $4j$ and $4j+2$.
Excluding the switch itself on each side gives
\[
\begin{array}{ccc}
\toprule
 \text{Label} &\text{Past band }(0<l\le N)&\text{Future band }(0\le l<N)\\
\midrule
 F_l &[m_-(l),4l-4)&[4l+1,m_+(l))\\
 G_l &[m_-(l),4l-2)&[4l+3,m_+(l))\\
\bottomrule
\end{array}
\]
In particular the past band of $F_1$ is empty, whereas the future
band of $G_{N-1}$ consists of the last planar edge. For $N=1$ the
four bands, in the order past $F_1$, past $G_1$, future $F_0$,
future $G_0$, are $\varnothing,[0,2),[1,4),[3,4)$.

On a reference return write $U$ for the passive limiting period
matrix at its marked orbit and divide each return transfer by
$g_U=\max|\operatorname{spec}U|$. Use the same divisor for the inverse
and divisor one on a central flight. Let $P$ be the full band product
and $D$ the product of its divisors. We arrange that all normalized
subproducts are uniformly bounded by $C_K$, and, for each nonempty band,
\begin{equation}\label{eq:genband}
 \|P/D\|\ge c_K>0,\qquad
 \|(I-ee^t)P/D\|=o(1)
\end{equation}
as $J\to\infty$, uniformly in the truncation. Here $e$ is a unit
vector on the limiting line at the inner end. Constants with subscript
$K$ may depend on the ideal frequencies chosen for this band width.

\paragraph{Independent frequency choices.}
Take a common open interval $(b_-,b_+)$ about one whose closure
lies in the permitted range for each factor. The active frequencies
in generation units are bounded above by $a g b_+$. The duration
bound and $\mu,\alpha,\kappa$ are already fixed. Thus the coefficients
of $H_l$ in the two far estimates of Section~\ref{sec:far} can be
made small by increasing $K$ uniformly on this box. A fixed band
multiplier can be absorbed later by increasing $J$, as can a fixed
constant in the jump bound since $\sup_j H_j\delta_j\to0$.
Take $K$ large enough that labels more than $K$ generations apart
have frequency ratio outside $[1/2,2]$ for every allowed choice of
the factors. Its further size requirements are given below and are
independent of the specific factors. Choose the $b_{l,d}$ periodic
in $l$ with period $p>2K+6$, varying all $2p$ entries independently.
Within any band a passive label has an independent factor after
fixing all frequencies of any one edge on which it is passive.
In fact the active generations belong to $\{j,j+1\}$, so their
distance from $l$ is at most $K+1<p$. A factor with the same
residue and the same letter would be the label itself. This
also applies to a planar edge with unchanged support. Conditional
on the other $2p-1$ factors the active connection and its coefficient
are fixed and the tested frequency is proportional to the remaining
factor. The sign choices form a finite list and all exclusions can
be imposed for all of them.
We may exclude coincidences of distinct labels, since comparable
pairs have only finitely many types modulo $p$. Consequently distinct
ideal frequencies have a uniform relative separation.

For a fixed marked pair the passive trace as a function of $\rho$
is real analytic. Its expansion over a period $P_0$ is
\[
 2-\rho^2 P_0\int_0^{P_0}c(s)\,ds+O(\rho^4),
\]
by iterating the integral equation. The quadratic term is nonzero.
We exclude the countable family of trace values $2\cos(\pi u)$,
$u\in\mathbb Q$, for passive returns in bands. For each value the
exceptional set is discrete in $\rho$ by real analyticity.

On a band edge where the passive block is hyperbolic at both ends,
we also exclude nonzero passive solutions decaying at both infinities
of the full connection. At fixed active frequencies let $x_1,x_2$
be such solutions for distinct positive $\rho_1,\rho_2$. Integration
by parts gives
\[
 (\rho_1^2-\rho_2^2)\int_{\mathbb R}c(t)x_1(t)x_2(t)\,dt
 =\big[x_1x_2'-x_1'x_2\big]_{-\infty}^{+\infty}=0.
\]
Exponential decay also holds for the derivatives, by the tail
equations. Thus the exceptional frequencies give orthogonal nonzero
vectors in the separable space $L^2(\mathbb R,c(t)\,dt)$ and are
at most countable.

The trace tests are measurable by continuous dependence. For the
second exclusion take a unit vector at one cut and transport it to
the $r$-th return from each cut toward its respective infinity,
including the central flight on one side. For fixed $r$ both
transports vary continuously in the factors and the vector.
For an integer $m\ge1$, require both resulting norms to be at most
$m e^{-r/m}$ for all integers $r\ge0$. This is a closed condition
on the product of the factor box and the unit circle. Its projection
onto the factor box is relatively closed by compactness of the
circle. Take the countable union
over $m$ and intersect with the open set of hyperbolicity at both
ends. This gives exactly the second exceptional set, since the tail
argument below shows exponential decay for every bounded solution at
a hyperbolic end, and the transfers between returns are bounded.
The one-dimensional slices in the independent passive factor are
null. Fubini's theorem therefore removes only a null set of the
factor box.
Fix admissible factors. Up to time units and signs the resulting
edges and passive period matrices within the bands form a finite list.

\paragraph{Products on a half-stay.}
At distance $h$ from the cut a passive return is
$U+O_K(e^{-\mu h})$, in the same $(x,v)$ coordinates on both
sides of a middle. In an adapted norm $\|U/g_U\|=1$ by diagonalization
or conjugacy to a rotation. Thus every normalized subproduct on
a half-stay is bounded by a constant times
$\prod_{h\ge0}(1+C_K e^{-\mu h})$. Replacing factors at $h\ge R$
by their limiting ones costs $O_K(e^{-\mu R})$ by telescoping.
There are boundedly many half-stays and central flights per band
for fixed $K$. This proves the subproduct bound.

At an elliptic stay the incoming product from the cut toward the
middle has form $U^n B+o(1)$ and the outgoing one $B' U^n+o(1)$,
with fixed invertible $B,B'$. Factoring the bounded powers at
the middle gives Cauchy limits by the replacement estimate, and the
limits have determinant one. At a hyperbolic stay,
$(U/g_U)^n$ up to the expanding sign is the unstable projection
plus $g_U^{-2n}$ times the stable projection. More precisely, let
$\sigma$ be the sign of the expanding eigenvalue and $\Pi_u$ the
unstable projection. Write $A_n$ for the incoming product of $n$
returns starting at the cut, multiplied by $(\sigma/g_U)^n$.
Replacing the last $n-r$ factors by $\sigma U/g_U$ and using the
spectral decomposition gives
\[
 \|A_n-\Pi_u A_r\|\le
 C_K\big(e^{-\mu r}+g_U^{-2(n-r)}\big),\qquad 0\le r\le n .
\]
Comparing two long products at the same $r$, then letting $r$
increase, proves convergence with image contained in the unstable
line. For a product starting at distance $r$ from the cut the same
replacement estimate puts its limit within $C_K e^{-\mu r}$ of
$\Pi_u$. This limit is nonzero for large $r$. Multiplication on the
right by the invertible $A_r$ proves that the full limit has rank one.

To identify the kernel, denote the passive transfer at step $r$ by $T_r$,
write $b=\sigma g_U$, and let $L_r$ be the signed normalized limit
starting at this step. We have $L_r A_r=L_0$ by concatenation and
$\|L_r-\Pi_u\|\le C_K e^{-\mu r}$. For $z_0\in\ker L_0$, put
$z_r=b^r A_r z_0$. Then $L_r z_r=0$, whence
$\|\Pi_u z_r\|\le C_K e^{-\mu r}\|z_r\|$. The identity
$U=b^{-1}I+(b-b^{-1})\Pi_u$ gives
\[
 \|z_{r+1}\|\le
 \big(g_U^{-1}+\|T_r-U\|+
       |b-b^{-1}|\|L_r-\Pi_u\|\big)\|z_r\|.
\]
The multiplier is eventually bounded by a fixed number less than one.
Thus $z_r$ decays exponentially. Conversely any bounded solution has
$A_r z_0=b^{-r}z_r\to0$, hence $z_0\in\ker L_0$. This identifies the
kernel with the forward decaying line. The argument uses only
hyperbolicity at this end and the exponential approach of the
coefficients, so it also applies before the frequency exclusions.

The outgoing normalized limit has kernel the stable line at the
middle and image the backward decaying line at its cut. This follows
by reversing the argument, using
$\operatorname{adj}(P/D)=P^{-1}/D$ for a determinant-one $2\times2$
matrix $P$.

\paragraph{Selecting the waits.}
Work in chronological order, also for bands eventually traversed in
reverse. At a shared hyperbolic middle the unstable image and stable
kernel are transverse. Between two consecutive hyperbolic stays
with no elliptic stay between them, a zero contraction of the two
rank-one limits across the flight would give a solution decaying
at both ends, already excluded. Exponential decay at the return
nodes implies the same in continuous time by the uniform bounds on
arcs. Otherwise use the last intermediate elliptic mark $m$.
Its two powers combine to $U^{2n_m}$, since the marks coincide.
In real rotation coordinates the scalar contraction of the rank-one
factors across the intervening invertible matrices has absolute value
\[
 |w|\,|v|\,|\cos(2n_m\theta+\zeta)|.
\]
Here $\theta/\pi$ is irrational. The incoming vector uses only earlier
waits and the outgoing covector uses none. Both lengths are uniformly
bounded above and below because there are finitely many types and
boundedly many invertible factors with bounded inverses.

Make the tests on the infinite itinerary. A mark used for a test
is strictly inside its band, so the outgoing edge has
$|j(m)-l|\le K$. For a fixed label the past and future bands are
disjoint and a given elliptic mark can be the last intermediate
mark of at most one gap between successive hyperbolic stays.
Thus there are at most $M_K=2(2K+1)$ tests at any mark.
In chronological order truncation at a complete generation deletes
a suffix of the list of half-stays and flights for any retained
band. It cannot introduce a new consecutive pair of hyperbolic
half-stays. A surviving intermediate elliptic mark still has
both halves. Thus no new tests appear even for bands eventually
traversed in reverse. The scalar between the two halves at an
unchanged hyperbolic mark is already nonzero by the common
projection.

We can use a waiting window of exactly $M_K+1$ integers. Over the
finite list of elliptic angles $\theta$, put
\[
 2\eta=\min_{\theta,\ 1\le d\le M_K}|\sin(2d\theta)|>0 .
\]
Positivity follows from irrationality of $\theta/\pi$. If the list
is empty take $\eta=1/2$. A test excludes at most one integer in
$[H_{j(m)},H_{j(m)}+M_K]$ by the criterion
$|\cos(2n_m\theta+\zeta)|<\eta$. Indeed, if two distinct integers
$a_0<b_0$ failed, then $x=2b_0\theta+\zeta$ and
$y=2a_0\theta+\zeta$ would satisfy
\[
 2\eta\le|\sin(x-y)|\le|\cos x|+|\cos y|<2\eta .
\]
At most $M_K$ integers are therefore forbidden. Choose the least
surviving integer at each mark in chronological order. This defines
an infinite schedule for each $J$ before choosing $N$. Use its
$n_0$ on the first outgoing half and its $n_{NL}$ on the last
incoming half. For $J\ge1$ and $J^2\ge M_K$ we have
$n_m\le2H_{j(m)}$, so an edge of generation $j$ has at most
$2H_j+1+2H_{j+1}\le11H_j$ steps, including its central flight.
All scalar contractions in each limiting product are now bounded
away from zero. Outer elliptic pieces have bounded inverses. The
last hyperbolic image is the unstable line in chronological order,
and at a hyperbolic start the kernel is the stable line.
The adjugate identity reverses these claims for the opposite
orientation. The uniform replacement estimates give
\eqref{eq:genband}.

\paragraph{Actual lines.}
These estimates persist for transfers perturbed by a total
$o(1)$ in matrix norm per band, keeping the reference divisors.
Expansion in the error factors with total norm $\xi$ costs at most
$C_K(\exp(C_K\xi)-1)$ by the subproduct bound. For an empty band
take $P=I$ and $D=1$. Choose a unit vector $e$ on the forward
unstable line of the external block at the source for an empty past
band, or on the forward stable line at the target for an empty future
band. These lines exist by the switch hypothesis, independently of
the presence of any passive returns. In all cases put
\[
 z_* = \frac{P^t e}{|P^t e|^2},\qquad
 \ell=\operatorname{span}(Pz_*).
\]
This choice adapts the normalization in~\cite[(4.4)]{XuGSQG}.
There the transported pairing determines a scalar initial component
from the source and a later boundary condition. Here the passive
equation is homogeneous. We normalize the pullback $P^te$ of the
endpoint functional so that $e^tPz_*=1$ and leave the amplitude on
$\ell$ free for the active matching problem.
For an empty band this gives $z_*=e$ and $\ell=\operatorname{span}(e)$
exactly. For a nonempty band $|P^t e|\ge c_K D/2$ for large $J$.
Every prefix applied to $z_*$ is bounded by a fixed constant,
since its divisor product is at most $D$. Also $e^t Pz_*=1$
and $Pz_*$ tends to $e$. In fact the perpendicular part has norm
at most $\|(I-ee^t)P/D\|\,D/|P^te|=o(1)$.
For a reversed band the error of an individual inverse is bounded
by the same error in Euclidean operator norm, since adjugation of
a two-by-two matrix is linear and norm preserving. Thus $\ell$ varies continuously with the
transfers and tends uniformly to the limiting line. Every vector
on $\ell$ propagates outward throughout the band at a cost bounded
by $C_K$ times its length, using the inverses of exactly those
transfers that defined $P$. Indeed if $P=P_2P_1$ then back-propagating
$\lambda Pz_*$ through $P_2$ gives precisely $\lambda P_1z_*$.
The normalization $e^tPz_*=1$ implies $|\lambda|\le|\lambda Pz_*|$.
This identity avoids any estimate on a large unnormalized inverse.

\subsection{A uniform linear inverse including the joins}\label{sec:inverse}

On each edge use the fixed-energy section maps $F_s$ in its active
subsystem at the ideal frequencies. Here $s$ numbers successive
section nodes, and at a middle we keep two copies of the internal
coordinate. Write $a_s$ for the edge reference, $A_s=DF_s(a_s)$.
For corrections $w_s$ on a generation $j$ edge use the maximum norm
with denominators
\[
 \delta_j\quad\text{internally},\qquad
 \delta_j e^{-\alpha d_s}\quad\text{externally}.
\]
The external coordinate is present only on switches.
The distance $d_s$ counts returns from the cut on that side of the
edge, with zero at either cut. Consider the recurrence
\[
 w_{s+1}-A_s w_s=r_s
\]
on every step, including the chart change on each central flight.
Prescribe the difference of the two internal corrections at every
shared middle. At the first and last nodes require the internal
correction to lie on the initial unstable and final stable line,
respectively. At each switch prescribe the perpendicular projection
of the initial and final external corrections relative to the
corresponding selected lines $\ell$. Measure $r_s$ in the receiving
norm, the join data with the smaller of the two internal denominators,
and the projected data with the corresponding endpoint denominators.
End conditions on internal corrections may similarly be given
inhomogeneous perpendicular projections.

For all sufficiently large $J$ and lines uniformly close enough to
their limits, this system has a bounded inverse independent of $N,J$.
If there are $M$ edges and $S$ switches, solving the recurrences
alone leaves $2M+2S$ free initial scalars. There are $2(M-1)$ join
equations, two global end equations and $2S$ projections on switches.
For the four edges of Section~\ref{sec:conclusion} the counts are $M=4N$, $S=2N$
and $12N$ remaining scalars, matched by $(8N-2)+2+4N=12N$
conditions. The switch which changes $F$ changes the omitted oscillator
at the flight, while retaining the same internal
$G$ slot. The switch which changes $G$ changes that internal slot,
while retaining the marked $F$. The two charts have the same
dimension on both sides of either flight. It remains to prove
the uniform estimate.

Otherwise let $J$ tend to infinity and the line errors to zero, with
corrections of weighted norm one and data tending to zero. Extract
a local limit of normalized coordinates about a maximizing node.
This is possible by diagonal extraction, the finite list of edge
types and bounded ratios of adjacent internal denominators.
The lengths of all half-stays tend to infinity.

\begin{itemize}
\item Near a cut, divide throughout that edge by $\delta_j$ and
discard the remaining exponential weight. The limit is a nonzero
bounded full variational solution along the connection. On a tail
the bounded forward solutions are exactly the stable tangent space,
and the corresponding backward solutions the unstable tangent space.
Indeed in a fixed eigenbasis far out on a forward tail write the
recurrence as $z_{r+1}=(D+E_r)z_r$, $r\ge0$, with
$\|D_s\|,\|D_u^{-1}\|\le q<1$ on the stable and unstable blocks
in the maximum norm. Choose the starting point so that
$\eta_*=\sup_r\|E_r\|<1-q$. A bounded solution with zero initial
stable component satisfies
\[
 z_r^s=\sum_{k=0}^{r-1}D_s^{r-1-k}(E_kz_k)^s,\qquad
 z_r^u=-\sum_{k=r}^\infty D_u^{r-1-k}(E_kz_k)^u .
\]
The second identity follows by iterating backward from a bounded
terminal value and sending the terminal index to infinity. Thus
$\|z\|_\infty\le\eta_*\|z\|_\infty/(1-q)$, proving uniqueness
for each prescribed initial stable component.
On a sufficiently small stable disk the restricted return is a
contraction in an adapted norm. Its tangent vectors therefore give
that dimension of bounded variations
\cite[Theorem~3.1]{AbbondandoloMajer}. The same holds backward.
The section maps are invertible
along the connection, so transversality rules out a common nonzero
variation on the central section.
\item Far from the cuts, the conjugated derivatives tend to block
diagonal constants on either half-stay. In the notation of
this section put $W_s=\delta_j\operatorname{diag}(I_2,
e^{-\alpha d_s}I_2)$ on a switch. The conjugated matrix is
$W_{s+1}^{-1}A_s W_s$. In fact on a switch return
the external output has form $T(u,z)z$, with $u$ internal and
$z$ external. Its derivative in $u$ is $O(e^{-\mu d_s})$ at the
reference, hence is $O(e^{-(\mu-\alpha)d_s})$ after weighting.
The other off-diagonal block is $O(e^{-\alpha d_s})$ by boundedness
of the unweighted derivative. The external diagonal block acquires
the factor $e^{-\alpha}$ on the initial side and $e^\alpha$ on
the final side. Both remain hyperbolic with unchanged splitting.
Away also from middles, a bounded full orbit of the limiting constant
hyperbolic matrix must vanish.
\item Near a middle the two internal half-lines join to give a
bounded full orbit of the same hyperbolic period derivative, after
using the same internal denominator on both sides. The ratio
between the two original denominators is in $[e^{-\kappa},e^\kappa]$,
so a nonzero normalized limit is preserved. The join error
vanishes. At a global end the prescribed internal line instead
forces zero on the single half-line. Each external half-line present
there or at a middle starts on the unstable line for forward time
or ends on the stable line for backward time. Thus boundedness
forces zero on it too.
\end{itemize}
Each possibility contradicts the normalized maximum. This proves
the estimate, and finite-dimensional squareness gives existence
and uniqueness.

\subsection{Finite trial systems and an energy offset}\label{sec:trial}

Ghisi and Gobbino~\cite[Remark~8.3]{bill} suggest approximating a
fixed frequency ratio by ratios of integers for a possible periodic
realization. We first work with the Dirichlet sine spectrum. We first choose the factors to control the passive
transfers, then bound the rounding errors uniformly in the number
of generations.

Choose an integer $R\ge e^{4\kappa J}$ and use the integer sine
frequencies $\omega_i=\lfloor R\Omega_i+1/2\rfloor$. Relative separation
and a common positive lower bound on $\Omega_i$ imply
$R|\Omega_i-\Omega_{i'}|>1$ for $i\ne i'$ once $J$ is large.
Thus all $\omega_i$ are distinct and positive. Use time $\tau=Ra^j t$
on generation $j$, so $\rho_i=\omega_i/(Ra^j)\asymp a^{l-j}$ for
$i=(l,d)$. The absolute error in the scaled frequency satisfies
\[
 |\rho_i-a^{-j}\Omega_i|\le\frac1{2Ra^j}
 \le \tfrac12 e^{-4\kappa J-j\log a}=O(\delta_j^2).
\]
The comparison constants here can be fixed before choosing $K$,
using the original compact factor intervals.

Let $\varphi_n(x)=\sqrt{2/\pi}\sin(nx)$ for integers $n\ge1$. These
functions are orthonormal for Lebesgue measure and complete by odd
extension to $(-\pi,\pi)$ and completeness of the trigonometric system.
They vanish at both endpoints and $A\varphi_n=n^2\varphi_n$.
For $q\ge0$ the spectral domain $D(A^q)$ consists of the functions
$z\in L^2$ for which
\[
 \|A^q z\|^2=\sum_{n\ge1}n^{4q}|\langle z,\varphi_n\rangle|^2
\]
is finite. Write the finite solution as
$w(t)=\sum_i w_i(t)\varphi_{\omega_i}$ and set
$x_i=\omega_i w_i$, $v_i=\dot w_i$, $Z_i=(x_i,v_i)$.
We allow constant offsets $B,G$ and use the equations in generation
time and their energy relation
\begin{equation}\label{eq:genenergy}
 \begin{aligned}
 x_i'&=\rho_i v_i,\qquad v_i'=-\rho_i c x_i,
 & c&=\beta+\sum_i x_i^2-B,\\
 \sum_i v_i^2+M_\beta\Big(\sum_i x_i^2-B\Big)&=E+G .
 \end{aligned}
\end{equation}
For a trial, assign coordinates at every section node except for
the omitted $F$ pair. At a shared middle identify the two copies
of each stored pair, including a pair external on one side and
passive on the other. In the following closed convex constraints
use the maximum norm on each pair. Conversion to or from Euclidean
length in the transfer estimates costs at most a factor two.
\begin{itemize}
\item On an edge in generation $j$, active coordinates differ from
their reference by at most the corresponding denominators of the
linear inverse.
\item Every passive coordinate $i=(l,d)$ satisfies $|Z_i|\le R_l$.
Use the same bound on external coordinates at switch endpoints,
including global endpoints.
\item On each step of a generation $j$ edge, for all $l<j$ require
$|Z_i(s+1)-Z_i(s)|\le C_{\rm slow}\rho_i R_l$.
Such labels are passive throughout this and all later edges.
\end{itemize}
Here $C_{\rm slow}$ is a fixed large constant from the uniform
duration and coefficient bounds below. The trial set is compact by
closedness and boundedness in finite dimension. For an initial
trial use the active references inside edges. At every middle,
including both global ends, use the common marked internal value
and set any external entry to zero. Set every passive entry to
zero. At $C_m$ the changes in the active slots are bounded by
$C e^{-\mu n_m}$. On either incident edge of generation $j$,
\[
 \frac{C e^{-\mu n_m}}{\delta_j e^{-\alpha n_m}}
 \le C\exp\bigl(-(\mu-\alpha)H_j+\kappa(J+j)\bigr)=o(1)
\]
uniformly, since $j(m)\ge j$. Thus both active bounds hold, the
two copies agree and every required slow difference vanishes.

Use terminal values at $C_{NL}$ to set the offsets, writing
$B=B_N$, $G=G_N$ throughout the finite problem, where
\[
 B_N=\sum_{l<N,\,d}x_{l,d}(C_{NL})^2,\qquad
 G_N=\sum_{l<N,\,d}v_{l,d}(C_{NL})^2 .
\]
These sums exclude $(N,F)$ and $(N,G)$, both of which remain in
the equations of motion. Every included pair is passive on the last
edge or external at its final endpoint. Thus
$0\le B,G\le 2\sum_{l\ge0}R_l^2$ and $B<\beta/2$ for large $J$.
The offsets depend continuously on the input table. They are fixed
on every arc of this trial, including across changes of generation.
For a node on an edge of generation $j$, write $\mathcal P$ for
the labels outside the active union of that edge. Then
\begin{equation}\label{eq:genfreeze}
 \left|\sum_{i\in\mathcal P}x_i^2-B\right|
 +\left|\sum_{i\in\mathcal P}v_i^2-G\right|
 \le C\left(H_j a^{-j}\sum_{l<j}a^l R_l^2+
 \sum_{l\ge j}R_l^2\right)=o(\delta_j^2).
\end{equation}
For $l<j$ this follows by summing the slow differences to the terminal
node, using $\sum_{h\ge j}H_h a^{j-h}\le C H_j$ and at most $C H_h$
steps in generation $h$ once $J$ is large. For $l\ge j$ the passive
entries and the included terminal entries have the direct Gaussian
bound. After division by $\delta_j^2$ the first term is bounded by
$C H_j\exp(-j(\log a-2\kappa)+2\kappa J-\alpha J^2/2)$.
The second term also tends to zero uniformly. For example the sum
$\sum_{l\ge0}a^l R_l^2$ is bounded by
$e^{-\alpha J^2/2}/(1-ae^{-\alpha J})$ when $ae^{-\alpha J}<1$.
The polynomial $H_j$ is absorbed uniformly using
$\log a-2\kappa>0$. The estimate uses only the bounds on the
trial, before imposing the flow equations.

\paragraph{Short arcs from a trial.}
Recover the omitted pair by $x_F=0$ and the positive velocity from
\eqref{eq:genenergy}. By \eqref{eq:genfreeze} this velocity differs
by $O(\delta_j^2)$ from the velocity in the ideal active energy
chart at the same trial coordinates. All reference crossings have
a uniform positive margin. Start an exact finite-system arc
independently at each trial node with a following step.
Stop near the chosen reference duration at the specified section.
Write $c_s$ and $\tau_s$ for this arc's coefficient and stopping
time. For each label $i$ define $T_{i,s}=U_{i,s}(\tau_s)$ by
\[
 U_{i,s}'(\tau)=\rho_i
 \begin{pmatrix}0&1\\-c_s(\tau)&0\end{pmatrix}U_{i,s}(\tau),
 \qquad U_{i,s}(0)=I .
\]
The coefficient includes every mode of the input arc. The matrix
has determinant one. When applied to a corrected pair it uses the
same $c_s$ and $\tau_s$, with no new evolution of the coefficient.

To justify these stops uniformly in dimension, fix a time bound
larger than the maximal reference duration. Total squared amplitudes
are bounded by energy and $c\ge\beta/2$. On an arc put
\[
 W=\sum_{i\in\mathcal P}(1+\rho_i^2)(c x_i^2+v_i^2).
\]
Initially $W=o(1)$ uniformly since $\rho_i\le C a^{l-j}$ and
$\sum_{l\ge0}(1+a^{2l})R_l^2=o(1)$. While $W\le1$,
$c'=2\sum_i\rho_i x_i v_i$ and
$c''=2\sum_i\rho_i^2(v_i^2-c x_i^2)$ are uniformly bounded.
The identity $(c x_i^2+v_i^2)'=c' x_i^2$ and Gronwall close the
bootstrap on the fixed time interval. Every passive pair stays
bounded by $C R_l$. Its variation is bounded by $C\rho_i R_l$.
Thus \eqref{eq:genfreeze} holds on the arc with an adjusted constant.

The active variables therefore solve the ideal active equations
up to an $O(\delta_j^2)$ error in their vector field. Bounded-time
comparison and the crossing margin give an $O(\delta_j^2)$ error in
the active solution and stopping time relative to the ideal flow
from the same trial coordinates. In particular the desired crossing
exists and is unique in the selected time interval. For a fixed
finite system the root varies continuously by transversality.
The flow and the matrices $T_{i,s}$ thus vary continuously as
well. Comparing to the reference costs
$O(\delta_j)$ in the active solution, coefficient and time.
Consequently the passive return and flight matrices in a band have
errors $O_K(\delta_j)$ from the ideal matrices, including the time
change. The total error is $o(1)$ by
$\sup_j H_j\delta_j\to0$, as required for the line selection.

At a join of unmatched trial arcs let $\Delta c$ denote the jump
from the end value to the next start value. Within an edge the
two reference endpoints agree exactly, including at the cuts. At
a middle $C_m$ both reference coefficients are within
$O(e^{-\mu n_m})$ of the same marked value. The trial comparisons
on either side cost $O(\delta_j)$ if the join is counted in the
earlier generation $j$, since $\delta_{j+1}\le\delta_j$.
Consequently, even before matching,
\[
 |\Delta c|\le C\delta_j,\qquad
 \sum_{\text{joins in generation }j}|\Delta c|\le C H_j\delta_j .
\]
For the propagation argument it suffices that the jump constant
be uniform in $J,N$ after the factors have been chosen. Denote it
by $C_{\rm jump}$, allowing dependence on those factors. Taking
$J$ large gives a jump sum at most $C_{\rm jump}$ per generation.

\subsection{Propagation beyond the bands}\label{sec:far}

In the far past $j<l-K$ the relative frequency $\rho_i$ is large.
For a passive oscillator in the trial coefficient the form
\[
 \mathcal H=\sqrt c\,x^2+v^2/\sqrt c,\qquad
 \widetilde{\mathcal H}=\mathcal H+\frac{c'}{2\rho_i c^{3/2}}xv
\]
satisfies $\mathcal H'=-c'(xv)'/(2\rho_i c^{3/2})$.
Thus $\widetilde{\mathcal H}$ is uniformly positive definite for
large $K$ and $|\widetilde{\mathcal H}'|
\le C\widetilde{\mathcal H}/\rho_i$.
For nonzero data at a join the logarithmic comparison of these
forms in either direction costs at most
$C(|\Delta c|+\rho_{\rm old}^{-1}+\rho_{\rm new}^{-1})$,
by the uniform bounds on $c,c'$ and $1/c$.
The form is compared on the same propagated vector at each join.
The zero vector stays zero. With $C_*=C(1+C_{\rm jump})$, the
resulting norm bound in either direction on any partial path is
\[
 C\exp\left(C_*(l+1)+C\sum_{j<l-K}H_j a^{j-l}\right)
 \le C\exp\left(C_*(l+1)+C a^{-K}H_l\right).
\]
In the far future $j>l+K$ the elementary bound from the oscillator
equation suffices, giving the cost
\[
 \exp\left(C\sum_{j>l+K}H_j a^{l-j}\right)
 \le \exp\left(C(1+K)^2 a^{-K}H_l\right).
\]

The coefficients $C$ of the geometric sums require only the initial
compact factor intervals, the finite itinerary and the bound
$n_m\le2H_{j(m)}$. We can therefore
choose $K$ before the periodic perturbations so that each coefficient
of $H_l$ from the geometric sums is less than $\alpha/16$.
Then choose ideal frequencies and a bounded waiting window, and
finally increase $J$ and choose $R$. For sufficiently large $J$,
$C_*(l+1)\le\alpha H_l/16$ uniformly in $l$, since
$H_l=(J+l)^2\ge J(l+1)$ for $J\ge1$.
An external endpoint of size at most $C e^{-\alpha H_l/2}$
on its selected line can now be continued outward throughout its
passive part with size at most $R_l$. The fixed band constant is
absorbed by further increasing $J$.

\subsection{Matching the finite system}\label{sec:matching}

Denote the trial active slots by $y_s$ and the active output of each
independently started short arc by $Y_s$. Compute all selected
lines using the actual passive transfers of these arcs. Solve the
linear problem above with
\[
 r_s=Y_s-F_s(a_s)-A_s(y_s-a_s).
\]
Choose the join data to give equality of the two corrected internal
coordinates $a+w$ at each middle. Impose zero global internal end
projections on the corrections, and zero perpendicular projections
on the corrected external endpoints $a+w$ relative to their selected
lines. In this paragraph $a_s$ always denotes a reference point.
Use $a_s+w_s$ as the new active coordinates.

In~\cite[Lemma 11.1]{SilvestreSQG} a contraction equates two
graph traces at one interface. Here we solve simultaneously for
the internal joins and the external endpoint projections. The
same trial transfers that determine the boundary lines must also
propagate the corrected passive pairs.

Internally $r_s=O(\delta_j^2)$ by the comparison with the ideal
flow from the trial input and Taylor's theorem. The same estimate
works externally on the central flight, where $d_s=d_{s+1}=0$.
On a switch return put $p=(u,z)$, $h=(\Delta u,\Delta z)$
and $q=p+h$. The same external label $i$ is retained in both
charts. Its ideal output is $T(p)z$ and its actual output is
$T_{i,s}(z+\Delta z)$. Subtracting the ideal value and derivative
at $p$ gives exactly
\[
 \begin{aligned}
 (r_s)_{\rm ext}
   &=[T(q)-T(p)-DT(p)h]z+[T(q)-T(p)]\Delta z\\
   &\quad+[T_{i,s}-T(q)](z+\Delta z).
 \end{aligned}
\]
The first two terms cost at most
$C(\delta_j^2 |z|+\delta_j|\Delta z|)$ by the uniform $C^2$ bounds
for the ideal matrix, including its event time. For the last term
compare the fundamental matrices from the same trial coordinates
$q$. The scaled frequencies and coefficients differ by
$O(\delta_j^2)$ at common times and the stopping times differ by
$O(\delta_j^2)$. The external frequency on this switch is bounded,
so integration of the matrix equations and Gronwall give
$\|T_{i,s}-T(q)\|\le C\delta_j^2$.
Since $|z|\le C e^{-\mu d_s}$, $|\Delta z|\le
\delta_j e^{-\alpha d_s}$ and $|d_s-d_{s+1}|\le1$, the external
residual is $O(\delta_j^2 e^{-\alpha d_{s+1}})$.
The join and endpoint data before division by their denominators
are $O(e^{-\mu n_m})$ by exponential convergence of both incident
references. Thus all normalized data tend to zero uniformly in
$N$. The inverse estimate places the new active slots within their
bounds. In particular each corrected external endpoint has size
at most $C e^{-\alpha H_l/2}$ for its label generation $l$.
Indeed its reference value and correction together cost at most
$2\delta_j e^{-\alpha n_m}$, and $l\le j+1$ gives $H_l\le2H_j$
for $J\ge3$.

\paragraph{Jumps from the correction equation.}
One can also obtain the jump estimate of Section~\ref{sec:trial}
directly from these corrected active coordinates, before any far
propagation. Set $\widehat y_s=a_s+w_s$. On a step from $s$ to $t$
the output $Y_s$ is expressed in the target chart, with the
destination $F$ oscillator omitted. The correction equation gives
\[
 Y_s-\widehat y_t=A_s(y_s-\widehat y_s).
\]
Let $L_*$ bound $\|A_s\|_{\infty\to\infty}$ in unweighted
coordinates. Such a bound exists by convergence on the tails and finiteness
of the profiles. The trial and corrected slots are each within
$\delta_j$ of their respective references, component by component.
Consequently $\|Y_s-y_t\|_\infty\le(2L_*+2)\delta_j$. The omitted
positions are both zero. If all positions are bounded by $V$, at
most three active positions contribute, giving the bound
$6V(2L_*+2)\delta_j$ on the difference of the active squared sums.

Use the incoming edge's active and passive sets on both sides of
the comparison, even at a middle. The trial slots at the shared
node agree, including the external entry carried as a passive slot
on the adjacent edge. Both passive squared sums are within
$\delta_j^2$ of $B$ by \eqref{eq:genfreeze} and its extension to
short arcs, for large $J$. Thus
$|\Delta c|\le(2+6V(2L_*+2))\delta_j$. This constant is independent
of the truncation and $J$. Multiplication by a bound on the number
of steps per generation divided by $H_j$ gives an admissible
$C_{\rm jump}$, since the width was chosen using only the
coefficients of the geometric sums.

\paragraph{Completing the update.}
Number the section nodes chronologically, counting a shared middle
once. For each $i$ put $Q_i(0)=I$ and
$Q_i(s+1)=T_{i,s}Q_i(s)$. For a passive slot at $s$ let $r$ be
the start of the introduction switch if the slot precedes activity,
or the end of the removal switch if it follows activity. The
interval of activity is connected, so exactly one rule applies.
From the corrected external value $\widehat Z_i(r)$ set
\[
 \widehat Z_i(s)=Q_i(s)Q_i(r)^{-1}\widehat Z_i(r).
\]
Factors before $\min(r,s)$ cancel. On the band this is the inverse
of the corresponding suffix of the very product used to select the
line. The same formula continues beyond the band. At $s=r$ it
preserves the external value. The two copies of any passive pair
at a middle use the same $r$ and the same node number, so they
agree. On every passive step, including one filled backwards,
$\widehat Z_i(s+1)=T_{i,s}\widehat Z_i(s)$.
The propagation estimates give the passive bounds.
On a slow step, the bound on each trial coefficient and arc
duration gives $\|T_{i,s}-I\|\le C_{\rm slow}\rho_i$ for the passive
transfer matrix. Indeed $\rho_i$ is uniformly bounded there and
one can integrate the elementary exponential bound on the transfer.
This proves the slow differences. More explicitly, fix $D_0$
larger than the maximal reference duration, $C_0$ larger than the
uniform energy bound for $\max(1,c)$, and $c_1$ an upper bound on
$\rho_i$ for $l<j$ from the original compact frequency box. We may
take $C_{\rm slow}>2D_0 C_0\exp(D_0C_0 c_1)$ before the estimate
\eqref{eq:genfreeze}. Enlarging $J$ then ensures the crossing
within this fixed time interval, with no feedback to $C_{\rm slow}$.

The update is continuous. At each endpoint fix one of the two
limiting unit vectors $e$ throughout the trial set. The vector
$Pz_*$ from Section~\ref{sec:bands} satisfies $e^tPz_*=1$, so
rotating $Pz_*/|Pz_*|$ through a quarter turn gives a continuous
unit normal. Changing $e$ to $-e$ negates the scalar boundary
equation and leaves its solutions unchanged. One may multiply the
row by $1/2$ to make it contractive in the maximum norm. The
finite linear system has continuous entries and a nonzero
determinant. Every updated coordinate satisfies
the trial constraints. Brouwer's fixed point theorem applies to
this nonempty compact convex set. Appendix~\ref{app:fixed} gives a
direct proof of the form used here.

At a fixed point $w_s=y_s-a_s$ on each edge. Since
$F_s(a_s)=a_{s+1}$, substitution into the recurrence gives
$y_{s+1}=Y_s$ on every step in the receiving active chart.
Each passive pair of the exact arc solves the linear equation with
coefficient $c_s$ from its own initial value. By uniqueness its
endpoint equals $T_{i,s} Z_i(s)=Z_i(s+1)$. Thus all pairs except
the receiving omitted pair agree. Its label $k$ can differ from
the source omitted label. The crossing gives $x_k=0$, $v_k>0$,
and energy conservation gives
\[
 v_k^2=E+G_N-\sum_{i\ne k}v_i^2
   -M_\beta\Big(\sum_{i\ne k}x_i^2-B_N\Big).
\]
This identifies the missing velocity with the positive square
root in the next chart. Induction recovers every mode at every
node. In particular the last omitted label is $(N,F)$, so restoring
it does not change either terminal sum. With the same two offsets
throughout, each step contributes physical time $\tau_s/(Ra^j)$
in generation $j$. In this common clock all the arcs solve the
same autonomous finite system, giving a single unforced solution
of \eqref{eq:genenergy}.

\subsection{Accumulation in finite time}\label{sec:limit}

Fix $J,R$ and the infinite schedule and let $N\to\infty$. Each
generation has a fixed number of edges, each with two half-stays and
a central flight. Its half-stay lengths are comparable to $H_j$
since $H_{j+1}/H_j\le4$. Each individual step has normalized duration
in a common compact subinterval of $(0,\infty)$. Thus the physical
duration of generation $j$ is between fixed positive multiples of
$H_j/(Ra^j)$. Pass to a diagonal subsequence in the offsets and the
durations of every fixed edge. The upper bounds are summable because
$a>1$. They identify the limit of the end times with the sum $T_0$
of the limiting durations, and the lower bound for the first
generation gives $0<T_0<\infty$. Write $B,G$ for the limiting offsets.
With $S=\sum_i x_i^2$, the finite energy identity reads
\[
 \sum_i v_i^2+(\beta-B_N)S+S^2/2
 = E+G_N+\beta B_N-B_N^2/2.
\]
Since $\beta-B_N\ge\beta/2$, this bounds all the finite trajectories
uniformly in the unweighted energy norm. The smooth finite systems
thus extend to all physical times. We use the passive bounds only
on the constructed intervals.

Any compact time interval in $[0,T_0)$ ends before some fixed
generation finishes, for all sufficiently large $N$. On that
finite set of generations all sufficiently high labels are
passive, with $|Z_{l,d}(t)|\le C R_l$ even between nodes.
The frequencies grow at most geometrically in $l$, so for each
integer $k\ge0$ both $\sum_{l,d}\omega_{l,d}^{k}R_l$ and
$\sum_{l,d}\omega_{l,d}^{2k}R_l^2$ converge.
Each fixed pair is equicontinuous by its physical equations and the
energy bound. The Arzel\`a--Ascoli theorem for the fixed pairs, a
further diagonal extraction and the tail estimate give convergence
on every compact time interval in all the polynomially weighted
energy norms. Here finite solutions are extended by zero on absent
labels. The limit solves the modal integral equations because the
unweighted convergence gives uniform convergence of the coefficient.

\paragraph{Reconstruction.}
For each $k\ge0$ write $\|Z\|_k^2=\sum_i\omega_i^{2k}|Z_i|^2$.
Multiplication by $\omega_i$ maps the space of finite $(k+1)$-norm
boundedly into the space of finite $k$-norm. The coefficient
$\beta-B+\sum_i x_i^2$ is a smooth function of $Z$ in the unweighted
space. The integral equations therefore give one continuous time
derivative in every weighted space. Repeating this argument gives
all time derivatives. For any fixed spatial derivative order $m$,
Cauchy--Schwarz and $\sum_i\omega_i^{-2}<\infty$ give
\[
 \sum_i\omega_i^m|\partial_t^r Z_i|
 \le \left(\sum_i\omega_i^{-2}\right)^{1/2}
        \|\partial_t^r Z\|_{m+1}.
\]
The same bound on tails gives locally uniform convergence for every
mixed derivative of the sine series with coefficients $x_i/\omega_i$.
It defines a real smooth solution $w$ with $w_t$ coefficients $v_i$
and all unused modes zero. The sine functions impose the endpoint
conditions, and all polynomial moments at time zero are finite.
Since $\varphi'_n/n=\sqrt{2/\pi}\cos(nx)$, orthogonality gives
$\int_0^\pi w_x^2\,dx=\sum_i x_i^2=\|A^{1/2}w\|^2$. Thus
\[
 w_{tt}+(\beta-B+\|A^{1/2}w\|^2)Aw=0.
\]
By Parseval, for every $0\le t<T_0$ and $\sigma>0$,
\[
 \|A^{1/2+\sigma}w(t)\|^2+\|A^\sigma w_t(t)\|^2
 =\sum_i\omega_i^{4\sigma}\big(x_i(t)^2+v_i(t)^2\big)<\infty .
\]

\paragraph{Escape at every time.}
At all times in a finite generation the total squared amplitude of
passive labels is bounded by $C\sum_l R_l^2$. Energy and the uniform
coefficient bound give $E\le C\sum_i |Z_i|^2$, using $G\ge0$
and $M_\beta(S-B)\le M_\beta(S)\le CS$ on the attained range
$S=\sum_i x_i^2$, where $B<\beta/2$. Thus for large $J$
the active union carries squared amplitude at least a fixed
$c_*>0$. For an interior time on a limiting edge, convergence of the
edge durations places that time on the same edge in every sufficiently
large truncation. The active lower bound and the estimate
$|Z_{l,d}|\le C R_l$ for each label outside that active union pass
to the limit. By continuity both bounds hold on the closed edge,
so both adjacent sets of bounds hold at a join.
Every active frequency in generation $j$
is at least $c_0Ra^j$. Hence the spectral sum is at least
$c_*(c_0Ra^j)^{4\sigma}$ at every time of that generation, including
the joins. Since $j\to\infty$ as $t\uparrow T_0$, this proves the
full left limit. The same bound on the unweighted active amplitude
precludes a strong energy trace, whose high-frequency tails would
have to be uniformly small.

\paragraph{Rate in spectral norms.}
In generation $j$
the time still to run is bounded above by the sum starting at $j$
and below by the duration of generation $j+1$. Thus
\[
 T_0-t\asymp H_j/(Ra^j),\qquad
 \log(1/(T_0-t))\asymp j\quad (j\to\infty).
\]
Indeed, taking logarithms gives
$j\log a-2\log(J+j)+\log R+O(1)$ for $\log(1/(T_0-t))$,
uniformly over the generation.
All active frequencies are also bounded above by $C Ra^j$, and the
passive contribution to every fixed polynomial moment is uniformly
bounded by the Gaussian estimate. Hence for fixed $\sigma>0$
\[
 \|A^{1/2+\sigma} w(t)\|^2+\|A^\sigma w_t(t)\|^2
 \asymp (Ra^j)^{4\sigma}
 \asymp \left(\frac{\log^2(1/(T_0-t))}{T_0-t}\right)^{4\sigma}
 \qquad(t\uparrow T_0).
\]
These comparison constants may depend on the fixed construction and
on $\sigma$. This estimate uses neither a lower bound on one specified
oscillator nor an assertion about the phase at the terminal time.

\paragraph{Restoring the classical law.}
Set $b=\beta-B>0$ and
\[
 u(t)=b^{-1/2}w(t/\sqrt b),\qquad T=\sqrt b\,T_0 .
\]
Writing $s=t/\sqrt b$, we have
$S(u(t))=b^{-1}\|A^{1/2}w(s)\|^2$ and $u_{tt}(t)=b^{-3/2}w_{tt}(s)$.
Substitution gives \eqref{eq:string}. The data of $u$ lie in
$D_\infty\times D_\infty$. The identity
$M_\beta(y-B)=M_b(y)-\beta B+B^2/2$ and compact-interval
convergence give the constant doubled energy
\[
 \|u_t(t)\|^2+M_1(S(u(t)))=b^{-2}(E+G+\beta B-B^2/2).
\]
Since $u_t(t)=b^{-1}w_t(s)$, the two squared spectral terms acquire
the factors $b^{-1}$ and $b^{-2}$, respectively. Also
$T-t=\sqrt b\,(T_0-s)$, so the logarithm changes by the constant
$-\tfrac12\log b$. The two-sided estimate therefore holds for $u$
with $T$ in place of $T_0$. The exponent is $4\sigma$ for the sum of
squares and $2\sigma$ for its square root. Invertibility of the
rescaling also preserves the failure of a strong trace. This proves
Proposition~\ref{prop:cascade}.\qed

\paragraph{Weak terminal trace and energy deficit.}
Each fixed pair in the physical equation for $w$ has a Lipschitz
bound depending on its own frequency but independent of $N$.
It therefore has a trace $Z_i^\star$ at $T_0$. The end values of
that pair on the extracted subsequence converge to this trace.
Indeed, compare both to the values at a fixed $t<T_0$, take $N\to\infty$
and then let $t\uparrow T_0$, using the convergence of end times.
Keep only the terminal pairs of generations $l<N$ that enter
$B_N,G_N$, and extend these truncated arrays by zero for $l\ge N$.
They are bounded entrywise by $R_l$ and have the same coordinatewise
limit as the full arrays. Dominated convergence
in the two sums defining $B_N,G_N$ yields
\[
 \sum_i(x_i^\star)^2=B,\qquad \sum_i(v_i^\star)^2=G .
\]
For $u$ the terminal profiles are
\[
 u_\star=b^{-1/2}\sum_i\frac{x_i^\star}{\omega_i}\varphi_{\omega_i},
 \qquad v_\star=b^{-1}\sum_i v_i^\star\varphi_{\omega_i}.
\]
The coordinate limits inherit the bound $R_l$. Thus both series
and all their spatial derivatives converge uniformly. Both profiles
vanish at the endpoints and lie in $D_\infty$. Testing first against
finitely supported sequences and then using the uniform energy bound
and density gives
$(u(t),u_t(t))\rightharpoonup(u_\star,v_\star)$ in
$D(A^{1/2})\times L^2$. The doubled energy of this weak trace is
\[
 G/b^2+M_1(B/b)=b^{-2}(G+\beta B-B^2/2).
\]
The exact deficit is $E/b^2>0$. Any strongly convergent subsequence
at the terminal time would have this same weak limit and would
preserve the doubled energy by continuity, a contradiction.
Theorem~\ref{thm:weak} below treats weak continuation under an
upper bound on the energy.

\paragraph{Ordinary Sobolev norms.}
For each $s>0$ the norm of $(u(t),u_t(t))$ in
$H^{1+s}(0,\pi)\times H^s(0,\pi)$ tends to infinity as $t\uparrow T$.
Here the squared norm of order $m+\theta$, with $m$ a nonnegative
integer and $0\le\theta<1$, sums the squared $L^2$ norms of derivatives
through order $m$. For $\theta>0$ it also includes
\[
 [h]_{\theta,I}^2=\iint_{I\times I}
 \frac{|h(x)-h(y)|^2}{|x-y|^{1+2\theta}}\,dx\,dy,
 \qquad I=(0,\pi),
\]
where $h$ is the $m$th derivative. At each earlier time smoothness
bounds the integrand by $C|x-y|^{1-2\theta}$, which is integrable.

If the product norm stayed bounded along a sequence approaching $T$,
then $u_x$ and $u_t$ would be bounded in $H^s$. For a subinterval
$Q$ of length $\delta$, let $h_Q$ be the average of $h$ on $Q$. Then
\[
 \int_Q |h-h_Q|^2
 =\frac{1}{2\delta}\iint_{Q\times Q}|h(x)-h(y)|^2\,dx\,dy
 \le
 \begin{cases}
 \delta^{2s}[h]_{s,Q}^2/2,&0<s<1,\\
 \delta^2\|h'\|_{L^2(Q)}^2,&s\ge1 .
 \end{cases}
\]
The second bound follows by Cauchy--Schwarz. Summing over equal
subintervals shows that the bounded sets of cell averages approximate
both sequences uniformly in $L^2$ as the mesh tends to zero. At each
fixed mesh the averages lie in a finite-dimensional space. Hence a
subsequence converges strongly in $L^2\times L^2$. Since
$D(A^{1/2})=H^1_0$ with $\|A^{1/2}z\|=\|z_x\|$, this gives strong
energy convergence of the corresponding displacement and velocity,
contradicting the deficit. The two-sided rate above concerns the
spectral norms.

\section{Proof of the classical blow-up theorem}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:classical}]
Take the values $f,g,\beta,E$ of Proposition~\ref{prop:words}. For each
transfer first fix the finite sequence of turns in the limiting
problem. By Proposition~\ref{prop:chain} choose one sufficiently small
$\varepsilon>0$ that works for both transfers, with $a=1+\varepsilon^2<g/f$.
Use the following four edges, listing the supports at every vertex,
\[
\begin{aligned}
 L_f(f,g)&\longrightarrow Q_f(af,g)\longrightarrow L_g(af,g)\\
         &\longrightarrow Q_g(af,ag)\longrightarrow L_f(af,ag).
\end{aligned}
\]
The arrows in positions one and three are the three-mode connections.
Those in positions two and four are planar. In particular no external
hyperbolicity is needed on a planar edge. Each switch itself has both
endpoint blocks hyperbolic in the triple it uses. At a shared mark the
same planar periodic orbit is used by the two incident edges. This
verifies the hypotheses of Proposition~\ref{prop:cascade}. We perturb
the frequencies after fixing $\varepsilon$, so the size of the
permitted perturbations may depend on $\varepsilon$. The proposition
now gives the required solution and all the asserted conclusions.
\end{proof}

\paragraph{Uniqueness before the terminal time.}
On any compact interval of smooth existence, subtract the equations
for two solutions $u,\tilde u$. The difference $z$ solves
$z''+c_u Az=(c_{\tilde u}-c_u)A\tilde u$, where
$c_u=1+\|A^{1/2}u\|^2$. The right hand side is bounded in $L^2$
by $C\|A^{1/2}z\|$. With $D=\|z'\|^2+c_u\|A^{1/2}z\|^2$,
integration by parts uses $z'=0$ at both endpoints. Boundedness
of $c_u'$ then gives
\[
 D'=2(c_{\tilde u}-c_u)\langle z',A\tilde u\rangle+
     c_u'\|A^{1/2}z\|^2\le C D .
\]
Gronwall's inequality gives $D=0$ for equal data. Thus the solutions
and their velocities agree on the common interval. A smooth solution
with the same data on $[0,S)$ for $S>T$ would be continuous in the
energy space at $T$, giving the excluded strong trace. Hence $T$ is
the maximal smooth lifespan of these data.

\paragraph{Formal proof.}
The accompanying Lean proof of Theorem~\ref{thm:classical} is
\texttt{Kirchhoff.classical\_blowup}. Its quantitative form,
\texttt{Kirchhoff.strengthened\_blowup}, treats the weak trace,
energy deficit, spectral rate, Sobolev divergence and uniqueness
for the same solution. The formal argument uses the block
construction in Appendix~\ref{app:blocks} and the return enclosures
of Section~\ref{sec:longer}.

The Lean theorem \texttt{Kirchhoff.approximation\_and\_obstruction}
gives Theorems~\ref{thm:approximation} and~\ref{thm:weak}
for one choice of data, solution, terminal time and weak trace,
including the two families of Fourier truncations.
Theorem~\ref{thm:separation} and its consequences for the solution
map are combined in \texttt{Kirchhoff.two\_mode\_separation}.
In these interval statements the modal index starts at zero, so
index $k$ represents physical frequency $k+1$. Section~\ref{sec:domains}
separates this indexing convention from the actual eigenfrequencies.

\section{Finite-mode approximation and weak continuation}\label{sec:approximation}

Fix the solution of Theorem~\ref{thm:classical} constructed in
Section~\ref{sec:conclusion}. Write $U(t)=(u(t),u_t(t))$,
$z_0=U(0)$ and $z_\star=(f,g)=(u_\star,v_\star)$.
Both results below use this same solution, terminal time and weak
trace. We recall from Section~\ref{sec:limit} that
\begin{equation}\label{eq:terminal-data}
 \begin{gathered}
 U(t)\rightharpoonup z_\star\quad\text{in }X\quad(t\uparrow T),
 \qquad S(f)=B/b,\qquad H(z_0)-H(z_\star)=E/b^2,\\
 b=\beta-B>0,\qquad B\ge0,\qquad
 \beta=1/2000,\qquad E=1001/2000=\beta+1/2 .
 \end{gathered}
\end{equation}
For a function $h$ write $h_n=\langle h,\varphi_n\rangle$ and let
$P_N$ project onto the first $N$ sine modes, acting on both components
of a pair. We use the exact norm
\[
 \|(h,k)\|_X^2=S(h)+\|k\|^2=\sum_{n\ge1}(n^2 h_n^2+k_n^2),
 \qquad H(h,k)=\|(h,k)\|_X^2+\tfrac12 S(h)^2 .
\]
Adding $\|h\|^2$ to this squared norm gives an equivalent graph norm
since $\|h\|^2\le S(h)$. The numerical bound below uses the displayed
norm without this extra term.

\paragraph{Weak solutions.}
We restrict the global definition of Ghisi and
Gobbino~\cite[Definition~2.1, (2.1)--(2.3)]{gap} to a closed time
interval and use their equivalent formulation in modes.
For $L>0$ a weak solution on $[0,L]$ with data $(a,h)\in X$ satisfies
\[
 v\in C([0,L],H^1_0(0,\pi))\cap C^1([0,L],L^2(0,\pi)),
 \qquad V=(v,v_t),\qquad V(0)=(a,h).
\]
With $c_v(t)=1+S(v(t))$, each $v_n$ belongs to $C^2([0,L])$ and
\begin{equation}\label{eq:weak-modes}
 v_n''+n^2c_v(t)v_n=0,\qquad v_n(0)=a_n,\qquad v_n'(0)=h_n
 \qquad(n\ge1).
\end{equation}
A global weak solution has these properties on every finite interval
starting at zero. Indeed the weak equation is
\[
 \int_0^L\langle v_t,\phi_t\rangle\,dt
 =\int_0^L c_v(t)\langle v_x,\phi_x\rangle\,dt
\]
for tests $\phi$ of the same time regularity vanishing at $0,L$.
Testing one mode at a time gives \eqref{eq:weak-modes} in distributions,
hence classically since $c_v$ is continuous. Conversely, integrate the
modal equations against the coefficients of $P_N\phi$ and let
$N\to\infty$. The projections converge uniformly in time on the
compact ranges of $\phi$ in $H^1_0$ and $\phi_t$ in $L^2$.
This definition imposes no energy inequality.

\begin{mainclaim}[Finite-mode approximation]\label{thm:approximation}
Let $(z_j)$ be any sequence of pairs of finite sine sums converging to
$z_0$ in $X$. These data give global smooth solutions of
\eqref{eq:string} with states $Z_j$ and $Z_j(0)=z_j$.
For every sequence $t_j\ge0$ with $t_j\to T$,
\begin{equation}\label{eq:terminal-separation}
 Z_j(t_j)\rightharpoonup z_\star\quad\text{in }X,\qquad
 \liminf_{j\to\infty}\|Z_j(t_j)-z_\star\|_X^2
 \ge \frac1b=\frac{1}{\beta-B}\ge 2000 .
\end{equation}
In particular, the states at $T$ have no strongly convergent subsequence
in $X$. This holds for $P_j z_0$ and also for the rescaled truncations
$\lambda_j P_j z_0$ with $\lambda_j\to1$ chosen for all large $j$ so
that $H(\lambda_j P_j z_0)=H(z_0)$. Both sequences of data converge
in every integer-order spectral norm.
\end{mainclaim}

\begin{mainclaim}[Weak continuation]\label{thm:weak}
There is no weak solution $V$ on $[0,T]$ with $V(0)=z_0$ and
$H(V(t))\le H(z_0)$ for every $t\in[0,T]$. In particular there is
no global energy-conserving weak solution with these data. Any global
weak solution with these data must satisfy $H(V(t))>H(z_0)$ at some
$0<t<T$.
\end{mainclaim}

\paragraph{A common relative energy estimate.}
Fix $0<\tau<T$ and let $V$ be a weak solution on $[0,\tau]$,
possibly with different data, satisfying $H(V(t))\le H(V(0))$ there.
As vectors in $L^2(0,\pi)$ put
\[
 x=v_x,\qquad y=u_x,\qquad d=x-y,\qquad p=v_t,\qquad q=u_t,
 \qquad P(y)=(1+\|y\|^2)y .
\]
Set $c_u=1+\|y\|^2$ and define
\[
 \mathcal C=\langle q,p-q\rangle+\langle P(y),d\rangle,\qquad
 R=\tfrac12 H(V)-\tfrac12 H(U)-\mathcal C .
\]
Expansion gives
\begin{equation}\label{eq:relative}
 R=\tfrac12\|p-q\|^2+\tfrac12 c_u\|d\|^2+
       \tfrac14(\|x\|^2-\|y\|^2)^2
 \ \ge\ \tfrac12\|V-U\|_X^2 .
\end{equation}

We compute the change of $\mathcal C$ by finite projection. Write
$p^N=P_Np$, $q^N=P_Nq$, $x^N=\partial_x P_Nv$,
$y^N=\partial_x P_Nu$ and $d^N=x^N-y^N$.
Keep the full coefficients $c_v,c_u$ in the equations and set
\[
 \mathcal C_N=\langle q^N,p^N-q^N\rangle+c_u\langle y^N,d^N\rangle .
\]
Here and below a dot denotes a time derivative. By
\eqref{eq:weak-modes} and integration by parts in space,
\[
 \langle\dot q^N,p^N-q^N\rangle=-c_u\langle y^N,\dot d^N\rangle,
 \qquad
 \langle q^N,\dot p^N-\dot q^N\rangle
   =-\langle\dot y^N,c_v x^N-c_u y^N\rangle .
\]
Thus the terms containing $\dot d^N$ cancel and
\[
 \dot{\mathcal C}_N
 =-(c_v-c_u)\langle \dot y^N,x^N\rangle
    +\dot c_u\langle y^N,d^N\rangle .
\]
Integrate from $0$ to $t\le\tau$ before taking $N\to\infty$.
All projected quantities in this last formula and in $\mathcal C_N$
converge uniformly in $L^2$ on $[0,\tau]$ by compactness of the
corresponding ranges. In particular $\dot y^N\to u_{xt}$ because
$u_t$ is continuous into $H^1_0$ there. Using
$\dot c_u=2\langle y,\dot y\rangle$ and
$DP(y)d=c_u d+2\langle y,d\rangle y$ gives
\[
 \mathcal C(t)-\mathcal C(0)
 =-\int_0^t
   \langle\dot y,P(x)-P(y)-DP(y)d\rangle\,ds .
\]
Since $H(U)$ is constant and $H(V(t))\le H(V(0))$, we have
\[
 R(t)\le R(0)+\int_0^t
    \langle\dot y,P(x)-P(y)-DP(y)d\rangle\,ds .
\]
This uses only the comparison with the initial energy of $V$.
It requires neither a derivative of $H(V)$ nor an $L^2$ bound for
$v_{xt}$.

Take $M=\max\{\sqrt{H(z_0)},\sqrt{H(V(0))}\}$, so
$\|x\|,\|y\|\le M$. The identity
\[
 P(x)-P(y)-DP(y)d=2\langle y,d\rangle d+\|d\|^2x
\]
bounds the remainder in norm by $3M\|d\|^2\le6MR$.
By Gronwall's inequality,
\begin{equation}\label{eq:relative-bound}
 R(t)\le R(0)+6M\int_0^t\|u_{xt}(s)\|R(s)\,ds
 \le R(0)\exp\left(6M\int_0^t\|u_{xt}(s)\|\,ds\right).
\end{equation}
In particular, if the initial states converge to $z_0$, then $M$
stays bounded and $R(0)\to0$ by \eqref{eq:relative}. We obtain
uniform convergence to $U$ in $X$ on every such $[0,\tau]$.

\begin{proof}[Proof of Theorem~\ref{thm:approximation}]
Solve \eqref{eq:weak-modes} on the finite union of the two initial
supports and set all other modes to zero. The resulting sine sum
solves the full equation, since the scalar coefficient couples the
modes without creating a forcing term in an absent mode.
Multiplication of the modal equations by twice the corresponding
velocities and summation give $H(Z_j(t))=H(z_j)$. This bounds
every coordinate of the finite smooth system, which therefore
extends globally. These smooth solutions are weak solutions in
the above sense, and \eqref{eq:relative-bound} gives
$Z_j\to U$ in $C([0,\tau],X)$ for every $\tau<T$.

For each fixed physical frequency $n\ge1$ write
$F_n(a,h)=(na_n,h_n)$. Take $K>0$ with $H(z_j)\le K$ for all $j$.
Equation~\eqref{eq:weak-modes} gives, at every time,
\[
 |(F_n Z_j)'|\le n(1+K)|F_n Z_j|\le Cn,\qquad C=(1+K)\sqrt K .
\]
Comparing first at $\tau<T$ yields
\[
 \limsup_{j\to\infty}|F_n Z_j(t_j)-F_n z_\star|
 \le Cn(T-\tau)+|F_n U(\tau)-F_n z_\star|.
\]
Indeed the intervening difference at $\tau$ tends to zero and
$|t_j-\tau|\to T-\tau$. This includes $t_j=T$ and approach from
the right. Letting $\tau\uparrow T$ in \eqref{eq:terminal-data}
gives convergence of every coordinate. The uniform $X$ bound
and density of finite sine sums then give weak convergence in $X$.

Write $Z_j(t_j)=(a^j,h^j)$, $r_j=\|Z_j(t_j)-z_\star\|_X^2$
and $d_j=S(a^j-f)$, so $0\le d_j\le r_j$. Weak convergence gives
\[
 \|Z_j(t_j)\|_X^2=\|z_\star\|_X^2+r_j+o(1),\qquad
 S(a^j)=S(f)+d_j+o(1).
\]
Since $d_j$ is bounded and $H(Z_j(t_j))=H(z_j)\to H(z_0)$,
\[
 \frac E{b^2}+o(1)
   = r_j+S(f)d_j+\tfrac12 d_j^2
   \le (1+S(f))r_j+\tfrac12 r_j^2 .
\]
The right side is strictly increasing as a function of $r_j\ge0$.
At $r_j=1/b$ its value is
$(1+B/b)/b+1/(2b^2)=(\beta+1/2)/b^2=E/b^2$.
This proves the lower bound in \eqref{eq:terminal-separation},
since $b\le\beta$. A strongly convergent subsequence would have
to converge to $z_\star$, contradicting this bound on the
squared distance.

\emph{Truncations with prescribed energy.}
Both components of $z_0$ lie in $D_\infty$. Thus for every integer
$k\ge0$, summability of the weighted squares gives
\[
 \sum_{n>j} n^{4k}\bigl(|(u_0)_n|^2+|(u_1)_n|^2\bigr)\longrightarrow0 .
\]
The same limit holds with an extra factor $n^2$ on the displacement
term, since $n^{4k+2}\le n^{4(k+1)}$ and we may apply the estimate at order $k+1$.
Also $H(P_jz_0)\uparrow H(z_0)>0$ by \eqref{eq:terminal-data}.
For a nonzero pair $z=(a,h)$ the function
\[
 H(\lambda z)=\lambda^2\|z\|_X^2+\tfrac12\lambda^4 S(a)^2
\]
is strictly increasing for $\lambda\ge0$ and dominates
$\lambda^2 H(z)$ for $\lambda\ge1$. Hence for all large $j$
there is a unique positive $\lambda_j$ with
\[
 H(\lambda_j P_j z_0)=H(z_0),\qquad
 1\le\lambda_j\le\sqrt{H(z_0)/H(P_j z_0)}\longrightarrow1 .
\]
The rescaled truncations have the same convergence of the initial
data. Applying \eqref{eq:terminal-separation} to either sequence
with $t_j=T$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weak}]
If the initial energy bound holds for $0\le t<T$, then $R(0)=0$
for the common data. By \eqref{eq:relative} and
\eqref{eq:relative-bound}, $V=U$ on every $[0,\tau]$ with
$\tau<T$. Strong continuity of $V$ at $T$ would give $U$ the
strong trace $V(T)$, contrary to Theorem~\ref{thm:classical}.
Thus any weak solution defined through $T$ must already exceed
its initial energy at some time strictly between $0$ and $T$.
\end{proof}

\paragraph{Spectral gaps and the subsequence question.}
Ghisi and Gobbino~\cite[\S4, Continuous dependence on initial data]{gap}
ask whether a sequence of weak solutions whose data converge in
energy must have a subsequence converging in energy. A positive
answer on $[0,T]$ would in particular give a strongly convergent
subsequence at $T$. Theorem~\ref{thm:approximation} excludes even
this conclusion. With finite initial support each initially absent
mode stays zero by uniqueness for its scalar linear equation.
Finite-dimensional uniqueness then leaves no choice of weak
solution for these data~\cite[\S4, Uniqueness]{gap}.

To compare with the positive case of~\cite[\S4]{gap}, put
\[
 R_k(z)=\|(I-P_k)z\|_X^2,\qquad
 \mathcal K(z)=\{k\in\mathbb N:k\ge1,\ k^2 e^{k^2}R_k(z)\le1\}.
\]
Since the sine frequencies are $1,2,\ldots$, the spectral gap
class of~\cite[Definition~2.2, (2.4)--(2.5)]{gap} consists of
the data for which $\mathcal K(z)$ is infinite. For data in this
class converging in $X$, the authors record convergence of their
Galerkin limits when the sets of admissible cutoffs are identical.

In fact a common infinite subset suffices. It passes to the
limiting state by continuity of each $R_k$. Write $\mathcal G(z)$
for the Galerkin limit with datum $z$ and fix $L>0$. For two
Galerkin solutions from that datum with truncation levels $n,m>k$,
the final estimate in~\cite[\S3]{gap} bounds the squared distance in
$C([0,L],X)$ by $5/k$ for sufficiently large admissible $k$, uniformly
for bounded initial energies. Send $n$ to infinity and fix $m=k+1$.

If $a_j\to a$ in $X$ with these common cutoffs, finite-dimensional
continuous dependence at that fixed level and the triangle inequality
give
\[
 \limsup_{j\to\infty}\|\mathcal G(a_j)-\mathcal G(a)\|_{C([0,L],X)}
 \le 2\sqrt{5/k}.
\]
Let $k$ tend to infinity through the common subset.

Every finite datum belongs to this class separately. The limiting
datum $z_0$ in Theorem~\ref{thm:approximation} lies outside it.
Indeed, for the locally Lipschitz law $m(s)=1+s\ge1$,
\cite[Theorem~2.4]{gap} would otherwise give a global energy-conserving
weak solution, contrary to Theorem~\ref{thm:weak}. Thus no subsequence
of the approximating data can have infinitely many common cutoffs.

\paragraph{Scope of the comparison.}
For the questions in~\cite[\S4, Uniqueness and Energy equality]{gap},
the initial energy bound is essential to our argument. It gives
uniqueness against a smooth solution before $T$. We leave open the
existence of a weak solution through $T$ without that bound. In
particular we have constructed no weak solution violating energy
equality, and we draw no conclusion about uniqueness among
unrestricted weak solutions.

Two positive results help locate the loss of compactness.
For data converging in $D(A^{3/4})\times D(A^{1/4})$, Ghisi and
Gobbino~\cite[Theorem~2.2(2) in the preprint]{almost} prove
continuous dependence in that topology on compact intervals
strictly inside the lifespan of the limiting solution. The endpoint
$T$ is essential here. For the Kirchhoff--Pohozaev law
$m(s)=(1+s)^{-2}$, Campos, Killip and Vi\c{s}an~\cite[Definition~1.2
and Theorems~1.3, 1.5]{poho} prove global existence in the energy
space and propagation of uniform smallness of the high-frequency
tails for bounded smooth families with this property. On a bounded
string their bounds imply relative compactness of the states on
bounded time intervals for every convergent sequence of smooth data,
by projection onto finitely many modes. Theorem~\ref{thm:approximation}
shows that this conclusion fails for $m(s)=1+s$.

\clearpage
\section{Exponential separation on a two-mode energy surface}\label{sec:separation}

A simple mode is a periodic motion supported on one eigenfunction.
For a fixed pair of distinct positive eigenvalues, Ghisi and
Gobbino~\cite[Theorem~1.1]{ggstable} prove orbital stability of a
simple mode at sufficiently small energy within the two-mode system
for smooth nonnegative laws $a$ with $a(0)>0$ and $a'(0)\ne0$.
For each fixed higher perturbing frequency they also prove instability
on the same energy surface at sufficiently large energy
\cite[Theorem~1.1 and Definition~2.2]{ggunstable}, assuming that $a$
is positive, nondecreasing and $C^1$, with
$a(\sigma r)/a(\sigma)\to0$ as $\sigma\to\infty$ for every $0\le r<1$.
For $a(s)=1+s$ this ratio tends to $r$. For the affine law itself,
Cazenave and Weissler~\cite[Theorem~1.1]{cw96} construct two-mode
trajectories converging exponentially to a simple mode on the same
high energy surface for certain frequency ratios, including $3$.
Reversing time gives exponential tracking in the past. This alone
does not control the distance for the entire future.

On tori, Baldi, Giuliani, Guardia and Haus construct small global
solutions supported on four Fourier spheres
\cite[Theorem~1.1 and Remark~1.2]{bggh}.
Symbolic dynamics for an effective system
\cite[Proposition~4.7]{bggh} controls the timing of oscillations of
size $\varepsilon^2$ in the $H^{3/2}\times H^{1/2}$ norm of the
solution on $[0,K\varepsilon^{-3}\log(1/\varepsilon)]$.

The two words of Section~\ref{sec:words} describe returns of
the exact two-mode system for the Dirichlet string. Both modes are
active on each of two periodic orbits. A connecting trajectory tracks
the first exponentially in the past and stays a positive distance
from its entire orbit after a prescribed time. Multiplying both
frequencies by the same integer speeds up the motion while preserving
the energy and the size of the separation in $X$.

\begin{mainclaim}[Two-mode separation]\label{thm:separation}
There are constants $C,c,\delta>0$ such that for every $T_0>0$ and
every integer $m\ge1$ there are two real smooth solutions $u,\tilde u$
of \eqref{eq:string} on $\mathbb R\times[0,\pi]$, both supported on
the sine frequencies $5m,18m$ and both of doubled energy $2\,002\,000$.
Writing
\[
 d_m(t)=\big\|(u(t),u_t(t))-(\tilde u(t),\tilde u_t(t))\big\|_X,
\]
we have
\begin{equation}\label{eq:two-mode-estimate}
 \begin{aligned}
 d_m(t)&\le C\exp\bigl(-cm(T_0-t)\bigr) &&(t\le T_0),\\
 d_m(t)&\ge\delta &&(t\ge T_0).
 \end{aligned}
\end{equation}
\end{mainclaim}

\begin{proof}
Use the modal system \eqref{eq:modal} in time $r$, with
\[
 \beta=1/2000,\qquad E=1001/2000,\qquad (h_1,h_2)=(1,18/5).
\]
Write $p_i$ for the variable $v_i$ of that system and
$|\cdot|$ for the Euclidean norm of the four coordinates. The energy
surface is compact and the flow $\Psi_r$ is complete.

\paragraph{Two periodic orbits and a connection.}
Take the constant repetitions of $\mathsf A$ and $\mathsf B$ and the
sequence with $\mathsf A$ at every negative word index and $\mathsf B$
at every nonnegative word index. Let $P,Q,W$ be the corresponding
trajectories from Proposition~\ref{prop:words}, respectively.
In each case take $r=0$ at the first hit of word zero, with the signs
of its section representative. Undoing the prescribed sign
changes at the successive hits gives trajectories of the original
modal flow in both time directions.

For a trajectory $Y$ in this list write $s_j^Y$, $j\in\mathbb Z$,
for the successive hit times, with $s_0^Y=0$. These are exactly the
zeros of $p_1$. Indeed, each step ends at the first subsequent zero
and pair reflections preserve the zero set. The return time is smooth
near the rectangles by transversality of the return and the exclusion
of earlier zeros in Section~\ref{sec:words}. Its positive minimum and
finite maximum on the finite collection of closed rectangles give
\[
 0<a\le s_{j+1}^Y-s_j^Y\le M .
\]
Thus the consecutive flights cover $\mathbb R$.

For each constant repetition the section representative repeats after
one word by uniqueness of the coded orbit. The net pair reflection
over the word squares to the identity and commutes with the flow.
Hence two word durations give a period in the original coordinates.
The compact orbits $\mathcal P=P(\mathbb R)$ and
$\mathcal Q=Q(\mathbb R)$ are disjoint. Indeed, an intersection
would identify the trajectories up to a time translation by uniqueness,
so the increasing lists of all their hits would agree up to an index
shift and the same time translation. At a hit the condition
$|x_2|<1/10$ is independent of the signs and detects precisely
node~46. It occurs once per word on $Q$ and never on $P$.
Consequently
\[
 \rho=\operatorname{dist}(\mathcal P,\mathcal Q)>0.
\]

\paragraph{Exponential tracking with a time shift.}
On the past half-line put $V=P$ and $j_k=-k-1$, and on the future
half-line put $V=Q$ and $j_k=k$, for $k\ge0$. Here the indices count
individual hits. The node labels of $W$ and $V$ agree from $j_k-k$
through $j_k+k$. By the locality estimate of Section~\ref{sec:words} the
section representatives at $j_k$ differ by at most $2R_*\gamma^k$
in frame coordinates, where $\gamma=231/250$. The signs used to
recover the actual states at that hit coincide, since they depend
only on the steps between that hit and hit zero. The section
embedding and the return time have bounded derivatives on each
rectangle. Thus, with $b_j^Y=s_{j+1}^Y-s_j^Y$, there is $D>0$ such that
\[
 |W(s_{j_k}^W)-V(s_{j_k}^V)|+|b_{j_k}^W-b_{j_k}^V|\le D\gamma^k .
\]
In particular $\Delta_k=s_{j_k}^V-s_{j_k}^W$ satisfies
$|\Delta_{k+1}-\Delta_k|\le D\gamma^k$. The difference uses the
flight at $j_k$ in the future and at $j_{k+1}$ in the past.
On each half-line there is therefore a limiting shift $\theta$ with
\[
 |\Delta_k-\theta|\le D\gamma^k/(1-\gamma).
\]

For $s_{j_k}^W\le r\le s_{j_k+1}^W$, set $q=r-s_{j_k}^W\in[0,M]$.
Then
\[
 W(r)=\Psi_q\bigl(W(s_{j_k}^W)\bigr),\qquad
 V(r+\theta)=\Psi_{q+\theta-\Delta_k}\bigl(V(s_{j_k}^V)\bigr).
\]
Both flow times stay in a fixed compact interval. Smooth dependence
on the initial state and time gives a bound by a constant times
$\gamma^k$ for the distance between these two states. Since
$|r|\le(k+1)M$, we have $\gamma^k\le\gamma^{-1}e^{-\nu|r|}$
with $\nu=-\log(\gamma)/M>0$. With the two limiting shifts
$\theta_-,\theta_+$ and a common $K>0$ this proves
\begin{equation}\label{eq:two-mode-tracking}
 \begin{aligned}
 |W(r)-P(r+\theta_-)|&\le K e^{\nu r} &&(r\le0),\\
 |W(r)-Q(r+\theta_+)|&\le K e^{-\nu r} &&(r\ge0).
 \end{aligned}
\end{equation}

\paragraph{Separation for the entire future.}
Choose $R>0$ with $K e^{-\nu R}\le\rho/2$. The second estimate
gives $\operatorname{dist}(W(r),\mathcal P)\ge\rho/2$ for $r\ge R$.
If $W$ ever met $\mathcal P$, uniqueness would keep it on
$\mathcal P$ for all later times. Hence $W([0,R])$ and
$\mathcal P$ are disjoint compact sets. We obtain
\[
 \operatorname{dist}(W(r),\mathcal P)\ge
 d_*:=\min\bigl\{\rho/2,\operatorname{dist}(W([0,R]),\mathcal P)\bigr\}>0
 \qquad(r\ge0).
\]
In particular this holds against the same translate of $P$ that
tracks $W$ in the past.

\paragraph{Return to the string.}
For the prescribed $T_0,m$ set
\[
 r=\frac{5m(t-T_0)}{\sqrt\beta},\qquad n_i=5mh_i,\qquad
 (n_1,n_2)=(5m,18m).
\]
For either trajectory $Y(r)=W(r)$ or $Y(r)=P(r+\theta_-)$, with
components $(x_i(r),p_i(r))$, put
\[
 u^Y(t,\xi)=\sum_{i=1}^2
 \frac{x_i(r)}{n_i\sqrt\beta}\,\varphi_{n_i}(\xi).
\]
Since $x_i'=h_i p_i$, the coefficients satisfy
\[
 n_i u^Y_{n_i}=\frac{x_i}{\sqrt\beta},\qquad
 \partial_t u^Y_{n_i}=\frac{p_i}{\beta},\qquad
 S(u^Y)=\frac1\beta\sum_i x_i^2 .
\]
The second equation of \eqref{eq:modal} gives
\[
 \partial_t^2 u^Y_{n_i}
 =-\frac{n_i}{\beta^{3/2}}\Bigl(\beta+\sum_j x_j^2\Bigr)x_i
 =-n_i^2\bigl(1+S(u^Y)\bigr)u^Y_{n_i}.
\]
All other coefficients vanish, so these are global smooth Dirichlet
solutions of \eqref{eq:string}. Each has doubled energy
\[
 H(u^Y,\partial_t u^Y)
 =\beta^{-2}\left(\sum_i p_i^2+\beta\sum_i x_i^2+
                      \tfrac12\Bigl(\sum_i x_i^2\Bigr)^2\right)
 =E/\beta^2=2\,002\,000 .
\]
Writing $\Delta x_i,\Delta p_i$ for the coordinate differences at $r$,
orthogonality yields
\[
 d_m(t)^2=\beta^{-1}\sum_i|\Delta x_i|^2+
           \beta^{-2}\sum_i|\Delta p_i|^2 .
\]
Since $0<\beta<1$, we obtain
\[
 \beta^{-1/2}|W(r)-P(r+\theta_-)|\le d_m(t)
 \le\beta^{-1}|W(r)-P(r+\theta_-)| .
\]
The past estimate in \eqref{eq:two-mode-tracking} and the future
bound $d_*$ prove
\eqref{eq:two-mode-estimate} with $C=K/\beta$,
$c=5\nu/\sqrt\beta$ and $\delta=d_*/\sqrt\beta$.
\end{proof}

\paragraph{Consequences for the solution map.}
Let $\mathcal D$ be the union over $m\ge1$ of the data of doubled
energy $2\,002\,000$ supported on $\{5m,18m\}$. The finite systems
give global smooth solutions for all these data. Write $\Phi_t$ for
the map taking the initial state to its state at time $t$. For each
fixed $t_*>0$, $\Phi_{t_*}$ fails to be uniformly continuous from
$(\mathcal D,\|\cdot\|_X)$ to $X$. Indeed, taking $T_0=t_*$ in
Theorem~\ref{thm:separation} gives data $z_m,\tilde z_m$ with
\[
 \|z_m-\tilde z_m\|_X\le C e^{-cm t_*},\qquad
 \|\Phi_{t_*}z_m-\Phi_{t_*}\tilde z_m\|_X\ge\delta .
\]

Even allowing any fixed finite loss $s\ge0$ in the output norm
\[
 \|(v,w)\|_{X_{-s}}^2
   =\sum_{n\ge1}n^{-2s}\bigl(n^2|v_n|^2+|w_n|^2\bigr),
\]
there is no uniform H\"older estimate of any positive exponent
$\alpha$ with input distance in $X$. Such an estimate with constant
$L$ would imply
\[
 \delta(18m)^{-s}
 \le\|\Phi_{t_*}z_m-\Phi_{t_*}\tilde z_m\|_{X_{-s}}
 \le L C^\alpha e^{-\alpha cm t_*},
\]
where the lower bound uses the two output frequencies. Multiplying
by $(18m)^s$ and letting $m\to\infty$ gives a contradiction.

For the law $1+s$, Arosio and Panizzi~\cite[\S7, pp.~323--324]{ap96}
use travelling waves on $\mathbb R$ to show failure of H\"older
dependence from $H^2\times H^1$ data to displacements in
$C([0,T],H^2)$. Their Theorem~7.1 gives a local H\"older estimate
at a fixed datum with additional regularity. Here the smooth
Dirichlet data vary with the frequency scale on a single energy
surface. Our conclusions concern uniform estimates from $X$ and
imply no discontinuity at a fixed datum.

\clearpage
\section{Real spectra and smooth bounded domains}\label{sec:domains}

The arithmetic input in Section~\ref{sec:generationproof} is the
ability to approximate a dilated frequency uniformly over the
infinite itinerary. The integer return counts and the periodic
choices of factors are internal to the construction. The physical
frequencies themselves can be real.

\subsection{A spectral criterion}\label{sec:spectral}
Let $\mathcal H$ be a real Hilbert space and let $A$ be a
nonnegative self-adjoint operator on $\mathcal H$.
Use $S(u)=\|A^{1/2}u\|^2$ and $H(u,v)=\|v\|^2+S(u)+S(u)^2/2$.
Give $D(A^{1/2})$ the graph norm, including $\|u\|$.
Call a solution smooth in the operator domain if $u,u',Au,Au'$
are smooth $\mathcal H$-valued paths with $u,u'\in D(A)$
and $(Au)'=Au'$. At $0$ we take right derivatives.

\begin{theorem}[Spectral criterion]\label{thm:spectral}
Suppose that an orthonormal family $(e_k)_{k\in I}$ satisfies
$Ae_k=\nu_k^2e_k$ with $\nu_k>0$, and that
\begin{equation}\label{eq:cover}
 \exists C,r_0>0\quad
 \forall r\ge r_0\quad \exists k\in I\quad |\nu_k-r|\le C .
\end{equation}
Then the equation
\[
 u''+(1+\|A^{1/2}u\|^2)Au=0
\]
has data in $D_\infty(A)^2$ with a solution of finite maximal
smooth lifespan $T>0$ in the operator domain. Its doubled energy
is constant. All nonnegative powers of $A$ applied to either
component are smooth on $[0,T)$. The pair converges weakly in
$D(A^{1/2})\times\mathcal H$ to data in $D_\infty(A)^2$ of
strictly lower doubled energy. Even $(A^{1/2}u,u')$ has no
strongly convergent subsequence as $t\uparrow T$.
Estimate~\eqref{eq:domainrate} holds with the Hilbert norm for
every real $\sigma>0$ on this one solution.
\end{theorem}

The family need not be complete. The use of an orthonormal
family already occurs in~\cite[Theorem~2.3]{map}, with an exact
geometric progression of frequencies. Here the rest of the spectrum
is unrestricted, and \eqref{eq:cover} is a sufficient condition.

\begin{proof}
\emph{One choice of modes.}
Fix $Q=8C+r_0$. For each $n\ge0$ select $k_n\in I$ approximating
$Q(5/4+n/2)$ in \eqref{eq:cover}, and put $\gamma_n=\nu_{k_n}/Q$.
Then
\[
 |\gamma_n-(5/4+n/2)|\le 1/8,
 \qquad (n+1)/2\le\gamma_n\le 2(n+1).
\]
Consecutive centers differ by $1/2$, so these frequencies are
strictly increasing and the indices are distinct. For $r\ge1$
choose $n(r)=\lfloor 2(r-1)\rfloor$. The distance from $r$ to
the corresponding center is at most $1/4$. Thus
$|\gamma_{n(r)}-r|\le3/8\le1/2$.

Use exactly the itinerary in the proof of Theorem~\ref{thm:classical}.
Choose the width, ideal frequencies $\Omega_i$, waiting rule and
$J$ in the order of Section~\ref{sec:generationproof}.
For large $J$ take $R=\lceil e^{4\kappa J}\rceil$ and put
\[
 n_i=n(R\Omega_i),\qquad
 \omega_i=\gamma_{n_i},\qquad b_i=e_{k_{n_i}} .
\]
The positive lower bound and uniform relative separation from
Section~\ref{sec:bands} give $R\Omega_i\ge1$ and
$R|\Omega_i-\Omega_{i'}|>1$ for all distinct labels. Hence
the $\omega_i$ are distinct, and the $b_i$ are orthonormal
eigenvectors of physical frequencies $Q\omega_i$. Once chosen
they are common to every finite truncation. In the normalized clock
one has $R\Omega_i/2\le\omega_i\le3R\Omega_i/2$, and for all
$i=(l,d)$ and $j\ge0$,
\begin{equation}\label{eq:griderror}
 \frac{|\omega_i/(Ra^j)-a^{-j}\Omega_i|}{\delta_j^2}
 \le \tfrac12\exp\{-2\kappa J-j(\log a-2\kappa)\}.
\end{equation}
In particular the error divided by $\delta_j^2$ tends to zero
uniformly as $J$ increases. This uses $\kappa<(\log a)/5$.
The comparison constants for $\omega_i/(Ra^j)\asymp a^{l-j}$
use only the original factor box. These choices are independent of the truncation depth, the
Sobolev exponent and the eventual terminal time.

\emph{The common modal limit.}
Use $\rho_i=\omega_i/(Ra^j)$ in \eqref{eq:genenergy}. The
construction up to Section~\ref{sec:trial} takes place at the
ideal frequencies. In the trial systems the local return and
flight estimates use smooth dependence on the real parameters,
with the same shared endpoint frequencies for both incident edges.
The error required in Section~\ref{sec:matching} can be made
arbitrarily small relative to $\delta_j^2$ by \eqref{eq:griderror}.
The far past and future estimates of Section~\ref{sec:far} use the
two-sided comparison with $a^{l-j}$. The section constraints,
energy adjustment and finite fixed point proof therefore apply
without changing a return count or the set of labels at any cut.
There is no interaction integral between different eigenfunctions
in \eqref{eq:genenergy}. Only the sum of the squares of the
weighted positions enters the common coefficient.

Take the limit in Section~\ref{sec:limit} before forming a spatial
series. With $s$ denoting time in this limit, the result is one
family on $[0,T_0)$ satisfying
\[
 \frac{dx_i}{ds}=\omega_i v_i,\qquad
 \frac{dv_i}{ds}=-\omega_i\Big(b+\sum_h x_h^2\Big)x_i,
 \qquad b=\beta-B>0.
\]
All the compact-interval estimates on time derivatives still hold.
Indeed the Gaussian majorants are summable against all powers of
$\omega_i\asymp Ra^l$, and the same is true with $n_i+1$ by
the comparison with $\gamma_{n_i}$. Zero extension is made on
one fixed set of indices. The coefficient limits at $T_0$ have
$\sum_i(x_i^\star)^2=B$ and $\sum_i(v_i^\star)^2=G$, and retain
the Gaussian bound. On every closed edge of generation $j$ the
active labels carry a fixed positive amount of squared amplitude
at frequencies comparable to $Ra^j$. The passive contribution
to each fixed positive moment is bounded. In particular
\begin{equation}\label{eq:modalrate}
 \sum_i\omega_i^{4\sigma}(x_i^2+v_i^2)
  \asymp (Ra^j)^{4\sigma}
  \asymp\left(\frac{\log^2(1/(T_0-s))}{T_0-s}\right)^{4\sigma}
  \quad(s\uparrow T_0).
\end{equation}
The estimates at joins give this for every sufficiently late
time. The extraction was made before $\sigma$ was specified.

\emph{Return to the given operator.}
Set $s=Qt/\sqrt b$ and $T=\sqrt b\,T_0/Q$. Define
\begin{equation}\label{eq:physicalseries}
 u(t)=\sum_i\frac{x_i(s)}{\sqrt b\,Q\omega_i}\,b_i,
 \qquad u'(t)=\sum_i\frac{v_i(s)}b\,b_i .
\end{equation}
Every term belongs to the closed span of the selected eigenvectors.
On this subspace $A^\theta$ multiplies the $i$th coefficient by
$(Q\omega_i)^{2\theta}$. This follows from the spectral calculus,
or by closing the graph on finite sums for which the identity
is immediate. Indeed the weighted square sum is the graph domain
condition, and finite truncations converge in that graph norm.
For the general calculus one can complexify and restrict back to
the real space~\cite[Theorems~3.2 and~3.6]{Teschl}.
The estimates on all time derivatives permit termwise
differentiation in every such graph norm on compact time intervals.
All other spectral components vanish.

In particular $S(u)=b^{-1}\sum_i x_i^2$ and the coefficient of
$b_i$ in $u''$ is
$-Q\omega_i(b+\sum_h x_h^2)x_i/b^{3/2}$.
This proves the equation with law $1+S$ exactly. By the finite
energy identity and compact-interval convergence,
\[
 H(u,u')=b^{-2}(E+G+\beta B-B^2/2).
\]
For the sum of squared norms on the left of \eqref{eq:domainrate}
we obtain
\[
 Q^{4\sigma}\sum_i\omega_i^{4\sigma}
       \left(\frac{x_i(s)^2}b+\frac{v_i(s)^2}{b^2}\right).
\]
Since $T_0-s=Q(T-t)/\sqrt b$, the logarithms differ by a constant,
and \eqref{eq:modalrate} gives \eqref{eq:domainrate}.

Replacing $x_i,v_i$ in \eqref{eq:physicalseries} by their limiting
coordinates gives a pair in $D_\infty(A)^2$. Boundedness in the
energy graph norm follows from conservation and the positive
lower bound on the selected frequencies. Coordinate convergence,
density in the selected span and zero orthogonal components give
weak convergence, also for the zeroth-order displacement.
The trace has doubled energy $b^{-2}(G+\beta B-B^2/2)$.
The loss is $E/b^2>0$. Strong convergence even of the pair
$(A^{1/2}u,u')$ along a subsequence would contradict continuity
of the doubled energy at this weak limit.

\emph{Maximality.}
Compare with any solution $w$ smooth in the operator domain with
the same data. Put $z=u-w$ and $c_u=1+\langle Au,u\rangle$.
Self-adjointness gives $c_u-c_w=\langle Au+Aw,z\rangle$. On a
compact common time interval,
\[
 \frac{d}{dt}\left(\|z\|^2+\|z'\|^2+c_u\langle Az,z\rangle\right)
 =2\langle z,z'\rangle+2(c_w-c_u)\langle Aw,z'\rangle
       +c_u'\langle Az,z\rangle .
\]
The right side is bounded above by a constant times the nonnegative
quantity in parentheses. Gronwall's inequality gives uniqueness in
the entire space, even in the presence of a kernel of $A$. A longer
solution would be continuous at $T$ in the energy graph norm, since
$\|A^{1/2}z\|^2=\langle Az,z\rangle$ on $D(A)$.
This contradicts the absence of a strong trace.
\end{proof}

\subsection{The real Dirichlet spectrum}\label{sec:cover}
Let $\Omega$ for the moment be any nonempty bounded open subset
of $\mathbb R^d$, $d\ge1$. We recall the form construction to specify
the operator, the boundary condition and the norms. Put
$\mathcal H=L^2(\Omega,dx)$ and $V=H^1_0(\Omega)$, the completion
of $C_c^\infty(\Omega)$ in the norm with square
$\|v\|_2^2+\|\nabla v\|_2^2$. Equivalently take the closure of
the graph $v\mapsto\nabla v$ on these tests. The projection onto
the value is injective by testing distributional derivatives.
Define $A$ by
\[
 Au=f\quad\Longleftrightarrow\quad
 u\in V,\qquad
 \int_\Omega\nabla u\cdot\nabla z\,dx=\langle f,z\rangle
 \quad(z\in V),\qquad f\in\mathcal H .
\]
The tests are dense in $\mathcal H$, and the Poincar\'e inequality
gives strict positivity. The inclusion $J:V\to\mathcal H$ is
compact by zero extension and Rellich compactness on a containing
ball. The Riesz representation theorem in $V$ gives
$(1+A)^{-1}=JJ^*$. This compact operator is self-adjoint, positive
and injective. Its spectral resolution gives a real orthonormal
basis $(e_k)$ in $\mathcal H$ with $Ae_k=\nu_k^2e_k$, $\nu_k>0$.
Thus $A$ is positive self-adjoint with compact resolvent.
For the form procedure and the orthogonality relations see
\cite[Theorem~4.9, Sections~4.8, 4.10 and~6.4]{HunterPDE}.

Indeed $\langle e_k,z\rangle_V=(1+\nu_k^2)\langle e_k,z\rangle$
for $z\in V$, so the vectors $e_k/(1+\nu_k^2)^{1/2}$ form
an orthonormal basis of $V$. Completeness follows from
completeness in $\mathcal H$ and injectivity of $J$. Parseval
and convergence of the partial sums in $V$ give
\begin{equation}\label{eq:formpower}
 D(A^{1/2})=V,\qquad
 \|A^{1/2}z\|_2^2=\sum_k\nu_k^2|\langle z,e_k\rangle|^2
 =\int_\Omega|\nabla z|^2\,dx .
\end{equation}
For $s\ge0$, $D(A^s)$ is given by the square summability of
$\nu_k^{2s}\langle z,e_k\rangle$. The multiplier is independent
of the basis within each multiple eigenspace.

\paragraph{An interior test for every real frequency.}
A related consecutive eigenvalue bound is
$\lambda_{k+1}-\lambda_k\le C_{d,\Omega}k^{1/d}$ for $k>1$
in~\cite[Theorem~1.5]{CZY}. We give a direct proof of
\eqref{eq:cover} which needs no eigenvalue counting estimate.
Take a ball compactly contained in $\Omega$ and a nonzero real
$\chi\in C_c^\infty$ supported there. For $r\ge1$ put
$f_r=\chi\cos(rx_1)$ and $g_r=\chi\sin(rx_1)$.
Both belong to $D(A)$ by interior integration by parts, and
$\|f_r\|_2^2+\|g_r\|_2^2=\|\chi\|_2^2$.
By the product rule,
\[
 \begin{pmatrix}(A-r^2)f_r\\(A-r^2)g_r\end{pmatrix}
 =
 \begin{pmatrix}\cos(rx_1)&\sin(rx_1)\\
                 \sin(rx_1)&-\cos(rx_1)\end{pmatrix}
 \begin{pmatrix}-\Delta\chi\\2r\partial_1\chi\end{pmatrix}.
\]
The matrix is orthogonal at every point. Parseval yields
\[
 \sum_k(\nu_k^2-r^2)^2
 \bigl(|\langle f_r,e_k\rangle|^2+|\langle g_r,e_k\rangle|^2\bigr)
 =\|\Delta\chi\|_2^2+4r^2\|\partial_1\chi\|_2^2 .
\]
Choose $C_\Omega>0$ with
$C_\Omega^2\|\chi\|_2^2>
\|\Delta\chi\|_2^2+4\|\partial_1\chi\|_2^2$.
If every $|\nu_k^2-r^2|$ exceeded $C_\Omega r$, the left side
would exceed $C_\Omega^2r^2\|\chi\|_2^2$, a contradiction.
For the resulting $k$, division by $\nu_k+r\ge r$ gives
$|\nu_k-r|\le C_\Omega$. This proves \eqref{eq:cover} with $r_0=1$
and hence the operator-domain conclusion of Theorem~\ref{thm:spectral}
on every such open set.

\subsection{Classical reconstruction and the lifespan}\label{sec:classicaldomain}
\begin{proof}[Proof of Theorem~\ref{thm:domain}]
Now suppose the boundary is smooth. For $v\in D(A)$ with
$Av\in H^k(\Omega)$, global Dirichlet regularity gives
\[
 \|v\|_{H^{k+2}(\Omega)}
 \le C_k\bigl(\|Av\|_{H^k(\Omega)}+\|v\|_2\bigr)
 \qquad(k=0,1,\ldots)
\]
by~\cite[Theorem~4.31]{HunterPDE}. In particular
$D(A)=H^2(\Omega)\cap H^1_0(\Omega)$, with the reverse inclusion
by testing the distributional Laplacian. Iteration on
$v,Av,\ldots,A^{m-1}v$ gives
\begin{equation}\label{eq:ellipticbound}
 \|v\|_{H^{2m}(\Omega)}
 \le C'_m\sum_{j=0}^m\|A^jv\|_2,\qquad v\in D(A^m).
\end{equation}
Only this inclusion is needed. Higher powers have additional
boundary compatibility conditions. For $2m>\ell+d/2$ the
right side also controls the $C^\ell(\overline\Omega)$ norm by
Sobolev embedding~\cite[Theorem~3.49(3)]{HunterPDE}.

Apply this to the solution in \eqref{eq:physicalseries}.
On each compact time interval every time derivative is continuous
in every integer graph norm. Hence it is continuous with values
in each $C^\ell(\overline\Omega)$. The representatives agree
because continuous functions equal almost everywhere on the open
set agree on its closure. We obtain joint smoothness, including
the initial time. The zero trace on $H^1_0$ gives the pointwise
boundary value. The equation holds pointwise in $\Omega$ by
continuity, with $Au=-\Delta u$ and coefficient exactly
$1+\int_\Omega|\nabla u|^2\,dx$ by \eqref{eq:formpower}.
The same estimates give smooth representatives of the terminal
pair, both zero on the boundary. Formula~\eqref{eq:formpower}
identifies the weak and strong energy topologies, and the spectral
powers give precisely the norms in \eqref{eq:domainrate}.

Any competing classical solution smooth on each compact closed
cylinder also has time derivatives vanishing on the lateral
boundary, by differentiation there. Its displacement and velocity
are in $H^2\cap H^1_0$ and their negative Laplacians are smooth as
$L^2$-valued paths, by differentiation on compact cylinders. Thus
the comparison in Theorem~\ref{thm:spectral} applies to it, with
no assumption on its spectral support. Equality in $L^2$ gives
equality throughout the closed spatial domain. Existence on a
longer interval would give strong convergence at $T$, which
proves maximality.
\end{proof}

\subsection{The formal proof on a domain}\label{sec:formal}
The Lean entries are \texttt{Kirchhoff.spectral\_blowup} and
\texttt{Kirchhoff.domain\_blowup}. The intermediate result
\texttt{Kirchhoff.dirichlet\_spectral\_blowup} uses only openness,
boundedness, nonemptiness and $d>0$. The last geometric hypothesis
in Theorem~\ref{thm:domain} says that near each boundary point
the open set is the positive side of a smooth defining function
with nonzero differential there. The implicit function theorem
gives a signed graph in a coordinate direction. In the interior
one uses a small ball and a constant graph outside the ball.

\paragraph{From the certificate to the spectrum.}
The proof of \texttt{Kirchhoff.RealModes.modal\_blowup} uses the
same four connections and finite matching as the string proof.
In the normalized equations the two right sides for index $n$
use $\gamma_n$, with $n+1$ reserved as a comparable weight in
the summability estimates. The default choice $\gamma_n=n+1$
recovers the sine series. In the Hilbert statement a power on the
positive pure point subspace is defined by closing the linear span
of the pairs $(v,r^{2s}v)$ with $Av=r^2v$, $r>0$. The proof
establishes single-valuedness and agreement with any closed
operator having these eigenpairs. It also verifies the successive
power identities in the graph of the given $A$. On the domain
the proof constructs the full real basis from the compact form
inclusion and identifies all the powers with the diagonal
multipliers. It checks the half-power identity with the Euclidean
gradient of the actual representative.

\paragraph{Local estimates in the formal proof.}
For \eqref{eq:physicalseries} one only needs bounds on each
derivative of a normalized eigenfunction that grow at most
polynomially in its frequency. The formal proof derives these
bounds directly. We describe the steps to clarify the relation to
\eqref{eq:ellipticbound}.

In a patch with boundary graph $x_i=g(x)$, where $g$ is independent
of $x_i$, write $N=\partial_i$,
$b_j=\partial_j g$ for $j\ne i$, $b_i=-1$ and
$T_j=\partial_j+b_j N$. Thus $T_i=0$ and $[N,T_j]=0$.
For $j\ne i$ put
\[
 \Phi_h(x)=x+h e_j+\bigl(g(x+h e_j)-g(x)\bigr)e_i .
\]
This shear preserves volume and the signed height above the graph.
Choose a smooth cutoff $a$ supported inside the chart, equal to one
on a smaller patch. For small $|h|>0$ the operators
\[
 D_h v=a(v\circ\Phi_h-v)/h,\qquad
 D_h^*v=((av)\circ\Phi_{-h}-av)/h
\]
preserve $V=H^1_0(\Omega)$ and are adjoint in $L^2$.
Here functions are extended by zero for the compositions.
Moreover $D_h v\to aT_jv$ in $L^2$ by integration along the shear
on test functions and density in $V$.

Let $B$ be a finite sum of integral pairings of derivatives of order
zero or one in each factor, with smooth coefficients constant outside
compact sets. The limit
\[
 C_B(v,z)=\lim_{h\to0}\bigl(B(D_hv,z)-B(v,D_h^*z)\bigr)
\]
exists for $v,z\in V$ and belongs to the same class.
Indeed the leading differences on the two factors cancel by adjointness.
Differentiating the shear leaves a difference quotient of $\partial_k g$
times a translated first derivative. Differentiating the cutoff leaves
a difference quotient of a zeroth-order factor, or the adjoint difference
of a product of that factor with a derivative of the cutoff.
Commuting the remaining coefficients through a difference leaves only
their own difference quotients. These terms converge by strong continuity
of pullback in $L^2$, the first-order convergence above and uniform
convergence of the coefficient quotients on the relevant compact sets.

Give $V$ its full graph inner product $G$. A normalized eigenfunction
of frequency $\nu$ satisfies the first instance of
\[
 G(v,z)=(1+\nu^2)(v,z)_{L^2}+\sum_l B_l(v_l,z),
\]
where the sum is initially empty and the $v_l$ are lower-order terms.
Suppose the lower-order terms have already been differentiated, with
$D_h v_l\rightharpoonup v_l'$ in $V$. Testing at $D_h^*z$ shows that
$G(D_hv,z)$ tends to
\[
 (1+\nu^2)(aT_jv,z)_{L^2}
 + C_G(v,z)+\sum_l\{B_l(v_l',z)-C_{B_l}(v_l,z)\}.
\]
This is a bounded functional on $V$. Its Riesz representative is the
weak $V$-limit of $D_hv$ and equals $aT_jv$ in $L^2$.
The resulting equation has the same form. All its coefficients are
independent of the eigenfunction except for the displayed spectral
factor, so induction from $\|v\|_V^2=1+\nu^2$ for the normalized
eigenfunction gives polynomial bounds for each tangential word in $V$.

Write $f$ for the original eigenfunction. On the smaller patch let
$M$ be generated by $T^w f$ and $NT^w f$ for all words $w$ under
addition, smooth spatial multiplication and multiplication by scalars
polynomially bounded in $\nu$. Its elements have polynomial $L^2$
bounds and $T_jM\subset M$. In distributions,
\[
 b_j^2N^2 f=\partial_j^2f+(\partial_j b_j)Nf+
 b_j T_j Nf-\partial_j T_j f.
\]
Summing and using $\Delta f=-\nu^2f$ puts $N^2f$ in $M$, since
$\sum_j b_j^2\ge1$. Commutation gives $N^2 T^w f\in M$ for every $w$.
Hence $NM\subset M$, so every coordinate derivative of every order
belongs to $M$. This proves the local bounds also for $d=1$, where
there are no nonzero tangential fields.

\paragraph{Representatives on closed patches.}
On a smaller patch choose a smooth unit-mass kernel $\phi$ with
compact support in a small inward cone. The graph condition and a
local Lipschitz bound on $g$ allow one to choose $\delta>0$ so that
$z+s\operatorname{supp}\phi$ stays inside the original open patch
for $0<s\le1$ whenever $z$ is within $\delta s$ of the smaller
closed patch. For a local weak derivative $h$ write
\[
 F(s,z)=\int \phi(w)h(z+sw)\,dw .
\]
Spatial differentiation averages the corresponding weak derivatives.
Scale differentiation sums averages of $\partial_i h$ with kernels
$w_i\phi(w)$. These identities follow by testing against the
translated dilates. The same argument applies with any fixed
monomial times $\phi$.

The $L^1$ bounds give $F(t^2,z)=O(t^{-2d})$, with constants
polynomial in the frequency. If all such averages are
$O(t^{-k-1})$, differentiation in $t$ gives $O(t^{-k})$ by
the factor $2t$ in the scale derivative. At a center allowed at
scale $t^2$, the segment of scales from $t^2$ to $1$ remains
admissible. The mean value inequality improves the bound on
the average to $O(t^{-k})$. After $2d$ iterations all averages
are bounded, including the averages representing the first two
scale derivatives and the required spatial derivatives.
Consequently $F(s,\cdot)$ converges uniformly on the closed patch
as $s\downarrow0$. Lebesgue differentiation identifies the limit
with $h$ almost everywhere in the interior.

Use $F-s\partial_s F$ to identify the derivatives on the closure.
Its scale derivative is $-s\partial_s^2F$, so the error at each
endpoint of a chord is $O(s^2)$. Its spatial Hessian is bounded
throughout the tube, and its gradient converges to the indicated
limits for the first derivatives. For two nearby closed-patch
points $x,y$, take $s=2|x-y|/\delta$. Taylor's estimate along
the chord now gives the relative Fr\'echet derivative of the limit.
Applying this at every order, gluing by interior equality and taking
a finite cover gives simultaneous smooth representatives and
uniform polynomial bounds on their derivatives.

The zero extension of every form vector has bounded first
difference quotients in $L^2$. A nonzero continuous boundary
value would give a jump across a fixed piece of the local graph.
Translating normally to the graph base through a distance $h$
would then give a squared $L^2$ difference bounded below by
a positive multiple of $|h|$, contradicting the $O(h^2)$ bound.
Interior testing identifies the classical negative Laplacian.
These steps give the pointwise eigenfunctions used for
reconstruction. All mixed derivative series converge on compact
closed cylinders by the Gaussian bounds. Differentiation of the
series on nonconvex patches can use two short segments through a
common inward translate, of total length bounded by a fixed
multiple of the distance between their endpoints.

\paragraph{Comparison with arbitrary smooth solutions.}
The formal proof also verifies the form condition for a competitor
directly. For a smooth function $v$ vanishing on the boundary take
$v_n=v(1-\eta(nv))$, where $\eta$ is smooth, compactly supported
and one near zero. These functions have compact support in $\Omega$.
Their gradients converge in $L^2$ by dominated convergence, since
$1-\eta(nv)-nv\eta'(nv)$ is uniformly bounded and has a pointwise
limit. Testing in the interior identifies the limit with $\nabla v$.
The Dirichlet form identity follows by density. This argument also
applies to the velocity, so comparison requires only the pointwise
equation, smoothness and the boundary and initial data.

\paragraph{Version and verification.}
Version 2 extends the interval construction to real spectra and
smooth bounded domains. Theorems~\ref{thm:approximation},
\ref{thm:weak} and~\ref{thm:separation} retain their interval
hypotheses. In particular the exact frequency ratio $5:18$ of
Theorem~\ref{thm:separation} is not a condition on $\Omega$.
The \href{https://github.com/x-jn/kirchhoff-blowup}{accompanying repository}
contains the Lean sources, certificates and reproduction instructions.
The development uses Lean 4.37.1 and the Mathlib revision locked
in \texttt{lake-manifest.json}. The default \texttt{lake build}
includes both new results. The command \texttt{sh scripts/verify.sh}
also checks the two numerical integrations, audits the axioms and
requests independent kernel checks.

\clearpage
\appendix
\section{Slow passage by block matching}\label{app:blocks}

Here we give a second proof of the slow passage. Retain the elementary
maps, word estimate and cutoff at the start of Section~\ref{sec:graphs} and the
symplectic and joining arguments of Section~\ref{sec:persistence}. We replace the
invariant graphs and their persistence argument by a construction on
bounded sequences with the ordinary supremum norm. We use
Proposition~\ref{prop:words}, the coordinate charts of Section~\ref{sec:coordinates}
and the transverse limiting orbit of Section~\ref{sec:pendulum}.

\subsection{The limiting inverse}\label{sec:slowinverse}

Use one index $k\in\mathbb Z$ per slow block. For $k<0$ take
time-one pieces of $L$ up to the first switch. At $k=0$ take the
\emph{entire} finite schedule of Section~\ref{sec:pendulum} as one
block, including the adjusted last arc. For $k>0$ take a pair of
quarter periods $H,L$ in that order. Let $\Phi_k$ be the corresponding
limiting map and $p_k$ the transverse orbit at block starts in
coordinates $\eta=(\theta,\ell)$. Thus $p_0=(\pi/2,-K_L)$ and
$p_1=\Phi_0(p_0)$ is on the local stable graph. The operator on
bounded two-sided sequences
\[
 (\mathcal S v)_{k+1}=v_{k+1}-D\Phi_k(p_k)v_k
\]
has a bounded inverse. We also use this assertion on the two constant
block itineraries obtained by repeating either end at its fixed point.

Use the left limiting eigenbasis through index zero and the right
one from index one onward. Write $v_k=(s_k,u_k)$ in these coordinates
and $T_k$ for $D\Phi_k(p_k)$ from the basis at $k$ to the one at
$k+1$. As $k\to\pm\infty$, $T_k$ tends to a diagonal matrix with
$|\lambda_s^\pm|<1<|\lambda_u^\pm|$. Transform the residual
$e_k=v_{k+1}-T_kv_k$ by placing its stable component at $k+1$
and its unstable component at $k$, the latter multiplied by
$-1/\lambda_u^\pm$ with the sign chosen according to the tail.
Either choice works at $k=0$. These changes are bounded and
invertible. The resulting operator is $I-P$, where
\[
 (Pv)^s_{k+1}=(T_kv_k)^s,\qquad
 (Pv)^u_k=u_k+\big(u_{k+1}-(T_kv_k)^u\big)/\lambda_u^\pm.
\]
The absolute row sums are uniformly below one outside a finite set.
On a sufficiently far right tail every bounded homogeneous solution
is determined by its first stable coordinate, by contraction on all
remaining rows. Differentiating on the local stable manifold gives
a nonzero such solution. On the left the analogous line is the
unstable tangent. Transport to a common index and use transversality
from Section~\ref{sec:pendulum} to see that the kernel is zero.

\paragraph{Restoring finitely many rows.}
Set the exceptional rows of $P$ to zero to obtain $P_0$. The operator
$U=I-P_0$ is invertible by the geometric series. Write
\[
 (I-P)U^{-1}=I-F,\qquad F=(P-P_0)U^{-1}.
\]
The image of $F$ is supported on the finite set of exceptional
rows, hence is finite dimensional. As $I-F$ is injective, its
restriction to this invariant image is onto. For each bounded $b$
we may solve $(I-F)w=Fb$ there with
$\|w\|_\infty\le C\|b\|_\infty$. Then $v=U^{-1}(b+w)$ satisfies
$(I-P)v=b$ with a uniform bound. Undoing the changes of coordinates
proves the assertion for $\mathcal S$. For a constant end use its
own eigenbasis throughout, with no exceptional rows. All these
bounds are independent of the later detuning.

\subsection{Two coupled equations on bounded sequences}\label{sec:coupled}

Discretize the individual stays as in Section~\ref{sec:graphs}.
If a block contains stays of successive durations $t_j$ at letters
$P_j$, its elementary hit count is
\[
 i_{k+1}-i_k=\sum_j k_{P_j}\lfloor t_j/\varepsilon\rfloor,
 \qquad k_{\mathsf A}=1,\quad k_{\mathsf B}=90 .
\]
Here $i_k$ is the first hit index of block $k$, with $i_0=0$.
The finite middle is composed in chronological order, with a
separate rounding even for the final adjusted stay. The fast
reference $a_i$ is the exact planar orbit at nominal frequencies.
Write the exact maps as in \eqref{eq:slowrec}. In the following
argument the sequence $z$ of fast deviations is first an arbitrary
input with $\|z\|_\infty\le r$, and $\zeta_k$ is the prescribed slow
value at $i_k$. Run just the second recurrence of \eqref{eq:slowrec}
inside each block. Write $\mathcal E(z,\zeta)_i$ for the resulting
value at $i_k\le i<i_{k+1}$ and $\Psi_k(z,\zeta_k)$ for the value
computed at the right endpoint from that block. These right-end
values have not yet been matched to the next inputs.

There is a fixed neighborhood $\|\zeta-p\|_\infty\le r_0$,
$\|z\|_\infty\le r_0$, on which
\begin{align*}
 \|\mathcal E(z,\zeta)-\mathcal E(\tilde z,\tilde\zeta)\|_\infty
 &\le C(\|z-\tilde z\|_\infty+\|\zeta-\tilde\zeta\|_\infty),\\
 \|\Psi_k(0,\cdot)-\Phi_k\|_{C^1(B(p_k,r_0))}&\le C\varepsilon,\\
 \|D\Psi_k\|+\|D^2\Psi_k\|&\le C .
\end{align*}
The last line uses the supremum norm on all the fast inputs in a block.
To see uniformity, the number of elementary hits in any block is at
most $C_*/\varepsilon$, with the factor 90 included. If $M_j$ bounds
a first variation at the $j$-th hit from unit inputs, the next bound is
$(1+C\varepsilon)M_j+C\varepsilon$. For a second variation replace the
last term by $C\varepsilon(1+M_j)^2$. Both are uniformly bounded by
iteration. Third variations obey the same argument if needed.
For $z=0$, freezing the slow input during a word and then summing the
first-order increments gives error $O_{C^1}(\varepsilon^2+
\varepsilon\gamma^d)$ relative to one step of its limiting flow.
This follows directly from locality at the elementary hits and the
bounded word length, independently of any graph. On each run
$\sum\gamma^d\le2/(1-\gamma)$, including a block inside a longer
run. Iterating the value and derivative inequalities gives an
$O(\varepsilon)$ error per stay, including the time lost by rounding.
The number of stays per block is uniformly bounded since the entire
finite schedule was fixed before choosing $\varepsilon$. Composition
therefore gives the second displayed estimate, including at $k=0$.
For a prefix inside a block, start at $p_k$, apply the exact flows
for the full prescribed times of completed stays, then apply the
current flow for $\varepsilon$ times the number of completed words in
the current stay. Call this sample $\bar\eta_i$. A partially
traversed word adds at most $90$ bounded increments of size
$O(\varepsilon)$, so
$|\mathcal E(0,p)_i-\bar\eta_i|\le C\varepsilon$.
First use the cutoff in Section~\ref{sec:graphs}, then shrink $r_0$
using the first estimate so that all values stay in the unmodified
region. For the contraction only the value and derivative
comparisons at $p_k$ are needed. The uniform second derivative
estimate and the first derivative comparison give, for small $v_k$,
\[
 \|D_\zeta\Psi_k(z,p_k+v_k)-D\Phi_k(p_k)\|
 \le C(\varepsilon+\|z\|_\infty+|v_k|).
\]

Write $\zeta=p+v$. For the fast difference operator $\mathcal L$ of
Section~\ref{sec:words} and the slow operator $\mathcal S$ above, use the simultaneous
update
\begin{align*}
 z^+ &=\mathcal L^{-1}
 \big(Q_{i-1}(z_{i-1},\mathcal E(z,p+v)_{i-1})\big)_i,\\
 v^+ &=\mathcal S^{-1}
 \big(\Psi_{k-1}(z,p_{k-1}+v_{k-1})-p_k
       -D\Phi_{k-1}(p_{k-1})v_{k-1}\big)_k .
\end{align*}
The first nonlinear term has size $O(\varepsilon^2+\|z\|_\infty^2)$.
The second has size $O(\varepsilon+\|z\|_\infty+
\varepsilon\|v\|_\infty+\|v\|_\infty^2)$. On the closed ball
\[
 \max\{\varepsilon^{-1}\|z\|_\infty,\|v\|_\infty\}\le M\varepsilon
\]
the two rows of the Lipschitz estimate in the unscaled variables
are bounded entrywise by
\[
 \begin{pmatrix}
 O_M(\varepsilon^2)&O_M(\varepsilon^2)\\
 O(1)&O_M(\varepsilon)
 \end{pmatrix}.
\]
Indeed the first row uses $D_zQ=O(|z|+\varepsilon^2)$,
$D_\eta Q=O(\varepsilon^2)$ and the first bound for $\mathcal E$.
The lower right uses $D_\zeta\Psi_k(0,\cdot)-D\Phi_k=O(\varepsilon)$
and the uniform second derivative bound. Conjugating by
$\operatorname{diag}(\varepsilon^{-1},1)$ gives norm $O_M(\varepsilon)$.
The image of zero has scaled norm $\le C\varepsilon$ independent of $M$.
With the cutoffs fixed, take the maximum of the constants $C$
for the three codes of each of the two replacements. Choose a
single $M>2C$ for these six problems, then decrease the common
positive $\varepsilon$ until the scaled Lipschitz bound is below
$1/2$. Each update takes the closed ball strictly into its interior.
The fixed points match all block endpoints and satisfy both
elementary recurrences exactly. In the original section coordinates
there is a constant $B$, independent of $\varepsilon$ and the hit,
such that on all six sequences
\[
 |z_i|\le B\varepsilon^2,\qquad
 |\eta_i-\bar\eta_i|\le B\varepsilon .
\]
The first estimate uses the bounded frame matrices. The second
uses the estimate for $\mathcal E$ and the prefix comparison.

\subsection{The full tangent test and the ends}\label{sec:fulltangent}

Let $J_i$ be the derivative of the elementary map at the matched
orbit, at fixed detuning. For any bounded forcing $b=(b^z,b^\eta)$
consider
\[
 (\xi_{i+1},\omega_{i+1})
   = J_i(\xi_i,\omega_i)+b_{i+1}.
\]
Retain all $\xi_i$ and $w_k=\omega_{i_k}$. Within block $k$ of
length $N_k=i_{k+1}-i_k$, the slow variation is the derivative
of the slow recursion applied to $(\xi,w_k)$, plus $d_{k,j}$ at
offset $j$. With $i=i_k+j$ the latter satisfies
\[
 d_{k,0}=0,\qquad
 d_{k,j+1}=(I+\varepsilon D_\eta B_i)d_{k,j}+b^\eta_{i+1}
 \quad(0\le j<N_k).
\]
All derivatives here are evaluated along the solution. With
$N_*=\sup_k N_k\le C_*/\varepsilon$ this gives
\[
 \sup_{k,j}|d_{k,j}|\le N_*e^{C\varepsilon N_*}\|b^\eta\|_\infty .
\]

The update for $(\xi,w)$ has the same linear part as the
derivative of the simultaneous update. Before applying
$\mathcal L^{-1}$, add
$b^z_{i+1}+D_\eta Q_i\,d_{k,j}$ to its row $i+1$.
Before applying $\mathcal S^{-1}$, add $d_{k,N_k}$ to its row
$k+1$. The resulting affine map is a contraction with linear
part of norm below $1/2$ in the scaled norm. Its constant term
is bounded by $C_\varepsilon\|b\|_\infty$ for each fixed positive
$\varepsilon$. The fixed point and the reconstructed intermediate
variations give a unique bounded solution, with a bound of the
same form. In particular the full homogeneous kernel is zero.
The coordinate changes back to the physical sections and their
inverses are bounded for fixed detuning, as in
Section~\ref{sec:persistence}. No bound uniform as
$\varepsilon\to0$ is needed here.

\paragraph{Sampling the forced equations.}
For any strictly increasing sampling sequence $s_k$ of elementary
indices with bounded gaps, the difference equation with matrices
$J_{s_{k+1}-1}\cdots J_{s_k}$ inherits the same inverse norm bound.
Place the prescribed forcing at the sampled indices, extend it by zero
at all other hits, solve the elementary equation and restrict its
solution to $s_k$. For uniqueness propagate a homogeneous sampled
solution through all intermediate hits. Bounded gaps and bounded
matrices make this a bounded elementary variation, hence zero.
This applies to full periods on the tails and a single finite flight
in the middle. Changing to marked sections conjugates the derivatives
by the differentials of the local changes of section. These and their
inverses are bounded on the two convergent tails and the finite middle
at the chosen detuning.

\paragraph{Limits at the two ends.}
Repeat the construction for each periodic tail code, with the
same block repeated, including the two runs on the right. The solution
is periodic in blocks by uniqueness. The slow coordinate is exactly
the distinguished fixed point, since this constraint is preserved
by the update and by all elementary maps. The fast part is the
unique planar coded orbit for the perturbed pair by the strict
interior margin in Section~\ref{sec:words}. On the left this also gives the
individual word period. The bounded-variation test excludes all
unit-modulus multipliers. For the original connection, translate by
block boundaries tending to either infinity with $\varepsilon$ fixed.
Locality gives convergence of the planar references. The limiting
slow reference is constant. All finite windows have convergent
subsequences by compactness and the physical
elementary maps are eventually the tail maps on each such window.
After recentering, the maps and derivatives converge by locality
and smoothness. Any diagonal limit solves the tail recurrences
in the same closed ball. As both limiting difference operators are
invertible, this is equivalent to the fixed point equations for the
repeated tail. Uniqueness identifies the limit. In absolute
section coordinates write $X_i$ for the connecting sequence
and $Y_i^\pm$ for the two repeated sequences. There are only
finitely many residues in each period. Thus
\[
 X_i-Y^-_i\longrightarrow0\quad(i\to-\infty),\qquad
 X_i-Y^+_{i-i_1}\longrightarrow0\quad(i\to+\infty).
\]
For each node the closure of its connecting hits is contained in
the union of those hits and the two endpoint sequences at that
same node. This compact set is inside the smooth return domain.

Here is a direct exponential estimate. Work with either repeated
sequence $Y$ and let $a_0=0$ on the left and $a_0=i_1$ on the right.
Set $u_i=X_{i+a_0}-Y_i$ on a sufficiently remote half-line and
zero elsewhere. Write $(\mathcal D u)_{i+1}=u_{i+1}-J_i u_i$
for the difference operator of the repeated sequence in the
absolute coordinates. The inverse just proved is bounded there
as well, since a coordinate change with differential $R_i$ changes
the step derivative to $R_{i+1}J_i R_i^{-1}$.
Except at one destination index $b$,
$|(\mathcal D u)_{i+1}|\le\delta |u_i|$, with $\delta$ arbitrarily
small by differentiability at the finitely many periodic hits.
For any $j$ multiply by $w_i=e^{-r|i-j|}$. With
$K=\|\mathcal D^{-1}\|$ and $A_*=\sup_i\|J_i\|$ one gets
\[
 \|wu\|_\infty\le K\big(e^r\delta+(e^r-1)A_*\big)\|wu\|_\infty
    +K|(\mathcal D u)_b|e^{-r|b-j|}.
\]
Indeed $w_{i+1}/w_i$ is between $e^{-r}$ and $e^r$. Choose
$r,\delta>0$ to make the first coefficient less than $1/2$.
Since $w_j=1$, this proves exponential convergence at every
hit. The corresponding flight times converge exponentially too,
by smoothness on the same compact neighborhoods.

To see the nonlinear transverse intersection directly, fix a hit
$k$ and add a small vector $v$ at destination $k$ alone to the
elementary recurrences in these coordinates. Their residual is a
smooth map on an open neighborhood in the ordinary supremum norm,
by the compact domain observation and the finite list of maps.
The inverse just constructed on the connection gives a smooth
local solution $X(v)$ by the implicit function theorem. Its two
unforced halves have traces $X_k(v)$ and $X_k(v)-v$.
The preceding weight estimate, now using the connection's
derivative, shows exponential approach to the unperturbed orbit
on the respective halves, both for the differences and for
their first variations at zero. Uniform Taylor estimates give
the required small coefficient away from the jump.

The trace derivatives differ by the identity, so their images
span the section. They intersect trivially since a common vector
would give a bounded homogeneous variation on the full line.
Each image is isotropic by symplecticity and decay on its half-line,
so both have dimension two. Restricting the trace parameters to
a complement of each derivative kernel gives two transverse local
disks. The two planar connections follow by appending the
constant codes, as at the end of Section~\ref{sec:persistence}. The frequency neighborhood
in Section~\ref{sec:generationproof} may depend on the fixed positive detuning.

\section{Real Taylor remainders for the second integration}\label{app:real}

The second integrator, \texttt{regression/alt/rederive.cpp}, starts
from the same rational centers and frames. It uses second-order
variables and real derivative estimates throughout. To run it on
its own use \texttt{sh regression/alt/run.sh}. Its event window has
half-width less than $1/128$, so the first-return argument in Section~\ref{sec:words}
applies unchanged.

\paragraph{Reproducing the calculations.}
Run \texttt{sh regression/all.sh} from the accompanying repository
with a C++17 compiler, the GMP development libraries including the
C++ interface, and Python~3.8 or later. The command builds both
integrators and regenerates the endpoint tables from \texttt{nodes}
and \texttt{frames}. It runs serially by default. Set
\texttt{OPENMP=1} to enable parallel integration on systems with
OpenMP support. Both rational checks and the comparisons in
Section~\ref{sec:alttests} use the fresh integrations. The
rational inputs and the integration routines belong to the
accompanying certificate. No tables or code from the cited works
enter these computations.

The finite computations concern the planar returns and the four
intervals in Proposition~\ref{prop:words}. The transfer and limiting
arguments are analytic. They require no explicit numerical choice
of the final detuning, waiting lengths, Fourier data or blow-up time.

\subsection{Equations and alternative integral identities}\label{sec:altcolumns}

Write $X=(x,y)$, $D=\operatorname{diag}(1,18/5)$ and use
$(X,\dot X)$ with $\dot X=(p,gv)$.
Evolve $X''=-D^2 cX$ and directly differentiate in the two
initial frame directions. Each variational column $Z=(\delta x,\delta y)$
satisfies $Z''=-D^2(cZ+2(X\cdot Z)X)$. At time zero take
$(\delta y,\delta v)$ from the corresponding column of the input frame
and set
\[
 \delta x=-\frac{y\delta y+v\delta v/c}{x},\qquad
 \delta\dot x=0,\qquad \delta\dot y=g\,\delta v .
\]
Let $T$ be the enclosed first positive zero of $\dot x$. Evaluate the
fixed-time variations at $T$, including the step from $\tau_i$ to $T$.
The variation of the event time is
$\delta T=\delta\dot x(T)/(c(T)x(T))$.
Add $\dot y(T)\,\delta T$ to $\delta y(T)$ and
$-gc(T)y(T)\,\delta T$ to $\delta\dot y(T)/g$.

For each phase pair $q=(X_h,\dot X_h/h)$, let $U$ be a passive
solution in the same phase coordinates initialized to either $(0,1)$
or $(-1,0)$, chosen so that $\Delta=\det(q(0),U(0))$ is separated
from zero. The check of the reciprocal enforces this. With brackets
denoting endpoint difference, one has
\[
 C_h=\frac1\Delta\left[\frac{q\cdot U}{|q|^2}\right],
 \qquad
 D_h=2h\int c X_h^2\,dt + [X_h\dot X_h/h].
\]
The first formula follows by decomposing
$U=\Delta Jq/|q|^2+aq$ and differentiating $a$.
The second is the integrated product rule. The program carries a
Taylor integral of $c X_h^2$. These formulas avoid the forced column
and the normalized initial vector of the first verifier.

\subsection{Real derivative majorants}\label{sec:altmajorants}

Use $H=1/64$, order $n=42$ and 256 equal nominal substeps.
For a scalar $f$ let $f_k=H^kf^{(k)}(t)/k!$ at an arbitrary real
point $t$ on one substep. Put $r=1/8$. Conservation of the doubled
energy $1001/2000$ gives $|X|\le1$, $|\dot X_i|\le4$.
At the start of that substep let $M\ge1$ bound all auxiliary
positions and their physical derivatives in absolute value.
The maximum absolute row sum of the first-order system for those
columns is bounded by 53. Indeed
$h^2(c+2|X_i|(|x|+|y|))\le 13(1.001+2\sqrt2)<53$,
and the passive columns have smaller bounds. Thus at $t$ they
are bounded by $\exp(53H)M<3M$, for either time orientation.

For each component of $X$ and each position component $Z$ of
an auxiliary column, one has at every such $t$
\[
 |X_k|\le r^k,\qquad |Z_k|\le 3M r^k,
\]
where the first inequality is componentwise. Orders zero and one
follow from the preceding bounds. For the step $k\to k+2$ in the
second-order recurrence, the coefficient of a product of three
series has $\binom{k+2}{2}$ terms. After extracting $r^k$ and
the corresponding prefactor $1$ or $3M$, the remaining upper bound is
\[
 \frac{(4H)^2}{(k+1)(k+2)}
 \left(\beta+m\binom{k+2}{2}\right)<r^2 ,
\]
with $m=2$ for the base solution and $m=6$ for a variation
(two terms from $|X|^2 Z_i$, four from $2(X\cdot Z)X_i$).
The passive estimate follows as well.

The scaled coefficient of order $n+1$ for a physical derivative
is bounded by $3M(n+2)r^{n+2}/H$. For the primitive of $c X_h^2$
the bound is
\[
 \frac{H}{n+1}\left(\beta(n+1)+2\binom{n+3}{3}\right)r^n .
\]
All these quantities and the position bounds are smaller than
$2^{18}M\,8^{-n}$. Taylor's real remainder formula therefore justifies
the single error radius in the program for all step lengths of
magnitude at most $H$. This also applies to the last interval of
possible event times. The numerical factor $2^{18}$ is uniform. The bound $M$ is
recomputed at each start and can grow.

\subsection{Enclosures and tests}\label{sec:alttests}

The second code uses integer midpoint-radius balls with denominator
$2^{196}$. The product of balls with integer data $(m,r),(p,s)$
has unscaled uncertainty $|m|s+r(|p|+s)$ before division by the
denominator. Two units cover the separate roundings of center and
radius. The same estimate is summed before rounding each convolution.
Reciprocal and square root use outward bounds on the endpoints.
At the nominal time $\tau_i$ take $w=4\sup|\dot x|+2\cdot2^{-196}$,
checking $w<1/128$. Bound changes of $x,y$ over this window by
$w,4w$ using energy, and check $x<0$ and $\ddot x=-cx>1/2$
throughout. This brackets the event on each center and box run
separately. The mean value theorem places the signed time correction
in $-\dot x(\tau_i)/[\ddot x]$, where the denominator encloses
the whole window. The exact displacement is less than $w/2$ in
magnitude. Check that the rounded correction interval lies in
$[-1/64,1/64]$ and apply another degree-42 real Taylor step to
that interval. The final low velocity enclosure must contain zero.

The rational postprocessor uses all corners of each pair of intervals
to project onto the receiving frame. It applies the full-return signs
after the physical integration, including the additional high sign
at node 90. For the first mixed row it tests both the signed endpoint
of the diagonal interval of greatest magnitude and its midpoint
as pivots $p$. For each pivot the derivative and box inclusion tests
use
\[
 \max_{t\in a}|1-t/p|+\frac{1+|b|}{|p|},
 \qquad
 \max_{t\in a}|1-t/p|+\frac{1+|b|+|e_1|/R_*}{|p|}.
\]
The second row has respective bounds $|c_*|+|d|$ and
$|c_*|+|d|+|e_2|/R_*$. We also test $l>0$ and
$(1+|b|+|e_1|/R_*)/l<231/250$. Both rows and both pivots on all
93 edges meet the strict $231/250$ threshold. In particular the
endpoint pivot is exactly $\sigma_a m$ of Section~\ref{sec:parameters}.

\paragraph{Comparison and negative controls.}
The first integrator reports negated terminal coordinates and the
negated section derivative in standard coordinates. Undo that sign
and multiply the derivative on the right by the source frame $B_i$.
The resulting quantities can now be compared with the physical output
of the second integrator. The two center coordinates, four derivative
entries and four arc integrals give ten comparisons per node.
All 910 interval pairs overlap. At each of the 91 nodes the first
derivative determinant encloses one, as required by the constant
section form $g^{-1}dy\wedge dv$. The second determinant encloses
$\det B_i$, which gives the same test after correcting for the frame.

For the edges $90\to0$, $90\to1$, $0\to0$, $0\to1$ and $45\to46$,
the second mixed row at the center lies inside its allowed interval.
On each edge reverse the sign or shift the receiving center by
$100R_*$ in $y$. All ten altered tests fail. These controls and the
comparisons are diagnostic. The two integrations establish the same
four open intervals in Proposition~\ref{prop:words} from shared
input data, the same mathematical model and the GMP library.

\subsection{A longer real step for the same return boxes}\label{sec:longer}

The center image enters the mixed tests divided by $R_*$, whereas the
box derivatives and integral bounds enter without this large factor.
This permits different orders in the two integrations. For a second
mesh set
\[
 H=3/64,\qquad \rho=31/256,\qquad r=1/8.
\]
Since $\tau_i<15/4$ at every node, 80 equal nominal steps suffice.
We also check the upper bound $H$ on each rounded step. Use order 34
for the center and 19 for the box. The correction to the section event
always uses the shorter bound $1/64$ and order 42.

For this mesh the scaled derivatives, now formed with the new $H$,
satisfy the Euclidean estimates
\[
 \|X_k\|_2\le\rho^k,\qquad
 \|Z_k\|_2\le54M(k+1)\rho^k.
\]
Here $Z$ is a two-component variational or passive position column.
Energy gives $\|X\|_2\le1$ and
$H\|\dot X\|_2\le H(18/5)\sqrt E<\rho$. Applying the preceding row-sum
bound on three consecutive intervals of length at most $1/64$ bounds
each auxiliary scalar and its physical derivative by $27M$. This gives
both starting orders since $\sqrt2<2$ and $H<\rho$.

By Cauchy--Schwarz the coefficient of degree $k$ in $(X\cdot X)X$
has norm at most $\binom{k+2}{2}\rho^k$. For each of the three
differentiated cubic terms the weights $j+1$ at the varied factor
sum to $\sum_{j=0}^k(j+1)(k-j+1)=\binom{k+3}{3}$. Since
$\|D^2\|\le13$, division by the respective bounds at order $k+2$
gives the two ratios
\[
 13(H/\rho)^2\left(\frac12+\frac{\beta}{(k+1)(k+2)}\right),\qquad
 13(H/\rho)^2\left(\frac12+\frac{\beta}{(k+2)(k+3)}\right).
\]
Both are strictly below one. The passive recurrence has two fewer
terms. This proves the induction.

As $(k+1)(31/32)^k\le\sum_{j=0}^k(31/32)^j\le32$, the auxiliary
coefficients are bounded componentwise by $2048M r^k$. For
$6\le n\le42$ the position, physical derivative and primitive
remainders, after extraction of $M r^n$, have respective bounds
\[
 2048r,\qquad 2048(n+2)r^2/H,\qquad
 H\bigl(\beta+(n+2)(n+3)/3\bigr).
\]
Each is less than $2^{18}$. Thus the same outward integer rounding
applies, with a right shift by $3n-18$ followed by addition of one unit.

\paragraph{Combining the meshes.}
Keep the 256-step degree-42 integrations at nodes $0,46,90$.
At the remaining 88 nodes use the longer nominal step and the two
orders above. In both meshes the final signed correction uses
Section~\ref{sec:alttests} without change. We select each complete
row before applying the signs or changing to a receiving frame.
All its outgoing edge tests use the same enclosures. The resulting
table passes the strict tests on all 93 edges with both pivots,
the integral sign tests and the same open bounds on $K_f,K_g$.

For reconstruction the program \texttt{scripts/gen\_flights.py}
takes the second integration's endpoint table as its reference.
It records the interval state every 16 nominal steps at the center
and every eight on the box, and after each correction. This gives
\[
 3(16+32+2)+88(5+10+2)=1646
\]
checkpoints. These records split
the arithmetic into shorter calculations without changing the step
recurrence. The two full integrations in Section~\ref{sec:flow}
and Sections~\ref{sec:altcolumns}--\ref{sec:alttests} remain
separate checks.

\section{Bounded laws and prescribed energies}\label{app:laws}

\begin{corollary}[A bounded law]\label{cor:bounded}
There is a smooth bounded uniformly positive constitutive function on
$[0,\infty)$ for which the Dirichlet string exhibits the loss of
regularity in Theorem~\ref{thm:classical}.
\end{corollary}

\begin{proof}
Keep the Dirichlet Laplacian on $L^2(0,\pi)$. Let $\mathcal E$ be the
conserved doubled energy of the solution of Theorem~\ref{thm:classical}.
We have $\mathcal E>0$, since zero energy would give the zero
solution and a strong trace. Along the solution,
$S=\|A^{1/2}u\|^2\le\mathcal E$.
Choose a smooth $0\le\chi\le1$ on $\mathbb R$ equal to one up to
$\mathcal E+1$ and zero above $\mathcal E+2$. The law
\[
 m_*(s)=1+\int_0^s\chi(r)\,dr
\]
is smooth and satisfies $\tfrac12\le m_*(s)\le\mathcal E+3$ on
$(-\tfrac12,\infty)$. For every attained strain $S$ we have
\[
 m_*(S)=1+S,\qquad \int_0^S m_*(r)\,dr=S+S^2/2.
\]
The same trajectory therefore solves the new equation with the
same conserved doubled energy $\mathcal E$ and the same loss of
regularity.
\end{proof}

\paragraph{A conditional extension.}
The Lean theorem
\texttt{Kirchhoff.bounded\_law\_blowup} proves Corollary~\ref{cor:bounded}. Theorem~\ref{thm:prescribed}
below is a separate analytic result outside the scope of the
accompanying Lean proof. The hypotheses on a prescribed constitutive function matter.
For example, a constant positive coefficient conserves every
polynomially weighted modal energy. The following conditional result
uses a two-mode input for the prescribed law at the prescribed energy.
It plays no role in Theorem~\ref{thm:classical}.

\begin{theorem}[Prescribed law and energy]\label{thm:prescribed}
Let $m_0$ be smooth, bounded and uniformly positive on $[0,\infty)$,
put $M_0(s)=\int_0^s m_0(v)\,dv$, and fix a doubled energy $E_0>0$.
Suppose that for some ratio $r>1$ the two-mode system with frequencies
$1,r$ and coefficient $m_0(\sum_i x_i^2)$ has hyperbolic
single-frequency periodic orbits at energy $E_0$ and a transverse
heteroclinic connection between them on that energy surface.
Hyperbolicity and transversality are taken on fixed-energy sections.

Then the unforced Dirichlet problem
\[
 u_{tt}+m_0(\|A^{1/2}u\|^2)Au=0,\qquad
 \|u_t\|^2+M_0(\|A^{1/2}u\|^2)=E_0
\]
has data in $D_\infty\times D_\infty$ and a solution smooth on
$[0,T)\times[0,\pi]$ for some $0<T<\infty$, with no strong
energy-space limit and with divergence of every higher spectral norm
as in Theorem~\ref{thm:classical}.
\end{theorem}

For comparison, Definition~2.1 of~\cite{map} asks for exponential
decay at the two ends of an unforced connection. Here we require
hyperbolicity and transversality on the fixed energy surface.
The profiles in~\cite[Theorem~1.1]{bill} illustrate these stronger
hypotheses. For each admissible choice of parameters their law is
a positive constant plus two smooth, compactly supported peaks,
hence bounded and uniformly positive on $[0,\infty)$. In the
notation of~\cite[eqs.~(1.1)--(1.5)]{bill}, put
\[
 r=\sqrt{\nu},\qquad
 (x_1,v_1)=(x,x'),\qquad (x_2,v_2)=(r y,y').
\]
Then $x_1^2+x_2^2=x^2+\nu y^2$ and the doubled energy is
$E_0=2H=1/2$. This invertible change of variables preserves the
fixed-energy section dynamics. This example plays no role in
the proof of Theorem~\ref{thm:classical}.

\begin{proof}
We adapt Section~\ref{sec:generationproof} while retaining the Dirichlet spectrum, so that
frequency one and the rounded higher frequencies are available.
By time reversal we may orient the connection from the lower
frequency to the higher one. Fix sufficiently small $b_0,g_0>0$.
Use the reference law and reference doubled energy
\[
 \bar m(s)=m_0(b_0+s),\qquad
 \bar M(s)=M_0(b_0+s)-M_0(b_0),\qquad
 \bar E=E_0-M_0(b_0)-g_0>0.
\]
The same parameter argument as in Section~\ref{sec:persistence},
now with parameters $b_0,g_0$, continues the periodic orbits and
their transverse connection on the varying energy surfaces.
The physical system will have one additional oscillator
of frequency one. Use $B=b_0,G=g_0$ in the offset equations with
$\bar m,\bar M,\bar E$. Then the coefficient is exactly $m_0(S)$ and
the physical doubled energy is exactly $E_0$.

Use a single ordinary label $j$ per generation with frequency
$r^j\lambda_j$ before common scaling and rounding. With $b_0,g_0$
fixed, choose the periodic factors $\lambda_j$ close to one as in
Section~\ref{sec:bands}, varying one factor independently for each residue class
modulo $p$. Take $R$ large enough that all rounded frequencies exceed
one. Each edge is the continued switch from $j$ to $j+1$. Delete
the marked pair at its zero crossing. The only active section variable
is the external pair. The passive bands and waits of Section~\ref{sec:bands}
apply to the ordinary labels with $a=r$. A spectator differs from
each of the two edge labels, so the exclusion by orthogonality
applies unchanged. The finite inverse now has $2N$ free initial
scalars and $2N$ endpoint projections, with no internal joins or
internal end conditions. The cut, constant-tail and external
half-line cases of Section~\ref{sec:inverse} exhaust its possible normalized
limits. At a shared middle the deleted velocity is common and is
recovered by energy. The external labels on the incident edges are
distinct. No tangent matching in an extra center direction is needed.

At the terminal section write $Z_i^*=(x_i^*,v_i^*)$ for the ordinary
labels $i<N$, all of which obey the endpoint or passive bounds.
Give the extra oscillator the terminal vector
\[
 Z_-^*=\left(\sqrt{b_0-\sum_{i<N}(x_i^*)^2},
             \sqrt{g_0-\sum_{i<N}(v_i^*)^2}\right).
\]
The radicands are uniformly positive for large $J$.
Use variables $D_s=Z_-(s)-Z_-^*$ with zero terminal value and
$|D_{s+1}-D_s|\le C_1\sqrt{b_0+g_0}/(Rr^j)$ on a generation $j$
step. This is a convex constraint independent of the ordinary
variables. The total displacement from that terminal vector is
$O(C_1\sqrt{b_0+g_0}\,H_j/(Rr^j))$. Thus the additional error in
the two frozen sums is $O((b_0+g_0)H_j/(Rr^j))=o(\delta_j^2)$
for fixed $C_1$. The estimate applies on the short arcs too.
At the terminal mark the sums over the extra oscillator and
the ordinary labels strictly below $N$ are exactly
\[
 (x_-^*)^2+\sum_{i=0}^{N-1}(x_i^*)^2=b_0,\qquad
 (v_-^*)^2+\sum_{i=0}^{N-1}(v_i^*)^2=g_0 .
\]
The marked label $N$ is excluded. It has $x_N^*=0$ and
$(v_N^*)^2=\bar E$ by the energy relation. The passive set on the
last edge also excludes $N-1$, so restricting these sums to that set
costs at most $2R_{N-1}^2=o(\delta_{N-1}^2)$ in the sum of the two
absolute errors, as required in \eqref{eq:genfreeze}.

The finite evolution has $S$ in a compact interval by strict
positivity of $m_0$. All derivatives of the law used on this interval
are bounded. The coefficient bounds in Section~\ref{sec:trial} now follow from
$c'=m_0'(S)S'$ and $c''=m_0''(S)(S')^2+m_0'(S)S''$ with the same
expressions for $S',S''$ as for the derivatives of the affine
coefficient there. The extra pair is estimated separately from the
small sum $W$. Its relative frequency is $1/(Rr^j)$ and its amplitude
is bounded. The identity $(cx_i^2+v_i^2)'=c'x_i^2$ and the corrected
high-frequency form of Section~\ref{sec:far} use only positivity and those
derivative bounds. The external remainder estimate uses only smoothness
and homogeneity in the external oscillator along a prescribed
coefficient. These estimates therefore hold with new constants.

In the update propagate the trial terminal pair backward with the
trial transfers and subtract the same trial terminal pair to update
$D_s$. Its product norm is at most
$\exp(C\sum_j H_j/(Rr^j))\le2$ for large $J$. This gives the increment
bound for a fixed large $C_1$, chosen from energy and duration bounds
before $J$. The resulting continuous self-map has a fixed point,
where the extra pair matches across all nodes and solves its own
homogeneous equation. The ordinary compactness and escape estimates
are unchanged because the extra pair has size $O(\sqrt{b_0+g_0})$,
chosen small compared to $\sqrt{E_0}$. This gives the required
solution at the prescribed law and energy.
\end{proof}

\section{A fixed point argument for the finite matching}\label{app:fixed}

For completeness we prove the form of Brouwer's theorem used in
Section~\ref{sec:matching} and Appendix~\ref{app:laws}. Every continuous
self-map of a nonempty compact convex subset of a finite-dimensional
normed space has a fixed point.

\paragraph{A finite incidence argument.}
We use Scarf's combinatorial lemma in the finite-order formulation
of Ivanov~\cite[\S1, Lemmas~2--3 and Theorem~8, and \S3,
pp.~11--12]{ivanov}. Our boundary points encode the initial columns of Scarf's ordered
array~\cite[pp.~58--59, Lemma~2]{scarf}. Its unique replacement
rule pairs completions along an interior face. We count incidences modulo two and then use
an arbitrary finite net in place of the simplex grid
of~\cite[\S2, Theorem~10]{ivanov}.

Let $I$ be a set of $n\ge1$ labels and $V$ a finite nonempty set.
Give each point of $V$ one label and a real score for every $i\in I$.
Order the points by increasing score for each $i$, breaking ties
by a fixed enumeration. Add a point $b_i$ of label $i$ for each
$i\in I$. In order $i$ put $b_i$ at the bottom and all other
boundary points above $V$ in any order. A set $S$ in the enlarged
space is \emph{dominant} if for each $v\in V$ there is an order in
which $v$ is no higher than every member of $S$.
Dominance passes to subsets. Every member of a nonempty dominant
set minimizes at least one order there, by dominance for an original
point and by construction for a boundary point.

Consider a dominant set of size $n-1$ that meets $V$. Exactly one
of its members minimizes two orders, and every other member minimizes
one. There are precisely two extensions to a dominant $n$-set.
Every member must still minimize an order. Thus the added point
must lower exactly one of the repeated minima and lie strictly above
the minima in every other order. For each repeated order $i$ call
a point meeting these conditions admissible for $i$. Such a point
exists, since the repeated minimizer belongs to $V$ and $b_i$ is
admissible. Choose the highest admissible point in order $i$.
Any $v\in V$ above all the other minima must lie below the old
$i$-minimum by dominance, strictly so because this minimum is
repeated. Hence $v$ itself is admissible and cannot exceed the
chosen point in order $i$. This proves dominance of the extension.
Conversely a higher admissible point would belong to $V$ and violate
dominance. This proves uniqueness for each of the two choices.

Count incidences between dominant $n$-sets and their $(n-1)$-subsets
displaying all labels except a fixed $k$. Among the latter sets
the boundary face $\{b_i:i\ne k\}$ is dominant and has just one
extension, by the highest original point in order $k$. Indeed all
other orders are blocked by their boundary points. The same argument
applies to the empty face when $n=1$. All other dominant faces of
this type have two extensions, so the total incidence count is odd.
Unless a dominant $n$-set displays every label, it contributes
either zero or two incidences, the latter by deleting either point
of its one repeated label. Thus a fully labeled dominant set exists.

Delete its boundary points to obtain $S'\subseteq V$. This set is
nonempty because the set of all boundary points is not dominant.
For each $v\in V$ there is a label $i$ represented in $S'$ at which
the score of $v$ is at most the minimum score on $S'$.
Indeed, the comparison in order $i$ precludes $b_i$ from the
dominant set.

\paragraph{From a simplex to a compact convex set.}
Let $F$ be a continuous self-map of the standard simplex in
$\mathbb R^I$. For $\delta>0$ take a finite set $V$ of simplex
points whose open maximum-norm $\delta$-balls cover it. Use the
coordinates as scores and label $x$ by an $i$ with $x_i\le F(x)_i$,
which exists because the coordinate sums agree. Let $a_i$ be the
minimum of coordinate $i$ on $S'$ if that label occurs there, and
zero otherwise. Put $d=1-\sum_i a_i\ge0$. Approximate the simplex
point $(a_i+d/n)_i$ by $v\in V$ within $\delta$. The preceding
comparison gives $v_i\le a_i$ for some represented $i$, so $d<n\delta$.
Every $x\in S'$ satisfies $a_i\le x_i\le a_i+d$ for all $i$.
Thus its distance from a point of any represented label is at most
$d$, and each coordinate of a missing label is at most $d$.
By uniform continuity all positive deficits $x_i-F(x)_i$ on $S'$
tend uniformly to zero as $\delta\to0$. Since $\sum_i(x_i-F(x)_i)=0$,
compactness gives a fixed point.

Finally take a finite cover of a nonempty compact convex set $C$
by open balls of radius $r$ with centers $a_i\in C$. Given a
continuous $F\colon C\to C$, send simplex weights $p$ to the
normalized positive parts of $r-\|F(\sum_i p_i a_i)-a_j\|$ indexed
by $j$. The normalizing sum is positive by the cover. At a fixed
point of this simplex map the barycenter $\sum_i p_i a_i$ lies
within $r$ of its image, by convexity of the ball. Letting $r$
tend to zero and using compactness proves the assertion.
\clearpage
\phantomsection

\end{document}